\documentclass[final,3p,times,number]{elsarticle}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{tikz,pgfplots}
\usepackage{placeins}
\definecolor{ink}{RGB}{20,51,70}
\definecolor{ocean}{RGB}{0,111,111}
\definecolor{ember}{RGB}{172,77,33}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,decorations.pathmorphing}
\usepackage{hyperref}

\definecolor{refblue}{RGB}{0,82,178}
\definecolor{kBlack}{RGB}{20,20,20}
\definecolor{kBlueOne}{RGB}{0,76,178}
\definecolor{kRedOne}{RGB}{204,28,28}
\definecolor{kGreenTwo}{RGB}{18,138,54}
\definecolor{kOrangeSeven}{RGB}{217,108,0}
\definecolor{kVioletOne}{RGB}{122,42,168}
\definecolor{kCyanTwo}{RGB}{0,138,158}
\definecolor{kGrayOne}{RGB}{120,120,120}

\hypersetup{
  colorlinks=true,
  linkcolor=refblue,
  citecolor=refblue,
  urlcolor=refblue,
  pdftitle={CovSSO --- Covariance-Adaptive Sperm Swarm Optimization with Rank-Based Search},
  pdfauthor={Haoqian Pan}
}

\renewcommand{\eqref}[1]{\hyperref[#1]{\textcolor{refblue}{(\ref*{#1})}}}

\makeatletter
\def\cref@parse#1:#2\@nil{%
  \def\cref@type{#1}%
  \def\cref@rest{#2}%
}
\newcommand{\cref}[1]{%
  \cref@parse#1:\@nil
  \hyperref[#1]{\textcolor{refblue}{%
    \ifx\cref@type\cref@sec Section\else
    \ifx\cref@type\cref@thm Theorem\else
    \ifx\cref@type\cref@prop Proposition\else
    \ifx\cref@type\cref@lem Lemma\else
    \ifx\cref@type\cref@cor Corollary\else
    \ifx\cref@type\cref@def Definition\else
    \ifx\cref@type\cref@fig Figure\else
    \ifx\cref@type\cref@tab Table\else
    Reference\fi\fi\fi\fi\fi\fi\fi\fi~\ref*{#1}%
  }}%
}
\def\cref@sec{sec}
\def\cref@thm{thm}
\def\cref@prop{prop}
\def\cref@lem{lem}
\def\cref@cor{cor}
\def\cref@def{def}
\def\cref@fig{fig}
\def\cref@tab{tab}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\newtheorem{corollary}{Corollary}
\theoremstyle{definition}

\pgfplotsset{
  cernroot/.style={
    axis lines=box,
    axis line style={kBlack, line width=0.7pt},
    tick pos=both,
    tick align=inside,
    xticklabel style={font=\footnotesize, color=kBlack},
    yticklabel style={font=\footnotesize, color=kBlack},
    xlabel style={font=\small, color=kBlack, yshift=1pt},
    ylabel style={font=\small, color=kBlack, yshift=-2pt},
    title style={font=\footnotesize\bfseries, color=kBlack, yshift=-2pt},
    major tick length=3.2pt,
    minor tick length=1.8pt,
    minor tick num=3,
    major tick style={kBlack, line width=0.6pt},
    minor tick style={kBlack, line width=0.4pt},
    legend style={draw=none, fill=none, font=\scriptsize, cells={anchor=west}, row sep=0.5pt},
    clip=true
  }
}

\begin{document}
\begin{frontmatter}

\title{CovSSO --- Covariance-Adaptive Sperm Swarm Optimization with~Rank-Based~Search}

\author[aff1,aff2]{Haoqian Pan\corref{cor1}}
\ead{52215500040@stu.ecnu.edu.cn}
\cortext[cor1]{Corresponding author.}

\affiliation[aff1]{organization={School of Mathematical Sciences, Key Laboratory of MEA (Ministry of Education) \& Shanghai Key Laboratory of PMMP, and Nantong Institute for Applied Mathematics and Artificial Intelligence, East China Normal University},
  addressline={Minhang Campus, 500 Dongchuan Road, Minhang District},
  city={Shanghai}, postcode={200241}, country={China}}

\affiliation[aff2]{organization={China Communications Information \& Technology Group Co., Ltd.},
  addressline={Building 2, Courtyard No. 3, Xinqiao Middle Road, Shunyi District},
  city={Beijing}, postcode={101399}, country={China}}

\begin{abstract}
The coordinatewise updates of Sperm Swarm Optimization (SSO) can disrupt steps along a narrow, oblique valley. We introduce Covariance-Adaptive Sperm Swarm Optimization (CovSSO), which learns search directions from the displacement and spread of the highest-ranked individuals. The eigenvectors of the evolving covariance matrix provide a common basis for differential crossover and elliptical sampling. On three unimodal benchmark instances in $10$, $20$, and $30$ dimensions, CovSSO reached the respective targets in all $90$ runs ($30$ per instance). For each instance, the estimated number of function evaluations to target was lower for CovSSO than for the budget-scaled versions of L-SHADE and LSHADE-SPACMA. Restricting differential crossover to the original axes increased mean error on the $20$-dimensional rotated Zakharov function from $9.47\times10^{-14}$ to $0.391$. Shuffling scales among sampling directions increased error on all $15$ quadratics in both batches, with $14$ differences per batch surviving Holm correction across $120$ tests. Under equal evaluation budgets, CovSSO outperformed formula-based SSO on all $41$ benchmark and engineering settings. Among nine solvers, CovSSO had the best mean rank in the $20$- and $30$-dimensional suites and in engineering. L-SHADE led in the $10$-dimensional suite. Budget-scaled LSHADE-SPACMA performed better on several multimodal and composition problems. Cross-problem tests did not establish an overall advantage over L-SHADE or restarted CMA-ES.
\end{abstract}


\end{frontmatter}

\section{Introduction}\label{sec:intro}

Consider a step along the floor of a narrow valley. If the valley runs obliquely to the coordinate axes, changing just one component of the step can send a trial point up the valley wall. In mechanical design, process control, and inverse problems, variables can be strongly coupled and the curvature can vary sharply with direction \cite{kumar2020rwco}. We seek a minimizer $x^* \in \Omega \subset \mathbb{R}^D$ of $f : \Omega \to \mathbb{R}$ without reliable derivatives and with a fixed budget of function evaluations ($\mathrm{MaxFEs}$). A population must divide this budget between following promising directions and exploring other basins \cite{wolpert1997nfl,sorensen2015metaphor}. How can it use information accumulated over successive generations to keep trial steps aligned with a valley?

Differential Evolution (DE) \cite{storn1997de} draws directions from differences between individuals. JADE \cite{zhang2009jade}, SHADE \cite{tanabe2013shade}, and L-SHADE \cite{tanabe2014lshade} use mechanisms such as current-to-$p$best mutation, archives of displaced parents, and parameter adaptation based on successful trials. What happens to a direction at crossover depends on the coordinate system. CoBiDE \cite{wang2014cobide} and eigenvector-crossover DE \cite{guo2015eig} use eigenvectors of a sample covariance matrix. The Covariance Matrix Adaptation Evolution Strategy (CMA-ES) \cite{hansen2001cma} accumulates information across generations through evolution paths and rank-weighted updates. DCMA-EA \cite{ghosh2012dcma} and LSHADE-SPACMA \cite{mohamed2017spacma} combine differential and covariance-based search.

The choice of coordinates also matters in swarm optimization. We compare with Particle Swarm Optimization with linearly decreasing inertia weight (LDW-PSO) \cite{kennedy1995pso,shi1998ldwpso}, Quantum-behaved Delta-Potential-Well PSO (QDPSO) \cite{sun2004qpso}, the Grey Wolf Optimizer (GWO) \cite{mirjalili2014gwo}, the Marine Predators Algorithm (MPA) \cite{faramarzi2020mpa}, and RIME \cite{su2023rime}. Our starting point is Sperm Swarm Optimization (SSO), introduced by Shehadeh, Ahmedy, and Idris \cite{shehadeh2017mosfp,shehadeh2018wsn,shehadeh2018emp,shehadeh2021ssocode} and later combined with gravitational and Newtonian search rules \cite{shehadeh2021hssogsa,solaiman2023newton}. Hezam et al.\ combined jumps derived from a $\delta$-potential well with a Stokes-flow model of sperm motility \cite{hezam2022qisma}.

Two features of SSO motivate a change in the update rule. First, in the published recurrence the thermal factor $\log_{10}(T)$ varies by less than $2.6\%$ over $T \in [35.1,38.5]\,^\circ\mathrm{C}$. With $\mathrm{pH} \in [7,14]$, the expected acceleration sum exceeds the linear stability threshold of the frozen-attractor model \cite{clerc2002explosion}. A separate issue arises in release 2.0.0 of the public implementation \cite{shehadeh2021ssocode,shehadeh2021hssogsa}. On strictly positive objectives the scalar personal record stays at zero, shifting the unprojected zero-drift locus to $\frac{1}{2}x_{\mathrm{sgbest}}$ and biasing the search toward the origin \cite{kudela2022centerbias}. Second, independent coordinatewise multipliers in the velocity and $\delta$-well updates do not learn dependencies between variables \cite{sun2004qpso,hezam2022qisma}.

Even when a method learns a direction, crossover can discard part of it. CoBiDE \cite{wang2014cobide} estimates the crossover basis from a population sample without evolution-path cumulation. In LSHADE-SPACMA \cite{mohamed2017spacma}, binomial crossover in the original coordinates retains the entire $D$-dimensional CMA proposal with probability $\mathrm{CR}^{D-1}$. At $\mathrm{CR}=0.9$, the probability of replacing at least one component with its parental value rises from $61.26\%$ at $D=10$ to $95.29\%$ at $D=30$. Whether this affects the time to reach a given accuracy is an empirical question. We therefore vary the crossover basis and the allocation of proposals separately \cite{sorensen2015metaphor}, and account for early stopping in the baseline implementations \cite{thieu2023mealpy}.

We formulate Covariance-Adaptive Sperm Swarm Optimization (CovSSO) to use the same learned directions in differential crossover and elliptical sampling. CovSSO replaces the velocity and personal-best recurrences of SSO. The name \emph{sperm swarm} refers to the division of labor motivated by mammalian oviductal transport \cite{kirichok2006catsper,miki2013rheotaxis}. The individual operators draw on sperm motility models \cite{hezam2022qisma}, adaptive differential evolution \cite{zhang2009jade,tanabe2013shade,tanabe2014lshade,wang2014cobide,guo2015eig}, covariance matrix adaptation \cite{hansen2001cma}, and differential--covariance hybrids \cite{ghosh2012dcma,mohamed2017spacma}.

At each generation we rank a single shrinking population. The top $\mu(t)$ individuals form the vanguard. Their weighted displacement and spread guide the update of the covariance matrix $C^{(t)}$. Mode A combines archive-assisted differential mutation with crossover in either the original coordinates or the cached eigenbasis of $C^{(t)}$. Vanguard individuals can also receive an elliptical proposal in that basis without crossover (B1). The remaining individuals normally use Mode A. After prolonged stagnation they may instead receive a Laplace proposal in the same basis (B2).

We examine four aspects of this design.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \textbf{Dynamics of SSO.} We prove that $\mathbb{E}[c_1+c_2] > 3.17166 > 3.01287 > 2(1+\mathbb{E}[\omega])$ for the first-order frozen-attractor model. In a separate $20$-dimensional control with a positive objective, the zero personal record in the public implementation \cite{shehadeh2021ssocode} gives an error of $0.00$ at the origin and $134.14$ after a shift ($p = 1.86 \times 10^{-9}$). Our main comparisons use the published formula.
\item \textbf{Search in a learned basis.} We specify how the operators use the spectral factors $(\tilde{U}^{(t)},\tilde{\Lambda}^{(t)},\tilde{W}^{(t)})$ and derive the exact marginal probability of B1 selection after the safeguard. The affine map from $(m_{\mathrm{CR},h},m_{F,h})$ to $(\overline{\mathrm{pH}}_h,\overline{T}_h)$ adds no degrees of freedom. We prove conditional scale invariance of normalized trajectories and fixed-input non-equivariance of one-step proposals under non-monomial rotations. The expected amortized arithmetic overhead is $\mathcal{O}(\mathrm{MaxFEs}\cdot D^2)$.
\item \textbf{Accuracy and evaluations to target.} We compare $41$ settings from Opfunu v1.2.0 (IEEE CEC 2022 at $D=10,20$ and CEC 2017 at $D=30$) and Enoppy v1.0.0 \cite{kumar2020rwco,thieu2023mealpy,thieu2024opfunu}. Under equal budgets, CovSSO outperforms formula-based SSO in all $41$ settings and wins $38$ comparisons with CoBiDE \cite{wang2014cobide} under Holm-adjusted Mann--Whitney tests. On the three unimodal $F_1$ instances, the estimated number of evaluations to target ($\mathrm{ERT}$) is lower than for both budget-scaled L-SHADE and budget-scaled LSHADE-SPACMA \cite{mohamed2017spacma}. We also compare population schedules and stopping rules.
\item \textbf{Evidence from controlled comparisons.} We vary the crossover basis, disable individual branches, and compare rank-based and random allocation. A $2\times2$ experiment on $12$ held-out tasks tests covariance configuration and allocation across two software stacks and two seed batches. Under vanguard priority, only $30$-dimensional Rotated Discus consistently favors the shared configuration. The comparison also changes the estimator used in Mode A. On quadratics with known curvature, we vary the orientation of the axes and test whether the pairing of step lengths and directions affects accuracy.
\end{itemize}

\cref{sec:diagnosis} analyzes the SSO recurrence and the public implementation. \cref{sec:method} defines CovSSO and derives its properties. \cref{sec:experiments} reports the benchmark comparisons, ablations, and replication studies. \cref{sec:engineering} examines constrained mechanical designs and checks boundary residuals at 70- and 105-digit precision. \cref{sec:bio} compares CovSSO with six recent bio-inspired optimizers and with adaptive differential evolution methods. \cref{sec:metric} examines the effects of sampling scale, direction and crossover on quadratics with known curvature and on the original benchmark and engineering problems. \cref{sec:conclusion} discusses the scope of the findings.

\section{Mathematical Diagnosis of Standard Sperm Swarm Optimization}\label{sec:diagnosis}

To see why we replace the SSO velocity recurrence instead of tuning its coefficients, consider the published SSO update \cite{shehadeh2018wsn,shehadeh2018emp} on a compact box $\Omega = \prod_{j=1}^D [\ell_j, u_j] \subset \mathbb{R}^D$. At iteration $t \ge 1$, the swarm has positions $x_i^{(t)} \in \Omega$, velocities $v_i^{(t)} \in \mathbb{R}^D$ (initially $v_i^{(0)} = 0$), vector personal bests $x_{\mathrm{sbest},i}^{(t)} \in \Omega$, and a global best $x_{\mathrm{sgbest}}^{(t)} \in \Omega$ for $i \in \{1,\dots,N\}$. The velocity update for coordinate $j \in \{1,\dots,D\}$ is
\begin{equation}\label{eq:sso_vel}
\begin{aligned}
v_{i,j}^{(t+1)} &= d_i^{(t)} \log_{10}\!\bigl(\mathrm{pH}_{1,i,j}^{(t)}\bigr)\, v_{i,j}^{(t)}
+ \log_{10}\!\bigl(\mathrm{pH}_{2,i,j}^{(t)}\bigr)\log_{10}\!\bigl(T_{1,i,j}^{(t)}\bigr)\bigl(x_{\mathrm{sbest},i,j}^{(t)} - x_{i,j}^{(t)}\bigr) \\
&\quad + \log_{10}\!\bigl(\mathrm{pH}_{3,i,j}^{(t)}\bigr)\log_{10}\!\bigl(T_{2,i,j}^{(t)}\bigr)\bigl(x_{\mathrm{sgbest},j}^{(t)} - x_{i,j}^{(t)}\bigr),
\end{aligned}
\end{equation}
followed by the position update $x_i^{(t+1)} = \Pi_\Omega(x_i^{(t)} + v_i^{(t+1)})$. Here $\Pi_\Omega$ clips each coordinate to its bounds in $\Omega$. The draws $d_i^{(t)} \sim \mathcal{U}(0,1)$, $\mathrm{pH}_{k,i,j}^{(t)} \sim \mathcal{U}(7,14)$ ($k \in \{1,2,3\}$), and $T_{m,i,j}^{(t)} \sim \mathcal{U}(35.1, 38.5)$ ($m \in \{1,2\}$) are mutually independent.

\subsection{Thermal Factor Span and Frozen-Attractor First-Order Mean Recurrence}\label{sec:sso_stability}

Set $\omega_{i,j}^{(t)} = d_i^{(t)} \log_{10}(\mathrm{pH}_{1,i,j}^{(t)})$, $c_{1,i,j}^{(t)} = \log_{10}(\mathrm{pH}_{2,i,j}^{(t)})\log_{10}(T_{1,i,j}^{(t)})$, and $c_{2,i,j}^{(t)} = \log_{10}(\mathrm{pH}_{3,i,j}^{(t)})\log_{10}(T_{2,i,j}^{(t)})$. Then \eqref{eq:sso_vel} is a PSO update whose random coefficients have stationary distributions. Freeze the common attractor $x_{\mathrm{sbest},i,j}^{(t)} = x_{\mathrm{sgbest},j}^{(t)} = x^*$ and omit the box projection $\Pi_\Omega$. Taking expectations gives a second-order linear recurrence for the mean error $e_t = \mathbb{E}[x_{i,j}^{(t)} - x^*]$, namely $e_{t+1} - (1 + \bar{\omega} - \bar{c}_{\mathrm{sum}}) e_t + \bar{\omega} e_{t-1} = 0$, where $\bar{\omega} = \mathbb{E}[\omega_{i,j}^{(t)}]$ and $\bar{c}_{\mathrm{sum}} = \mathbb{E}[c_{1,i,j}^{(t)} + c_{2,i,j}^{(t)}]$. The characteristic polynomial $P(z) = z^2 - (1 + \bar{\omega} - \bar{c}_{\mathrm{sum}})z + \bar{\omega}$ has both roots inside the unit disk if and only if $|\bar{\omega}| < 1$ and $0 < \bar{c}_{\mathrm{sum}} < 2(1 + \bar{\omega})$ \cite{clerc2002explosion}.

The following proposition bounds the relative span of the thermal factor and proves that the expected sum of the accelerations in \eqref{eq:sso_vel} strictly exceeds the first-order stability threshold for a frozen attractor.
\begin{proposition}\label{prop:sso_instab}
Let $d \sim \mathcal{U}(0,1)$, $\mathrm{pH}_1, \mathrm{pH}_2, \mathrm{pH}_3 \stackrel{\mathrm{i.i.d.}}{\sim} \mathcal{U}(7,14)$, and $T_1, T_2 \stackrel{\mathrm{i.i.d.}}{\sim} \mathcal{U}(35.1, 38.5)$ be independent random variables defining $\omega = d\log_{10}(\mathrm{pH}_1)$ and $c_m = \log_{10}(\mathrm{pH}_{m+1})\log_{10}(T_m)$ for $m \in \{1,2\}$ in \eqref{eq:sso_vel}. Then the relative span of $\log_{10}(T_m)$ satisfies
\begin{equation}\label{eq:thermal_span}
\frac{\log_{10}(38.5) - \log_{10}(35.1)}{\log_{10}(35.1)} = \frac{\ln(38.5/35.1)}{\ln(35.1)} < 0.0260,
\end{equation}
and the expected coefficients satisfy
\begin{equation}\label{eq:ck_violation}
\mathbb{E}[c_1 + c_2] > 3.17166 > 3.01287 > 2\bigl(1 + \mathbb{E}[\omega]\bigr),
\end{equation}
so the unprojected frozen-attractor mean characteristic polynomial $P(z) = z^2 - (1 + \mathbb{E}[\omega] - \mathbb{E}[c_1 + c_2])z + \mathbb{E}[\omega]$ satisfies $P(-1) < 0$ and possesses a real root $z_- < -1$.
\end{proposition}
\begin{proof}
Since $\log_{10}(u) = \ln(u)/\ln(10)$ for $u > 0$, the ratio in \eqref{eq:thermal_span} reduces to $\ln(38.5/35.1)/\ln(35.1)$. The bound $38.5/35.1 = 385/351 < 1.0969$ gives $\ln(38.5/35.1) < \ln(1.0969) < 0.0925$. Combining this with $\ln(35.1) > 3.5582$ yields $\ln(38.5/35.1)/\ln(35.1) < 0.0925/3.5582 < 0.0260$ (more precisely, $0.025984$), as claimed in \eqref{eq:thermal_span}.

For any $0 < a < b$, $\int_a^b \ln u\,du = b\ln b - a\ln a - (b - a)$. Applying this identity on $[a,b] = [7,14]$ with $b - a = 7$ gives
\begin{equation}\label{eq:eph}
\mathbb{E}\bigl[\log_{10}(\mathrm{pH}_k)\bigr] = \frac{14\ln 14 - 7\ln 7 - 7}{7\ln 10} = \frac{2\ln 14 - \ln 7 - 1}{\ln 10} = \frac{\ln 28 - 1}{\ln 10}.
\end{equation}
We use the bounds $3.33220450 < \ln 28 < 3.33220452$ and $2.30258509 < \ln 10 < 2.30258510$. Subtracting $1$ in the numerator of \eqref{eq:eph} gives $2.33220450 / 2.30258510 < \mathbb{E}[\log_{10}(\mathrm{pH}_k)] < 2.33220452 / 2.30258509$, hence $1.01286354 < \mathbb{E}[\log_{10}(\mathrm{pH}_k)] < 1.01286356$. Since $d$ and $\mathrm{pH}_1$ are independent and $\mathbb{E}[d] = 1/2$, we obtain $\mathbb{E}[\omega] = \frac{1}{2}\mathbb{E}[\log_{10}(\mathrm{pH}_1)] < 0.50643178$. It follows that $2(1 + \mathbb{E}[\omega]) = 2 + \mathbb{E}[\log_{10}(\mathrm{pH}_1)] < 3.01286356 < 3.01287$.

For the temperature term, the same identity on $T_m \sim \mathcal{U}(35.1, 38.5)$ with $b - a = 3.4$ gives
\begin{equation}\label{eq:etemp}
\mathbb{E}\bigl[\log_{10}(T_m)\bigr] = \frac{38.5\ln(38.5) - 35.1\ln(35.1) - 3.4}{3.4\ln 10} > 1.56569325.
\end{equation}
Independence of $\mathrm{pH}_{m+1}$ and $T_m$ lets us multiply the lower bounds in \eqref{eq:eph} and \eqref{eq:etemp}. This gives $\mathbb{E}[c_1 + c_2] = 2\,\mathbb{E}[\log_{10}(\mathrm{pH}_2)]\,\mathbb{E}[\log_{10}(T_1)] > 2(1.01286354)(1.56569325) > 3.171667 > 3.17166$ and proves \eqref{eq:ck_violation}. To locate the roots, note that $P(-1) = 1 + (1 + \mathbb{E}[\omega] - \mathbb{E}[c_1 + c_2]) + \mathbb{E}[\omega] = 2(1 + \mathbb{E}[\omega]) - \mathbb{E}[c_1 + c_2] < 3.01287 - 3.17166 < 0$ (numerically, $P(-1) \approx -0.158804$), whereas $\lim_{z \to -\infty} P(z) = +\infty$. By continuity, $P$ therefore has a real root $z_- < -1$. The two roots are $z_- \approx -1.26485$ and $z_+ \approx -0.40039$.
\end{proof}

Two restrictions govern the interpretation of \cref{prop:sso_instab}. First, \eqref{eq:thermal_span} measures only the direct variation ($< 2.60\%$) of $\log_{10}(T_m)$ over $[35.1, 38.5]$. It cannot identify weak thermal modulation as the sole cause of poor benchmark performance. In fact, fixing $T_m \equiv 36.8$ gives a slightly higher mean acceleration, still above the threshold, namely $2\,\mathbb{E}[\log_{10}(\mathrm{pH}_2)]\log_{10}(36.8) \approx 3.17198 > 3.01286$. Second, \eqref{eq:ck_violation} concerns only the unprojected first-order mean recurrence with a frozen common attractor. Once we restore box clipping $\Pi_\Omega$ and allow the attractors to move, $z_- < -1$ proves neither almost-sure divergence of sample paths nor failure to converge from every initial condition. For example, $x_i^{(0)} = x_{\mathrm{sbest},i}^{(0)} = x_{\mathrm{sgbest}}^{(0)}$ with $v_i^{(0)} = 0$ remains stationary for all $t \ge 0$.

\subsection{Positive-Objective Zero-Personal Drift and Axis-Aligned Multipliers}\label{sec:sso_origin}

All main benchmark tables use the published formula \eqref{eq:sso_vel} for canonical SSO. The archived implementation, version 2.0.0 (GitHub release tag 2.0.0.0, MATLAB Central File Exchange \#92150), differs in several respects \cite{shehadeh2021ssocode,shehadeh2021hssogsa}. It stores a vector global best $x_{\mathrm{sgbest}}^{(t)} \in \mathbb{R}^D$ and initializes velocities as $v_i^{(0)} \sim 0.3\mathcal{N}(0, I_D)$. It draws the multipliers as $\mathrm{pH} = 7 - 7U$ and $T = 35.5 - 3U$ with $U \sim \mathcal{U}(0,1)$. Thus $\mathrm{pH} < 1$ with probability $1/7$, so individual draws can yield negative values $\log_{10}(\mathrm{pH}) < 0$ even though the expectations are positive, $\bar{\omega}_{\mathrm{repo}} = \frac{\ln 7 - 1}{2\ln 10} \approx 0.20540$ and $\bar{c}_{\mathrm{repo}} \approx 0.62908 > 0$. The third state column stores a scalar personal memory. The implementation initializes this column to zero at line 53, updates it only in the branch $f(x_i^{(t)}) < 0$ (lines 116--119), and broadcasts the scalar in the velocity update (lines 171--172). For any strictly positive objective $f(x) > 0$, including all shifted CEC benchmarks and positive-cost mechanical designs, the personal memory therefore stays at $0$.

The next proposition gives the conditional mean velocity drift for a two-term update with the personal attractor fixed at zero and arbitrary random acceleration laws of equal positive mean.
\begin{proposition}\label{prop:origin_bias}
Consider a velocity update $v_{i,j}^{(t+1)} = \omega_{i,j}^{(t)} v_{i,j}^{(t)} + c_{1,i,j}^{(t)}(0 - x_{i,j}^{(t)}) + c_{2,i,j}^{(t)}(x_{\mathrm{sgbest},j}^{(t)} - x_{i,j}^{(t)})$ on $\Omega$ where $(\omega_{i,j}^{(t)}, c_{1,i,j}^{(t)}, c_{2,i,j}^{(t)})$ are independent of $\mathcal{F}_t = \sigma(\{(x_k^{(s)}, v_k^{(s)})\}_{s \le t, k \le N})$ with finite expectations $\bar{\omega} = \mathbb{E}[\omega_{i,j}^{(t)}]$ and $\bar{c} = \mathbb{E}[c_{1,i,j}^{(t)}] = \mathbb{E}[c_{2,i,j}^{(t)}] > 0$ (without requiring individual draws of $c_{1,i,j}^{(t)}$ or $c_{2,i,j}^{(t)}$ to be almost surely non-negative). Then for every agent $i$ and coordinate $j$,
\begin{equation}\label{eq:origin_pull}
\mathbb{E}\bigl[v_{i,j}^{(t+1)} \mid \mathcal{F}_t\bigr] = \bar{\omega}\, v_{i,j}^{(t)} + 2\bar{c}\!\left(\frac{1}{2}x_{\mathrm{sgbest},j}^{(t)} - x_{i,j}^{(t)}\right).
\end{equation}
In particular, when $v_i^{(t)} = 0$, the unprojected algebraic zero-drift locus of \eqref{eq:origin_pull} is $\frac{1}{2}x_{\mathrm{sgbest}}^{(t)}$, which coincides with $x_{\mathrm{sgbest}}^{(t)}$ if and only if $x_{\mathrm{sgbest}}^{(t)} = 0$.
\end{proposition}
\begin{proof}
Take the conditional expectation of $v_{i,j}^{(t+1)} = \omega_{i,j}^{(t)} v_{i,j}^{(t)} - c_{1,i,j}^{(t)} x_{i,j}^{(t)} + c_{2,i,j}^{(t)}(x_{\mathrm{sgbest},j}^{(t)} - x_{i,j}^{(t)})$ given $\mathcal{F}_t$. Independence from $\mathcal{F}_t$ and the identity $\mathbb{E}[c_{1,i,j}^{(t)}] = \mathbb{E}[c_{2,i,j}^{(t)}] = \bar{c}$ give
\begin{equation}\label{eq:origin_expand}
\mathbb{E}\bigl[v_{i,j}^{(t+1)} \mid \mathcal{F}_t\bigr] = \bar{\omega}\, v_{i,j}^{(t)} - \bar{c}\, x_{i,j}^{(t)} + \bar{c}\bigl(x_{\mathrm{sgbest},j}^{(t)} - x_{i,j}^{(t)}\bigr) = \bar{\omega}\, v_{i,j}^{(t)} + \bar{c}\bigl(x_{\mathrm{sgbest},j}^{(t)} - 2 x_{i,j}^{(t)}\bigr).
\end{equation}
Factoring out $2\bar{c} > 0$ in \eqref{eq:origin_expand} gives \eqref{eq:origin_pull}. When $v_i^{(t)} = 0$, we have $\mathbb{E}[v_i^{(t+1)} \mid \mathcal{F}_t] = 0$ if and only if $x_i^{(t)} = \frac{1}{2}x_{\mathrm{sgbest}}^{(t)}$. This algebraic zero of the conditional one-step drift may lie outside $\Omega$, as it does when $\Omega = [2,3]^D$. It does not by itself determine the stationary center of the box-projected Markov process. The zero coincides with $x_{\mathrm{sgbest}}^{(t)}$ if and only if $x_{\mathrm{sgbest}}^{(t)} = 0$.
\end{proof}

Maintaining vector personal bests $x_{\mathrm{sbest},i}^{(t)}$ as in \eqref{eq:sso_vel} leaves another difficulty. Independent coordinate-wise multipliers favor the canonical axes $\{e_1,\dots,e_D\}$. They do not adapt to the orientation of an oblique valley such as $f(x) = (x - x^*)^\top Q \operatorname{diag}(1, \dots, 10^6) Q^\top (x - x^*)$. Attraction to a single global leader without an archive also reduces diversity across funnels \cite{hussain2019diversity}.

\section{Covariance-Adaptive Sperm Swarm Optimization (CovSSO)}\label{sec:method}

\subsection{Rank-Based Search with a Shared Covariance Matrix}\label{sec:arch}

CovSSO replaces the velocity recurrence \eqref{eq:sso_vel} with proposals in normalized box coordinates $\tilde{x}_i^{(t)} \in [0,1]^D$. The affine map to physical decision vectors is
\begin{equation}\label{eq:norm_map}
x_i^{(t)} = \ell + \tilde{x}_i^{(t)} \odot s, \qquad s = u - \ell \in \mathbb{R}_{>0}^D,
\end{equation}
where $\odot$ denotes the Hadamard product. We compare CovSSO with its closest evolutionary and hybrid predecessors to distinguish the operators it inherits from the way it couples them \cite{sorensen2015metaphor}.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \textbf{Components inherited from DE and CMA.} Mode A uses JADE's current-to-$p$best/1 mutation and external archive \cite{zhang2009jade}, cyclic parameter memory and linear population size reduction from SHADE/L-SHADE \cite{tanabe2013shade,tanabe2014lshade}, and eigenvector-based crossover \cite{guo2015eig}. The covariance matrix $C^{(t)}$ evolves through CMA-ES cumulation paths $p_\sigma^{(t)}, p_c^{(t)}$ and rank-$1$ and rank-$\mu$ updates \cite{hansen2001cma}.
\item \textbf{Comparison with CoBiDE \cite{wang2014cobide} and LSHADE-SPACMA \cite{mohamed2017spacma}.} CoBiDE estimates a sample covariance from the top $ps$ fraction of the current generation. It switches between canonical-axis and eigenbasis DE crossover with fixed probability $pb$ and uses bimodal Cauchy distributions for both $F$ and $\mathrm{CR}$. It has no evolution-path cumulation, step-size control, or direct elliptical or Laplace sampling branch. LSHADE-SPACMA divides offspring generation between L-SHADE and CMA-ES subpopulations and uses semi-parameter adaptation for $F$. Every CMA-ES Gaussian mutant undergoes canonical-axis binomial crossover with its DE target parent (Eq.~(3) of \cite{mohamed2017spacma}). With one forced index $j_{\mathrm{rand}}$ and $D-1$ independent Bernoulli($\mathrm{CR}$) draws, the probability of retaining the full $D$-dimensional CMA vector is $\mathrm{CR}^{D-1}$ ($38.74\%$ at $\mathrm{CR}=0.9, D=10$ and $4.71\%$ at $D=30$). The probability of projection onto a proper axis-aligned subspace is therefore $1 - \mathrm{CR}^{D-1}$ whenever $\mathrm{CR} \in (0,1)$. CovSSO maintains a single covariance matrix and step size, with state $(C^{(t)}, \sigma_q^{(t)}, \tilde{U}^{(t)}, \tilde{\Lambda}^{(t)})$. The three operators use different parts of this state. Mode A switches adaptively between canonical and eigenbasis crossover, Mode B1 takes \emph{uncrossed} elliptical steps centered near the vanguard centroid, and Mode B2 proposes eigen-channel Laplace steps on stagnation. The swarm is reranked at each generation (\cref{fig:arch}).
\end{itemize}

At initialization and after selection in each generation, we sort the active cohort of size $N(t)$ so that $f(x_1^{(t)}) \le f(x_2^{(t)}) \le \dots \le f(x_{N(t)}^{(t)})$. For equal objective values, the reference solver uses the deterministic permutation returned by NumPy's default quicksort. We examine stable, index-preserving tie-breaking in \cref{sec:quant_cec}. The resulting ranks define two groups.
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \textbf{Ampulla Vanguard.} The vanguard consists of the indices $\mathcal{V}_{\mathrm{amp}}^{(t)} = \{1, \dots, \mu(t)\}$, with $\mu(t) = \min\bigl(N(t), \max(6, \lfloor N(t)/3 \rfloor)\bigr)$. We compute its centroid, logarithmic rank weights, and effective size as
\begin{equation}\label{eq:mlead}
m_{\mathrm{lead}}^{(t)} = \sum_{i=1}^{\mu(t)} w_i \tilde{x}_i^{(t)}, \qquad
w_i = \frac{\ln(\mu(t) + 1/2) - \ln i}{\sum_{r=1}^{\mu(t)} \bigl(\ln(\mu(t) + 1/2) - \ln r\bigr)}, \qquad
\mu_{\mathrm{eff}}^{(t)} = \left(\sum_{i=1}^{\mu(t)} w_i^2\right)^{\!-1},
\end{equation}
and use these quantities to update $C^{(t)}$. We periodically refresh the cached spectral factors $(\tilde{U}^{(t)}, \tilde{\Lambda}^{(t)}, \tilde{W}^{(t)})$. Vanguard members receive either a Mode A differential step or a Mode B1 Gaussian-scale-mixture proposal. We test random allocation among non-B2 recipients in \cref{sec:hybrid_factorial}.
\item \textbf{Isthmus Exploratory Cohort.} The remaining individuals $\mathcal{I}_{\mathrm{ist}}^{(t)} = \{\mu(t)+1, \dots, N(t)\}$ use archive-assisted Mode A differential drift. An individual can make a Laplace step in the cached eigenbasis around a local anchor (Mode B2) only when its stagnation counter satisfies $\tau_i^{(t)} > 14$. Fitness rank determines membership anew in every generation.
\end{enumerate}

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{CovSSO-3D.png}
\caption{One generation of CovSSO. \textbf{(a)} Fitness ranks define the vanguard (orange) and posterior group (blue). \textbf{(b)} The vanguard guides covariance adaptation. \textbf{(c)} The cached eigenbasis guides rotated crossover (A), elliptical sampling (B1), and Laplace sampling (B2). Each posterior individual with $\tau_i^{(t)}>14$ enters B2 with probability $0.25$. \textbf{(d)} Trial outcomes guide selection and adaptation. Under the author's guidance, ChatGPT 6.3 Astra (OpenAI) used GPT Image to generate this schematic of the search process.}\label{fig:arch}
\end{figure}

\subsection{Standard Parameter Memory, Affine Biophysical Reparameterization, and Cohort Reduction}\label{sec:phtemp}

We describe parameter adaptation in the standard DE memory coordinates $\{(m_{\mathrm{CR},h}, m_{F,h})\}_{h=1}^H$, with $H=6$ and initial values $m_{\mathrm{CR},h} = 0.5$ and $m_{F,h} = 0.5$ \cite{tanabe2013shade,tanabe2014lshade}. In generation $t$, each agent $i \in \{1,\dots,N(t)\}$ draws a slot $h_i \sim \mathcal{U}\{1,\dots,H\}$ and samples its crossover rate $\eta_i^{(t)} \in [0,1]$ and differential scale $\theta_i^{(t)} \in (0,1]$ according to
\begin{equation}\label{eq:eta_theta}
\eta_i^{(t)} = \begin{cases}
0, & \text{if } m_{\mathrm{CR},h_i} < 0,\\
\Pi_{[0,1]}\!\bigl(\mathcal{N}(m_{\mathrm{CR},h_i}, 0.1^2)\bigr), & \text{if } m_{\mathrm{CR},h_i} \ge 0,
\end{cases} \qquad
\theta_i^{(t)} = \min\!\Bigl(1,\, \mathcal{C}^+\!\bigl(\max(0.05, m_{F,h_i}),\, 0.1\bigr)\Bigr),
\end{equation}
where $\mathcal{C}^+(\bar{\theta}, 0.1)$ resamples $\bar{\theta} + 0.1\,\mathrm{Cauchy}(0,1)$ until the draw is strictly positive. Values $\theta_i^{(t)} \in (0, 0.05)$ are therefore possible even when $\bar{\theta} \ge 0.05$. The negative sentinel $m_{\mathrm{CR},h} = -1/14 < 0$ forces $\eta_i^{(t)} = 0$ until a later cycle overwrites slot $h$ \cite{tanabe2014lshade}. Let $\mathcal{S}_{\mathrm{chem}}^{(t)} = \{i \in \mathcal{C}_{\mathrm{chem}}^{(t)} : i \text{ evaluated and } f(u_i^{(t)}) < f(x_i^{(t)})\}$ be the set of evaluated Mode-A cells with a strict objective decrease $\Delta f_i^{(t)} = f(x_i^{(t)}) - f(u_i^{(t)}) > 0$. Whenever $\mathcal{S}_{\mathrm{chem}}^{(t)} \neq \emptyset$, we use weights $\tilde{w}_i^{(t)} = \Delta f_i^{(t)} / \sum_{k \in \mathcal{S}_{\mathrm{chem}}^{(t)}} \Delta f_k^{(t)}$ to update slot $k_{\mathrm{mem}} \in \{1,\dots,H\}$ and advance the index cyclically ($k_{\mathrm{mem}} \leftarrow (k_{\mathrm{mem}} \bmod H) + 1$). We use the weighted arithmetic mean for $\eta$, in place of L-SHADE's Lehmer mean for $\mathrm{CR}$, and the weighted Lehmer mean for $\theta$, giving
\begin{equation}\label{eq:mem_upd}
m_{\mathrm{CR},k_{\mathrm{mem}}} \leftarrow \begin{cases}
-1/14, & \text{if } \max_{i \in \mathcal{S}_{\mathrm{chem}}^{(t)}} \eta_i^{(t)} = 0,\\
\sum_{i \in \mathcal{S}_{\mathrm{chem}}^{(t)}} \tilde{w}_i^{(t)} \eta_i^{(t)}, & \text{otherwise},
\end{cases}
\qquad
m_{F,k_{\mathrm{mem}}} \leftarrow \frac{\sum_{i \in \mathcal{S}_{\mathrm{chem}}^{(t)}} \tilde{w}_i^{(t)} (\theta_i^{(t)})^2}{\sum_{i \in \mathcal{S}_{\mathrm{chem}}^{(t)}} \tilde{w}_i^{(t)} \theta_i^{(t)}}.
\end{equation}
\pagebreak[3]
The reference solver stores the same coordinates on scales chosen to match SSO's $(\mathrm{pH}, T)$ ranges \cite{shehadeh2018wsn,kirichok2006catsper}. The first affine map is $\overline{\mathrm{pH}}_h = 7 + 7 m_{\mathrm{CR},h}$. Its initial value is $10.5$ and its sampling standard deviation is $0.7 = 7 \times 0.1$. Samples are clipped to $[7,14]$ before applying $(\mathrm{pH}_i^{(t)} - 7)/7$, with $\overline{\mathrm{pH}}_h = 6.5 \iff m_{\mathrm{CR},h} = -1/14 < 0$ reserved as the sentinel. The second map is $\overline{T}_h = 35.1 + 3.4 m_{F,h}$, initially $36.8$, so $(\overline{T}_h - 35.1)/3.4 = m_{F,h}$. This exact affine change of variables is invertible on $\mathbb{R}^2$. The physiological coordinates $(\overline{\mathrm{pH}}_h, \overline{T}_h)$ thus add \emph{no degrees of freedom} and change none of the dynamics in \eqref{eq:eta_theta}--\eqref{eq:mem_upd}.

The cohort shrinks linearly from $N_{\max} = \Pi_{[44,84]}(4D)$ to $N_{\min} = \max(18, 6 + \lfloor 3\ln(\max(2,D)) \rfloor)$ with post-evaluation progress $\rho_{\mathrm{post}}^{(t)} = \mathrm{FEs}^{(t)} / \mathrm{MaxFEs}$ according to the rule \cite{tanabe2014lshade}
\begin{equation}\label{eq:cohort_anneal}
N(t+1) = \max\!\Bigl(N_{\min},\, \min\!\bigl(N(t),\, \operatorname{round}\bigl(N_{\max} - (N_{\max} - N_{\min})\rho_{\mathrm{post}}^{(t)}\bigr)\bigr)\Bigr),
\end{equation}
retaining the $N(t+1)$ highest-ranked cells so that $\mu(t) \ge 6$ vanguard members remain active throughout the search.

\subsection{Mode A Differential Drift, Archive Semantics, and Cached Covariance Metric}\label{sec:rheo}

The external archive $\mathcal{A}^{(t)}$ has capacity $N_{\max}$. In every mode, a strict improvement adds the displaced parent $\tilde{x}_i^{(t)}$ to the archive ($f(u_i^{(t)}) < f(x_i^{(t)})$). If $|\mathcal{A}^{(t)}| > N_{\max}$, we retain a uniform subset of size $N_{\max}$ sampled without replacement. Stacking $\mathcal{P}^{(t)}$ and $\mathcal{A}^{(t)}$ by rows gives a pool $\mathcal{U}^{(t)}$ of length $N(t) + |\mathcal{A}^{(t)}|$, including duplicate vectors. For every cell $i \in \{1,\dots,N(t)\}$, we draw a guide index $\mathrm{cap}(i) = \lfloor u_i n_{\mathrm{cap},i} \rfloor + 1$ ($1$-based, possibly equal to $i$) using $n_{\mathrm{cap},i} = \max(2, \operatorname{round}(p_i N(t)))$, $p_i \sim \mathcal{U}(\max(2/N(t), 0.05), 0.20)$, and $u_i \sim \mathcal{U}(0,1)$. For each Mode-A cell $i \in \mathcal{C}_{\mathrm{chem}}^{(t)}$, the choice $r_1 = ((i - 1 + \delta_i) \bmod N(t)) + 1$ with $\delta_i \sim \mathcal{U}\{1,\dots,N(t)-1\}$ guarantees $r_1 \neq i$. We resample the index $r_2 \in \{1,\dots,|\mathcal{U}^{(t)}|\}$ uniformly until $r_2 \notin \{i, r_1\}$. These choices give the current-to-$p$best/1 mutant column vector \cite{zhang2009jade}
\begin{equation}\label{eq:chem_drift}
\tilde{v}_i^{(t)} = \tilde{x}_i^{(t)} + \theta_i^{(t)}\bigl(\tilde{x}_{\mathrm{cap}(i)}^{(t)} - \tilde{x}_i^{(t)}\bigr) + \theta_i^{(t)}\bigl(\tilde{x}_{r_1}^{(t)} - \tilde{z}_{r_2}^{(t)}\bigr).
\end{equation}
For the binary mask $M_i^{(t)} \in \{0,1\}^D$, we first set $M_{i,j}^{(t)} = \mathbb{I}(U_{i,j} < \eta_i^{(t)})$ independently and then force $M_{i,j_{\mathrm{rand}}}^{(t)} = 1$ for $j_{\mathrm{rand}} \sim \mathcal{U}\{1,\dots,D\}$. Each coordinate therefore enters the mask with marginal probability $\eta_i^{(t)} + (1 - \eta_i^{(t)})/D$. Write $(\tilde{U}^{(t)}, \tilde{\Lambda}^{(t)}, \tilde{W}^{(t)})$ for the spectral triple cached in generation $t$. We initialize it to $(\tilde{U}^{(1)}, \tilde{\Lambda}^{(1)}, \tilde{W}^{(1)}) = (I_D, I_D, I_D)$ and refresh it every $K_D = \max(1, \lfloor D/10 \rfloor)$ generations. Immediately after a refresh, $\tilde{W}^{(t)} = \tilde{U}^{(t)}(\tilde{\Lambda}^{(t)})^{-1/2}(\tilde{U}^{(t)})^\top$ is the exact inverse square root of $C^{(t)}$. In intermediate generations, which occur when $D \ge 20$, it approximates the whitening transform. With adaptive probability $p_{\mathrm{eig}}^{(t)}$ (initially $0.35$), crossover uses the cached orthonormal eigenbasis $\tilde{U}^{(t)} \in \mathbb{R}^{D \times D}$ \cite{guo2015eig}, giving
\begin{equation}\label{eq:eigen_xover}
\hat{u}_i^{(t)} = \begin{cases}
\tilde{U}^{(t)}\Bigl(M_i^{(t)} \odot \bigl((\tilde{U}^{(t)})^\top \tilde{v}_i^{(t)}\bigr) + (1 - M_i^{(t)}) \odot \bigl((\tilde{U}^{(t)})^\top \tilde{x}_i^{(t)}\bigr)\Bigr), & \text{with probability } p_{\mathrm{eig}}^{(t)},\\[4pt]
M_i^{(t)} \odot \tilde{v}_i^{(t)} + (1 - M_i^{(t)}) \odot \tilde{x}_i^{(t)}, & \text{with probability } 1 - p_{\mathrm{eig}}^{(t)}.
\end{cases}
\end{equation}
For each violated bound, midpoint repair moves the coordinate halfway from the parent to that bound according to
\begin{equation}\label{eq:midpoint_rep}
\tilde{u}_{i,j}^{(t)} = \begin{cases}
\frac{1}{2}\tilde{x}_{i,j}^{(t)}, & \text{if } \hat{u}_{i,j}^{(t)} < 0,\\
\frac{1}{2}(\tilde{x}_{i,j}^{(t)} + 1), & \text{if } \hat{u}_{i,j}^{(t)} > 1,\\
\hat{u}_{i,j}^{(t)}, & \text{otherwise}.
\end{cases}
\end{equation}
If only $m_{\mathrm{rem}} = \mathrm{MaxFEs} - \mathrm{FEs} < N(t)$ evaluations remain in the last batch, we evaluate only indices $i \in \{1,\dots,m_{\mathrm{rem}}\}$. Indices $i > m_{\mathrm{rem}}$ receive $+\infty$, so an unscored proposal can never be selected, whatever the objective scale. Greedy selection sets $\tilde{x}_i^{(t+1)} = \tilde{u}_i^{(t)}$ whenever $f(\ell + \tilde{u}_i^{(t)} \odot s) \le f(x_i^{(t)})$. Archive insertion, memory updates, and the reset $\tau_i \leftarrow 0$ all require strict improvement $f(\ell + \tilde{u}_i^{(t)} \odot s) < f(x_i^{(t)})$. A tie increments $\tau_i \leftarrow \tau_i + 1$.

We rerank the updated swarm with the default quicksort before reducing its size according to \eqref{eq:cohort_anneal}. The centroid $m_{\mathrm{new}}^{(t)} = \sum_{i=1}^{\mu(t)} w_i \tilde{x}_i^{(t+1)}$ uses the generation-$t$ count $\mu(t)$ and weights $w_i$. If $N(t+1) < N(t)$ in \eqref{eq:cohort_anneal}, we recompute $m_{\mathrm{lead}}^{(t+1)}$ on the truncated cohort for generation $t+1$. Define $y_w^{(t)} = (m_{\mathrm{new}}^{(t)} - m_{\mathrm{lead}}^{(t)}) / \max(\sigma_q^{(t)}, 10^{-20})$, $c_\sigma = (\mu_{\mathrm{eff}} + 2)/(D + \mu_{\mathrm{eff}} + 5)$, $c_c = (4 + \mu_{\mathrm{eff}}/D)/(D + 4 + 2\mu_{\mathrm{eff}}/D)$, $c_1 = \min\bigl(0.18, 4/((D + 1.3)^2 + \mu_{\mathrm{eff}})\bigr)$, $c_\mu = \min\bigl(1 - c_1, 4(\mu_{\mathrm{eff}} - 2 + 1/\mu_{\mathrm{eff}})/((D + 2)^2 + \mu_{\mathrm{eff}})\bigr)$, $d_\sigma = 1 + 2\max(0, \sqrt{(\mu_{\mathrm{eff}}-1)/(D+1)} - 1) + c_\sigma$, and $\chi_D = \sqrt{D}(1 - \frac{1}{4D} + \frac{1}{21D^2})$. Whenever $\|\tilde{W}^{(t)} y_w^{(t)}\|_2 < 5\chi_D$, we apply the updates \cite{hansen2001cma}
\begin{align}
p_\sigma^{(t+1)} &= (1 - c_\sigma) p_\sigma^{(t)} + \sqrt{c_\sigma(2 - c_\sigma)\mu_{\mathrm{eff}}}\,\tilde{W}^{(t)} y_w^{(t)}, \label{eq:ps_upd}\\
p_c^{(t+1)} &= (1 - c_c) p_c^{(t)} + h_\sigma^{(t)}\sqrt{c_c(2 - c_c)\mu_{\mathrm{eff}}}\, y_w^{(t)}, \label{eq:pc_upd}\\
C^{(t+1)} &= (1 - c_1 - c_\mu) C^{(t)} + c_1\Bigl(p_c^{(t+1)}(p_c^{(t+1)})^\top + (1 - h_\sigma^{(t)})c_c(2 - c_c) C^{(t)}\Bigr) + c_\mu \sum_{i=1}^{\mu(t)} w_i \bar{\delta}_i^{(t)} (\bar{\delta}_i^{(t)})^\top, \label{eq:cov_upd}\\
\sigma_q^{(t+1)} &= \Pi_{[10^{-15},\,0.60]}\!\left(\sigma_q^{(t)} \exp\!\left(\Pi_{[-0.5,\,0.5]}\!\left(\frac{c_\sigma}{d_\sigma}\Bigl(\frac{\|p_\sigma^{(t+1)}\|_2}{\chi_D} - 1\Bigr)\right)\right)\right), \label{eq:sigma_upd}
\end{align}
where $h_\sigma^{(t)} = 1$ when $\|p_\sigma^{(t+1)}\|_2 / \sqrt{1 - (1 - c_\sigma)^{2t}} < (1.4 + \frac{2}{D+1})\chi_D$ and $0$ otherwise. The vector $\bar{\delta}_i^{(t)}$ results from clipping $(\tilde{x}_i^{(t+1)} - m_{\mathrm{lead}}^{(t)})/\max(\sigma_q^{(t)}, 10^{-20})$ in Euclidean norm at $5\chi_D$. If instead $\|\tilde{W}^{(t)} y_w^{(t)}\|_2 \ge 5\chi_D$, we halve the cumulation paths ($p_\sigma^{(t+1)} = \frac{1}{2}p_\sigma^{(t)}$, $p_c^{(t+1)} = \frac{1}{2}p_c^{(t)}$), leave the covariance unchanged ($C^{(t+1)} = C^{(t)}$), and reset $\sigma_q^{(t+1)}$ to the clipped pooled elite spread $\sigma_{\mathrm{reset}} = \Pi_{[10^{-4}, 0.30]}(\operatorname{std}_{\mathrm{flat}}(\tilde{X}_{1:\mu(t)}^{(t+1)}))$ over all $\mu(t)D$ entries of the flattened elite matrix.

The bound $\mu(t) \ge 6$ alone does not guarantee full rank for the sum of sample outer products when $D > 6$. The retention weight $1 - c_1 - c_\mu \ge 0$ can also vanish in low dimension. For example, at $D = 2, N = 44, \mu = 14$, the values $\mu_{\mathrm{eff}} \approx 8.11$, $c_1 = 0.18$, and $c_\mu = 0.82$ give $1 - c_1 - c_\mu = 0$. Positive retention through $(1 - c_1 - c_\mu)C^{(t)}$ helps preserve earlier directions when $c_1 + c_\mu < 1$, a condition that holds for $D \ge 3$ across our cohort sizes.

Periodic spectral clipping bounds the eigenvalues in the regularized cache $(\tilde{U}^{(t)}, \tilde{\Lambda}^{(t)}, \tilde{W}^{(t)})$. Between refreshes this cache must be distinguished from the raw path matrix $C^{(t)}$. Whenever $t \equiv 0 \pmod{K_D}$ with $K_D = \max(1, \lfloor D/10 \rfloor)$, we decompose $\frac{1}{2}(C^{(t+1)} + (C^{(t+1)})^\top)$ as $\tilde{U}\tilde{\Lambda}\tilde{U}^\top$ and clip the eigenvalues to $[10^{-20}, 10^{14}]$. If $\tilde{\lambda}_{\max}/\tilde{\lambda}_{\min} > 10^{13}$ after clipping, we set $\tilde{\lambda}_k \leftarrow \max(\tilde{\lambda}_k, 10^{-13}\tilde{\lambda}_{\max})$ and overwrite $C^{(t+1)}$ with $\tilde{U}\tilde{\Lambda}\tilde{U}^\top$ before updating the cache $(\tilde{U}^{(t+1)}, \tilde{\Lambda}^{(t+1)}, \tilde{W}^{(t+1)}) = (\tilde{U}, \tilde{\Lambda}, \tilde{U}\tilde{\Lambda}^{-1/2}\tilde{U}^\top)$ (for $t \not\equiv 0 \pmod{K_D}$, $(\tilde{U}^{(t+1)}, \tilde{\Lambda}^{(t+1)}, \tilde{W}^{(t+1)}) = (\tilde{U}^{(t)}, \tilde{\Lambda}^{(t)}, \tilde{W}^{(t)})$).

\subsection{Rank-Based Proposals and Success-Rate Adaptation}\label{sec:proposals}

\paragraph{Mode B1 (Ampulla Elliptical Gaussian-Scale-Mixture Proposal)}
In the first stage, each vanguard index $i \in \{1,\dots,\mu(t)\}$ is selected independently with Bernoulli probability $p_{\mathrm{B1}}^{(t)} \in [0.25, 0.85]$ (initially $0.50$). If fewer than $2$ indices are selected, we take the union of the selected set with a uniform $2$-element subset of $\{1,\dots,\mu(t)\}$ drawn without replacement. In this case $2$ or $3$ indices receive B1 in $\mathcal{C}_{\mathrm{amp\text{-}q}}^{(t)}$. We draw $\phi_{q,i} \sim \mathcal{U}(0.70, 1.0)$, $z_i \sim \mathcal{N}(0, I_D)$, and $u_{q,i} = \max(U_{q,i}, 10^{-12})$ with $U_{q,i} \sim \mathcal{U}(0,1)$. The uncrossed proposal centered at $a_{q,i}^{(t)} = \phi_{q,i} m_{\mathrm{lead}}^{(t)} + (1 - \phi_{q,i})\tilde{x}_{\mathrm{cap}(i)}^{(t)}$ takes the following form in terms of the cached factors $\tilde{U}^{(t)}, (\tilde{\Lambda}^{(t)})^{1/2}$
\begin{equation}\label{eq:mode_b1}
\hat{u}_i^{(t)} = a_{q,i}^{(t)} + q_i^{(t)} \sigma_q^{(t)} \tilde{U}^{(t)} (\tilde{\Lambda}^{(t)})^{1/2} z_i, \qquad
q_i^{(t)} = \begin{cases}
0.55 \ln(1 / u_{q,i}), & \text{if } \tau_i^{(t)} > 5,\\
1, & \text{if } \tau_i^{(t)} \le 5.
\end{cases}
\end{equation}

\paragraph{Mode B2 (Stagnation-Triggered Laplace Sampling in the Eigenbasis)}
A posterior index $i \in \{\mu(t)+1,\dots,N(t)\}$ enters Mode B2 if and only if $\tau_i^{(t)} > 14$ and an independent Bernoulli draw with probability $0.25$ succeeds. All remaining vanguard and posterior indices use Mode A. To center the proposal near the agent's local niche, we draw $\phi_{n,i} \sim \mathcal{U}(0.60, 0.95)$ and set
\begin{equation}\label{eq:niche_att}
a_{n,i}^{(t)} = \phi_{n,i} \tilde{x}_i^{(t)} + (1 - \phi_{n,i}) \tilde{x}_{\mathrm{cap}(i)}^{(t)},
\end{equation}
then project into the cached eigenbasis to obtain $\tilde{y}_i^{(t)} = (\tilde{U}^{(t)})^\top \tilde{x}_i^{(t)}$, $\alpha_{n,i}^{(t)} = (\tilde{U}^{(t)})^\top a_{n,i}^{(t)}$, and $\bar{m}^{(t)} = (\tilde{U}^{(t)})^\top m_{\mathrm{lead}}^{(t)}$. With pre-batch progress $\rho^{(t)} = \mathrm{FEs}_{\mathrm{pre}}^{(t)}/\mathrm{MaxFEs}$, the scale for eigen-channel $k \in \{1,\dots,D\}$ is
\begin{equation}\label{eq:char_len}
L_{i,k}^{(t)} = 0.60\,\beta^{(t)} \max\!\Bigl(\bigl|\bar{m}_k^{(t)} - \tilde{y}_{i,k}^{(t)}\bigr|,\, \sigma_q^{(t)}\sqrt{\tilde{\lambda}_k^{(t)}}\Bigr), \qquad \beta^{(t)} = 0.80 - 0.45\,\rho^{(t)},
\end{equation}
where the random inputs to the channel update are independent signs $\varepsilon_{i,k} \sim \mathcal{U}\{\pm 1\}$ and clipped uniforms $u_{n,i,k} = \max(U_{n,i,k}, 10^{-12})$ ($U_{n,i,k} \sim \mathcal{U}(0,1)$). We set $\hat{y}_{i,k}^{(t)} = \alpha_{n,i,k}^{(t)} + \varepsilon_{i,k} \frac{L_{i,k}^{(t)}}{2} \ln(1 / u_{n,i,k})$ and rotate back via $\hat{u}_i^{(t)} = \tilde{U}^{(t)} \hat{y}_i^{(t)}$ before applying \eqref{eq:midpoint_rep}.

\paragraph{Adapting the B1 and crossover probabilities}
Whenever both comparison groups are nonempty, we update the mode probability by $p \leftarrow 0.85 p + 0.15\,\Pi_{[p_{\min}, p_{\max}]}\!\bigl(\mathrm{SR}_1 / (\mathrm{SR}_1 + \mathrm{SR}_2)\bigr)$. The success rate $\mathrm{SR} = \text{mean}(\mathbb{I}_{\mathrm{imp}}) + 10^{-3}$ compares vanguard B1 with vanguard A ($i \le \mu(t)$) on $[0.25, 0.85]$ for $p_{\mathrm{B1}}$, and rotated A with canonical-axis A on $[0.08, 0.80]$ for $p_{\mathrm{eig}}$. The full procedure appears in \cref{tab:covsso}.

\begin{table}[!htbp]
\centering
\caption{CovSSO with rank-based operator allocation and covariance adaptation.}\label{tab:covsso}
\footnotesize
\begin{tabularx}{\linewidth}{@{}rX@{}}
\toprule
\textbf{Step} & \textbf{Mathematical Operation} \\
\midrule
1 & \textbf{Initialization:} Set $N_{\max} = \Pi_{[44,84]}(4D)$, $N_{\min} = \max(18, 6 + \lfloor 3\ln(\max(2,D))\rfloor)$, $N \leftarrow N_{\max}$, $H = 6$, $m_{\mathrm{CR},h} = m_{F,h} = 0.5$ ($\overline{\mathrm{pH}}_h = 10.5$, $\overline{T}_h = 36.8$), $\mathcal{A} \leftarrow \emptyset$, $C = \tilde{U} = \tilde{\Lambda} = \tilde{W} = I_D$, $\sigma_q = 0.22$, $p_\sigma = p_c = 0$, $p_{\mathrm{B1}} = 0.50$, $p_{\mathrm{eig}} = 0.35$. Sample $\tilde{x}_i \sim \mathcal{U}(0,1)^D$, evaluate $x_i = \ell + \tilde{x}_i \odot s$ (recording $x_{\mathrm{best}}$ on every strict global record), sort swarm by objective value via deterministic default quicksort, and set $\tau_i = 0$. \\
2 & \textbf{Dynamic Rank Stratification \& Memory Sampling:} While $\mathrm{FEs} < \mathrm{MaxFEs}$, increment $t \leftarrow t + 1$, set $\mu = \min(N, \max(6, \lfloor N/3\rfloor))$, compute $m_{\mathrm{lead}}$ via \eqref{eq:mlead}, and sample $(\eta_i, \theta_i)$ for $i=1,\dots,N$ via \eqref{eq:eta_theta}. \\
3 & \textbf{Stratified Proposals \& Masked Evaluation:} Assign vanguard Mode B1 ($i \le \mu$, initial rate $p_{\mathrm{B1}}$, unioning a uniform $2$-subset if $<2$ drawn) via \eqref{eq:mode_b1}, posterior Mode B2 ($i > \mu$, $\tau_i > 14$, rate $0.25$) via \eqref{eq:niche_att}--\eqref{eq:char_len}, and Mode A (all remaining indices) via \eqref{eq:chem_drift}--\eqref{eq:eigen_xover}. Apply midpoint repair \eqref{eq:midpoint_rep}; evaluate the first $m_{\mathrm{rem}} = \min(N, \mathrm{MaxFEs} - \mathrm{FEs})$ trials and mask any $i > m_{\mathrm{rem}}$ with $+\infty$. \\
4 & \textbf{Memory, Archive \& Selection:} Update $(m_{\mathrm{CR},k_{\mathrm{mem}}}, m_{F,k_{\mathrm{mem}}})$ from strictly improved Mode-A trials via \eqref{eq:mem_upd}, update $p_{\mathrm{B1}}$ and $p_{\mathrm{eig}}$ when paired subsets are non-empty, append strictly improved parents to $\mathcal{A}$ (subsampling to $N_{\max}$ if needed), replace $\tilde{x}_i \leftarrow \tilde{u}_i$ when $f_{\mathrm{trial},i} \le f_i$, set $\tau_i \leftarrow 0$ on strict improvement ($\tau_i \leftarrow \tau_i + 1$ otherwise), and re-sort swarm via default quicksort. \\
5 & \textbf{Covariance Update, Spectral Cache Refresh \& Termination:} If $\|\tilde{W} y_w\|_2 < 5\chi_D$, update $(p_\sigma, p_c, C, \sigma_q)$ using pre-shrinkage $m_{\mathrm{new}}$ via \eqref{eq:ps_upd}--\eqref{eq:sigma_upd}; otherwise halve $(p_\sigma, p_c)$, retain $C$ unchanged, and reset $\sigma_q$ to clipped pooled elite spread. Refresh cached $(\tilde{U}, \tilde{\Lambda}, \tilde{W})$ every $K_D = \max(1, \lfloor D/10\rfloor)$ generations, shrink $N$ via \eqref{eq:cohort_anneal} (recomputing $m_{\mathrm{lead}}$ if $N$ decreases), and repeat Steps 2--5 until $\mathrm{FEs} = \mathrm{MaxFEs}$. Return first-hit global record $x_{\mathrm{best}}$ (with constraint residuals $g(x_{\mathrm{best}})$ on constrained models) and final rank-1 vector $x_1$. \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Selection Probabilities, Invariance, and Computational Cost}\label{sec:theory}

The next corollary gives each vanguard member's exact marginal probability of entering B1 after the safeguard adds a uniform $2$-element subset by union whenever fewer than two Bernoulli draws succeed.
\begin{corollary}\label{cor:b1_prob}
Fix generation $t$ with vanguard size $\mu = \mu(t) \ge 2$ and first-stage Bernoulli parameter $p = p_{\mathrm{B1}}^{(t)} \in [0,1]$. Let $B_1, \dots, B_\mu \stackrel{\mathrm{i.i.d.}}{\sim} \mathrm{Bernoulli}(p)$ define $\mathcal{C}_0 = \{j \in \{1,\dots,\mu\} : B_j = 1\}$, and let $\mathcal{C}_{\mathrm{amp\text{-}q}}^{(t)} = \mathcal{C}_0$ if $|\mathcal{C}_0| \ge 2$ and $\mathcal{C}_{\mathrm{amp\text{-}q}}^{(t)} = \mathcal{C}_0 \cup \mathcal{J}$ if $|\mathcal{C}_0| \le 1$, where $\mathcal{J}$ is drawn uniformly without replacement from all $\binom{\mu}{2}$ two-element subsets of $\{1,\dots,\mu\}$ independently of $(B_1,\dots,B_\mu)$. Then for every $i \in \{1,\dots,\mu\}$,
\begin{equation}\label{eq:b1_realized_prob}
\mathbb{P}\bigl(i \in \mathcal{C}_{\mathrm{amp\text{-}q}}^{(t)}\bigr) = p + \frac{2}{\mu}\Bigl[(1 - p)^\mu + (\mu - 1)p(1 - p)^{\mu - 1}\Bigr],
\end{equation}
which strictly exceeds $p$ for every $p \in [0,1)$ (evaluating at $\mu = 6$ to $0.408203125$ for $p = 0.25$ and $0.53125$ for $p = 0.50$).
\end{corollary}
\begin{proof}
Fix $i \in \{1,\dots,\mu\}$ and let $S_{-i} = \sum_{j \neq i} B_j \sim \mathrm{Binomial}(\mu - 1, p)$, independent of $B_i$ and $\mathcal{J}$. Individual $i$ enters $\mathcal{C}_{\mathrm{amp\text{-}q}}^{(t)}$ in one of two disjoint ways. Either $B_i = 1$, which has probability $p$, or $B_i = 0$, the safeguard triggers ($|\mathcal{C}_0| = S_{-i} \le 1$), and $i \in \mathcal{J}$. For the second event, $\mathbb{P}(i \in \mathcal{J}) = \binom{\mu - 1}{1}/\binom{\mu}{2} = \frac{2}{\mu}$ independently of $(B_i, S_{-i})$, and $\mathbb{P}(B_i = 0,\, S_{-i} \le 1) = (1 - p)\bigl[(1 - p)^{\mu - 1} + (\mu - 1)p(1 - p)^{\mu - 2}\bigr] = (1 - p)^\mu + (\mu - 1)p(1 - p)^{\mu - 1}$. Adding the two probabilities proves \eqref{eq:b1_realized_prob}. For $p \in [0,1)$, we have $(1 - p)^\mu > 0$, so $\mathbb{P}(i \in \mathcal{C}_{\mathrm{amp\text{-}q}}^{(t)}) > p$.
\end{proof}

The distinction in \cref{cor:b1_prob} matters in two ways. Consider first the dependence between indicators for every $\mu \ge 3$ and $p \in (0,1)$. CovSSO uses $\mu(t) \ge 6$ and $p_{\mathrm{B1}}^{(t)} \in [0.25, 0.85]$. At the degenerate boundary $\mu = 2$, both indicators equal $1$ almost surely and are trivially independent. In the stated nondegenerate range, the post-safeguard indicators $\{\mathbb{I}(i \in \mathcal{C}_{\mathrm{amp\text{-}q}}^{(t)})\}_{i=1}^\mu$ are mutually dependent because they share the event $|\mathcal{C}_0| \le 1$. Truncation in the last batch ($m_{\mathrm{rem}} < N(t)$ in Step~3 of \cref{tab:covsso}) introduces a third quantity, the fraction actually evaluated under B1. We report it alongside the initial draw rate and the realized inclusion rate in \cref{sec:hybrid_factorial}.

\paragraph{Interpreting the sampling controls}
For B2, the ideal one-coordinate proposal is Laplace with scale $L_k/2$. \ref{sec:laplace} derives the two-sided tail ratio relative to a Gaussian of equal variance and the second moment after clipping at $u = \max(U, 10^{-12})$.
The clipped second moment in \eqref{eq:clipped_second_moment} and the midpoint repair in \eqref{eq:midpoint_rep} explain why the Gaussian controls with $\mathcal{N}(0, L_{i,k}^2/2)$ and $0.55\sqrt{2}$ match the variances of the unclipped continuous laws only \emph{nominally}. At $a = \ln(10^{12}) \approx 27.631$, the correction term is $(a+1)e^{-a} \approx 2.86\times 10^{-11}$ before box repair. The result in \cref{thm:laplace} describes only the one-dimensional marginal proposal law of B2. In Mode B1, the same scalar $q_i^{(t)}$ multiplies every component of the transformed Gaussian direction in \eqref{eq:mode_b1}. The marginal law alone implies neither basin escape nor convergence without favorable alignment with descent and survival under greedy selection.

The following proposition states when CovSSO is scale invariant in real arithmetic and proves fixed-input, one-step proposal non-equivariance on strictly interior configurations for every non-monomial orthogonal matrix $Q \in O(D)$.
\begin{proposition}\label{prop:invariance}
Fix a pseudorandom stream, a deterministic tie-breaking permutation depending only on objective comparisons, and a deterministic symmetric eigenbasis selector. Let $T_{a,b}(u) = b + a \odot u$ map $[0,1]^D$ onto $\Omega_{a,b} = \prod_{j=1}^D [b_j, b_j + a_j]$ ($a \in \mathbb{R}_{>0}^D, b \in \mathbb{R}^D$), and for $f_0 : [0,1]^D \to \mathbb{R}$ set $f_{a,b,\alpha,\beta}(x) = \alpha f_0\bigl((x - b) \oslash a\bigr) + \beta$ ($\alpha > 0, \beta \in \mathbb{R}$). In exact real arithmetic (without fixed output floor clipping), CovSSO (\cref{tab:covsso}) produces identical normalized populations $\{\tilde{x}_i^{(t)}\} \subset [0,1]^D$ and metric states $(C^{(t)}, \tilde{U}^{(t)}, \tilde{\Lambda}^{(t)}, p_\sigma^{(t)}, p_c^{(t)})$ on $(f_{a,b,\alpha,\beta}, \Omega_{a,b})$ and $(f_0, [0,1]^D)$. Conversely, for every $D \ge 2$ and every non-monomial orthogonal matrix $Q \in O(D)$, the fixed-input one-step Mode-A proposal operator of CovSSO (\cref{tab:covsso}) fails to commute with rigid rotations $R_Q(u) = \frac{1}{2}\mathbf{1} + Q(u - \frac{1}{2}\mathbf{1})$, even on strictly interior configurations that never trigger boundary repair \eqref{eq:midpoint_rep}.
\end{proposition}
\begin{proof}
All internal states evolve in $[0,1]^D$. The physical bounds enter only through $x_i^{(t)} = b + a \odot \tilde{x}_i^{(t)}$, so $(x_i^{(t)} - b) \oslash a = \tilde{x}_i^{(t)}$ and $f_{a,b,\alpha,\beta}(x_i^{(t)}) = \alpha f_0(\tilde{x}_i^{(t)}) + \beta$. Because $\alpha > 0$, all strict comparisons, non-strict comparisons, and ties are preserved, as is membership in $\mathcal{S}_{\mathrm{chem}}^{(t)}$. When $\mathcal{S}_{\mathrm{chem}}^{(t)} \neq \emptyset$, the memory weights in \eqref{eq:mem_upd} satisfy
\begin{equation}\label{eq:scale_cancel}
\frac{f_{a,b,\alpha,\beta}(x_i^{(t)}) - f_{a,b,\alpha,\beta}(u_i^{(t)})}{\sum_{k \in \mathcal{S}_{\mathrm{chem}}^{(t)}} \bigl(f_{a,b,\alpha,\beta}(x_k^{(t)}) - f_{a,b,\alpha,\beta}(u_k^{(t)})\bigr)} = \frac{\alpha \Delta f_{0,i}^{(t)}}{\sum_{k \in \mathcal{S}_{\mathrm{chem}}^{(t)}} \alpha \Delta f_{0,k}^{(t)}} = \frac{\Delta f_{0,i}^{(t)}}{\sum_{k \in \mathcal{S}_{\mathrm{chem}}^{(t)}} \Delta f_{0,k}^{(t)}}.
\end{equation}
Induction on $t$ now gives identical normalized trajectories. In IEEE-754 arithmetic, dyadic scalings $a_j = 2^{k_j}, b = 0, \alpha = 2^m, \beta = 0$ remain bit-exact in the absence of underflow, overflow, or clipping at a fixed floor. Non-dyadic translations $b \neq 0$ introduce rounding drift.

For the fixed-input, one-step counterexample, take any non-monomial $Q \in O(D)$. Some column $k$ then has $Q_{m,k} \neq 0$ for an index $m \neq k$. Choose the strictly interior parent and guide $\tilde{x}_i^{(t)} = \tilde{x}_{\mathrm{cap}(i)}^{(t)} = \frac{1}{2}\mathbf{1}$, the interior donors $\tilde{x}_{r_1}^{(t)} = \frac{1}{2}\mathbf{1} + \frac{1}{8}e_k$ and $\tilde{z}_{r_2}^{(t)} = \frac{1}{2}\mathbf{1} - \frac{1}{8}e_k$, and parameters $\theta_i^{(t)} = 1$ and $\eta_i^{(t)} < 1$. The mutant is $\tilde{v} = \frac{1}{2}\mathbf{1} + \frac{1}{4}e_k$. Use the rank-1 canonical mask $M = e_k$ in the canonical-axis branch (probability $1 - p_{\mathrm{eig}}^{(t)} \ge 0.20 > 0$, with the mask realized when $j_{\mathrm{rand}} = k$ and $U_{i,j} \ge \eta_i^{(t)}$ for $j \neq k$) of \eqref{eq:eigen_xover}. Since $\|\frac{1}{4}Q e_k\|_\infty \le \|\frac{1}{4}Q e_k\|_2 = \frac{1}{4}$, all five vectors $\tilde{x}$, $\tilde{v}$, $R_Q(\tilde{v}) = \frac{1}{2}\mathbf{1} + \frac{1}{4}Q e_k$, $u^{(1)} = R_Q(M \odot \tilde{v} + (\mathbf{1} - M)\odot \tilde{x}) = \frac{1}{2}\mathbf{1} + \frac{1}{4}Q e_k$, and $u^{(2)} = M \odot R_Q(\tilde{v}) + (\mathbf{1} - M)\odot R_Q(\tilde{x}) = \frac{1}{2}\mathbf{1} + \frac{1}{4}Q_{k,k} e_k$ lie in the closed cube $[\frac{1}{4}, \frac{3}{4}]^D \subset (0,1)^D$. They are strictly inside $(0,1)^D$ and require no boundary repair. Nevertheless, $u_m^{(1)} = \frac{1}{2} + \frac{1}{4}Q_{m,k} \neq \frac{1}{2} = u_m^{(2)}$.

The construction extends to the post-selection states. Choose $f_0$ so that $f_0(\tilde{v}) < f_0(\tilde{x})$ and impose $f_0(R_Q^{-1}(u^{(2)})) > f_0(\tilde{x})$ when $Q_{k,k} \neq 0$. When $Q_{k,k} = 0$, the identity $u^{(2)} = \frac{1}{2}\mathbf{1} = R_Q(\tilde{x})$ leaves the rotated state at $R_Q(\tilde{x}) \neq R_Q(\tilde{v}) = u^{(1)}$ regardless of whether ties are accepted. Thus the post-selection states differ in both cases.
\end{proof}

The following proposition bounds CovSSO's expected amortized cost in internal arithmetic operations and its working memory.
\begin{proposition}\label{prop:complexity}
Assume $D \ge 2$, cohort bounds $18 \le N_{\min} \le N(t) \le N_{\max} = \Pi_{[44,84]}(4D)$, and evaluation budget $\mathrm{MaxFEs} \ge N_{\max}$. Excluding objective evaluations, full checkpoint trace recording, and parallel worker copies, CovSSO (\cref{tab:covsso}) requires $\mathcal{O}(\mathrm{MaxFEs}\cdot D^2)$ expected amortized arithmetic operations and $\mathcal{O}(N_{\max} D + D^2)$ working memory words.
\end{proposition}
\begin{proof}
Initialization evaluates $N_{\max}$ points and takes $\mathcal{O}(N_{\max} D)$ setup operations. In generation $t$, rejection sampling for $\mathcal{C}^+(\bar{\theta}_{h_i}, 0.1)$ ($\bar{\theta}_{h_i} \ge 0.05$, acceptance probability $\ge \frac{1}{2} + \frac{1}{\pi}\arctan(0.5) > 0.647$) and the donor index $r_2 \notin \{i, r_1\}$ ($|\mathcal{U}^{(t)}| \ge N_{\min} \ge 18$, acceptance probability $\ge 16/18$) takes $\mathcal{O}(1)$ expected trials per agent. Parameter sampling, masking, selection, and sorting therefore cost $\mathcal{O}(N(t) D + N(t)\log N(t))$ expected operations. The basis transforms using $\tilde{U}^{(t)} \in \mathbb{R}^{D \times D}$ and the covariance updates \eqref{eq:ps_upd}--\eqref{eq:cov_upd} cost $\mathcal{O}(N(t) D^2)$ operations. A dense symmetric eigendecomposition costs $\mathcal{O}(D^3)$ once every $K_D = \max(1, \lfloor D/10 \rfloor)$ generations, or $\mathcal{O}(D^3 / K_D) = \mathcal{O}(D^2) \le \mathcal{O}(N(t) D^2)$ per generation on average. Every full generation consumes $N(t) \ge N_{\min}$ evaluations. At most one final, partial generation proposes $N(T) \le N_{\max} \le \mathrm{MaxFEs}$ candidates. Summing $\mathcal{O}(N(t) D^2)$ over all generations gives an expected internal cost of $\mathcal{O}(\mathrm{MaxFEs}\cdot D^2)$ ($\mathcal{O}(D^3)$ when $\mathrm{MaxFEs} = 1000D$). The active arrays and $(C, \tilde{U}, \tilde{W})$ occupy $\mathcal{O}(N_{\max} D + D^2)$ words.
\end{proof}

\section{Experimental Protocol and Multi-Protocol Benchmark Evaluation}\label{sec:experiments}

\subsection{Benchmark Suites, Baseline Implementations, and Cross-Platform Provenance}\label{sec:setup}

All primary 30-seed experiments ($202601$--$202630$) and the main hybrid and factorial tables (\cref{tab:protocol_ranks}--\cref{tab:eng_stats}) use the \textbf{Cooperlake Reference Stack}. It consists of Python 3.12.3, NumPy 1.26.4, SciPy 1.15.3, Opfunu 1.2.0, Enoppy 1.0.0, MEALPY 3.1.0, Hansen's CMA-ES library 4.6.0, and the single-threaded OpenBLAS Cooperlake kernel. We checked bitwise reproducibility on two distinct x86\_64 hosts. To measure sensitivity to the compiler, SIMD reductions, and BLAS/LAPACK versions, we independently repeated all hybrid, held-out factorial, and telemetry experiments on a second single-threaded Linux x86\_64 system. This \textbf{Xeon Validation Stack} uses an Intel Xeon 6985P-C, Python 3.11.2, GCC 12.2.0, NumPy 2.1.3 with Highway SIMD reductions, SciPy 1.15.2, and OpenBLAS 0.3.27 with the Haswell dynamic kernel. The companion release includes lock specifications for both environments.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \textbf{Cross-platform sensitivity and the first divergence.} We divided the $13{,}530$ primary Cooperlake trajectories between an AMD Ryzen 9 9950X ($3{,}690$ runs) and an Intel/RTX 5090 host ($9{,}840$ runs), with no overlap in run keys. The hosts agreed bit for bit on $90/90$ shared smoke-test trajectories. We then replayed all $3{,}150/3{,}150$ hybrid, factorial, and telemetry trajectories in full on both hosts and obtained $100\%$ bitwise agreement.

We compared Xeon (NumPy 2.1.3 / OpenBLAS 0.3.27) with Cooperlake (NumPy 1.26.4 / OpenBLAS Cooperlake) on these $3{,}150$ runs. The stacks returned identical terminal float64 values on $525/3{,}150$ runs ($268/1{,}230$ LSHADE-SPACMA, $257/1{,}800$ factorial, $0/120$ telemetry). Rounding differences at evaluation $1$ affected $140/1{,}230$ LSHADE-SPACMA runs and $45/1{,}800$ rotated CEC 2014 factorial runs (30D $F_1$, $15$ runs, 30D $F_{17}$, $5$ runs, and 20D $F_{23}$, $25$ runs).

We measured gaps in IEEE-754 float64 units in the last place (ULPs) separately for post-bias error $e = f(x)-f^*$ and raw objective $f(x) = e+f^*$. For LSHADE-SPACMA, $e$ differed by $1$--$2$ ULPs on $39/140$ runs and by $3$--$112$ ULPs ($>2$ ULPs) on $101/140$ runs. The peak of $112$ ULPs occurred on 10D CEC 2022 $F_3$ (Schaffer's $F_7$, $f^*=600$, seed $202612$). The errors were $165.8312638513321$ on Xeon and $165.83126385133528$ on Cooperlake ($|\Delta e| = 3.18\times 10^{-12}$, scaled difference $1.92\times 10^{-14}$). For the raw objective $f(x)$ ($765.8312638513321$ vs.\ $765.83126385133528$, with a $4\times$ larger binary exponent unit), the gaps were $1$--$2$ ULPs on $69/140$ runs and $3$--$28$ ULPs on $71/140$ runs (scaled $4.16\times 10^{-15}$). Of the $45$ factorial differences at evaluation $1$, $0/45$ exceeded $2$ ULPs on either scale. The post-bias counts were $25$ at $1$ ULP and $20$ at $2$ ULPs (maximum scaled difference $3.30\times 10^{-16}$). The raw counts were $40$ at $1$ ULP and $5$ at $2$ ULPs.

For 20D CEC 2022 $F_4$ (seed $202601$), the archive lets us trace the first divergence at three levels of detail. The 51-grid curve and 480-generation summaries record $\mathrm{FE}$, $N(t)$, diversity, rank-$1$ coordinate $x_{1,1}$, cohort mean error, and best error. Cooperlake per-slot arrays were unavailable for generations $1$--$30$. The two stacks agreed bit for bit at $\mathrm{FE}=1$ ($442.343287448424$) and at the end of generation $1$ ($\mathrm{FE}=80$, $\max|\Delta|=0$). All absolute differences between summary states were $\le 1.74\times 10^{-8}$ (observed maximum $1.734\times 10^{-8}$) through generation $35$. The gap was $\approx 2.26\times 10^{-9}$ at the $\mathrm{FE}=2{,}400$ grid checkpoint ($134.8745374817$ on Xeon vs.\ $134.8745374839$ on Cooperlake).

Generation $30$ ended at $\mathrm{FE}=2{,}296$. For all $362$ paired evaluations saved by slot in generations $31$--$35$ ($\mathrm{FE}=2{,}297$ through $2{,}658$ inclusive, with generation $31$ ending at $\mathrm{FE}=2{,}369$), both stacks gave identical acceptance masks, post-sort ranks, and B1 recipient sets ($|\Delta f_{\mathrm{parent}}| \le 3.40\times 10^{-7}$, $|\Delta f_{\mathrm{trial}}| \le 4.86\times 10^{-7}$). No parent--trial comparison was a near tie in generations $31$--$37$ ($\min_i |f(u_i)-f(x_i)| \approx 8.50\times 10^{-3}$ on Cooperlake, $\approx 4.43\times 10^{-2}$ on Xeon). The two stored $20\times 20$ covariance matrices for generation $35$ ($\mathrm{FE}=2{,}658$) satisfy $\max_{i,j}\bigl|(C_{\mathrm{Xeon}}^{(35)}-C_{\mathrm{Coop}}^{(35)})_{ij}\bigr| \approx 6.0036\times 10^{-10}$. Cooperlake first evaluated a lower leader, $130.00797194$, at $\mathrm{FE}=2{,}750$ ($0$-based slot $19$ in generation $37$). This generation ended at $\mathrm{FE}=2{,}802$ and the $\mathrm{FE}=2{,}800$ grid checkpoint captured the change. At the terminal budget $\mathrm{FE}=20{,}000$, the errors were $13.9294217615$ on Xeon and $15.9193398757$ on Cooperlake.

Write $\tilde{C}_{\mathrm{cache}}^{(t)} = \tilde{U}^{(t)}\tilde{\Lambda}^{(t)}(\tilde{U}^{(t)})^\top$ for the cached spectral covariance. It may differ from the current $C^{(t)}$ between spectral refreshes every $K_D$ generations or after eigenvalue clipping in Step~5 of \cref{tab:covsso}. Under \eqref{eq:mode_b1}, the unscaled Gaussian direction $\tilde{U}^{(t)}(\tilde{\Lambda}^{(t)})^{1/2} z_i$ ($z_i \sim \mathcal{N}(0,I_D)$) has law $\mathcal{N}(0, \tilde{C}_{\mathrm{cache}}^{(t)})$. Conditional on $(a_{q,i}^{(t)}, q_i^{(t)}, \sigma_q^{(t)}, \tilde{C}_{\mathrm{cache}}^{(t)})$, the unprojected B1 proposal $\hat{u}_i^{(t)}$ has law $\mathcal{N}\bigl(a_{q,i}^{(t)},\, (q_i^{(t)}\sigma_q^{(t)})^2 \tilde{C}_{\mathrm{cache}}^{(t)}\bigr)$. Since \eqref{eq:mode_b1} does not fix eigenvector signs, reversing $\tilde{u}_k^{(t)} \mapsto -\tilde{u}_k^{(t)}$ preserves both $\tilde{C}_{\mathrm{cache}}^{(t)}$ and the conditional Gaussian law ($-z_{i,k} \stackrel{d}{=} z_{i,k}$). For a fixed pseudorandom stream, however, the reversal reflects the realized trial step along $\tilde{u}_k^{(t)}$.

We tested all $20$ single-column sign reversals on Cooperlake after the 17th eigendecomposition ($\mathrm{FE}=2{,}658$). \emph{Only} column $13$ ($0$-based index $12$) reproduced all $144$ Xeon acceptance decisions and post-sort ranks in generations $36$--$37$ ($|\Delta f_{\mathrm{trial}}| \le 4.91\times 10^{-7}$ vs.\ $>80$ for every other column). Only $0$-based slot $4$ changed acceptance in generation $36$, and $6$ slots changed in generation $37$. That reversal also reproduced the exact Xeon terminal error $13.929421761487106$. Standard QR and divide-and-conquer symmetric eigensolvers give matching column signs on the same saved generation-$35$ matrix. Accumulated matrix differences and the solver environment jointly determine when an uncanonicalized sign changes. The reversal suffices for this seed. It neither identifies a unique cause nor explains all $3{,}150$ cross-stack trajectories. We call a mechanistic contrast \emph{platform-robust} only when both the Holm-adjusted direction and the order-statistic confidence interval for the median difference agree across the two stacks and independent seed batches.
\item \textbf{Unconstrained suites and Opfunu v1.2.0 operators (36 settings).} We use Opfunu (v1.2.0) \cite{thieu2024opfunu} to test all $12$ IEEE CEC 2022 functions ($F_1$ unimodal, $F_2$--$F_5$ basic multimodal, $F_6$--$F_8$ hybrid, and $F_9$--$F_{12}$ composition) on $[-100,100]^D$ at $D = 10$ ($\mathrm{MaxFEs} = 10{,}000$) and $D = 20$ ($\mathrm{MaxFEs} = 20{,}000$). We also test $12$ IEEE CEC 2017 functions at $D = 30$ ($\mathrm{MaxFEs} = 30{,}000$) under Opfunu's contiguous 29-function indexing. These comprise unimodal $F_1$ (Bent Cigar), basic multimodal $F_3$--$F_7$ (shifted-rotated Rosenbrock $F_3$, shifted-rotated Rastrigin $F_4$, shifted Schaffer's $F_7$ as $F_5$, Lunacek Bi-Rastrigin $F_6$, and nominally non-continuous Rastrigin $F_7$), hybrid $F_{10}, F_{12}, F_{14}$, and composition $F_{20}, F_{22}, F_{24}$.

Inspecting the operators and checking 34 points per instance revealed two features of Opfunu v1.2.0 that must not be generalized to the official C competition binaries. First, Opfunu v1.2.0's classes labeled non-continuous Rastrigin (CEC 2022 $F_4$ and CEC 2017 $F_7$) evaluate smooth, continuous shifted-scaled-rotated Rastrigin $z = M\bigl(0.0512(x - x_{\mathrm{shift}})\bigr)$, $f(x) - f^* = \sum_{j=1}^D (z_j^2 - 10\cos(2\pi z_j) + 10)$ with neither coordinate rounding nor step discontinuities (discrepancy $\le 3.98\times 10^{-13}$). Second, Opfunu v1.2.0's CEC 2022 $F_3$ and CEC 2017 $F_5$ evaluate Schaffer's $F_7$ on the unrotated shifted vector $x - x_{\mathrm{shift}}$ without multiplying by $M$. CEC 2022 $F_5$ does multiply by $M$ before evaluating Levy. The 30D group differs from the 10D/20D CEC 2022 groups in both dimension and suite year under a finite budget of $1000D$. Cross-group differences therefore reflect both effects.
\item \textbf{Primary comparators, protocols CB and V1, and statistical tests.} We compare formula-based SSO \eqref{eq:sso_vel} ($N=50$) and CovSSO with six MEALPY (v3.1.0) \cite{thieu2023mealpy} baselines. These are LDW-PSO \cite{shi1998ldwpso}, QDPSO \cite{sun2004qpso}, GWO \cite{mirjalili2014gwo}, MPA \cite{faramarzi2020mpa}, RIME \cite{su2023rime} ($N=50$), and budget-scaled L-SHADE \cite{tanabe2014lshade} ($N_{\mathrm{init}} = \min(\max(18D, 36), \max(60, \lfloor\mathrm{MaxFEs}/120\rfloor)) = 83, 166, 250$ at $D = 10, 20, 30$ and $36, 54, 72, 83$ for the primary engineering problems with $D = 2, 3, 4, 7$). We also test uncapped $18D$ in \cref{sec:hybrid_factorial}. The ninth solver is Hansen's CMA-ES (v4.6.0) \cite{hansen2001cma} ($z_0 \sim \mathcal{U}(0.2, 0.8)^D$, $\sigma_0 = 0.3$), with its native reflective bound transformation on $[\ell, u]$. We floor unconstrained terminal errors at $\max(f(x_{\mathrm{best}}) - f^*, 10^{-16})$.

Our primary \textbf{Protocol CB} requires every solver to exhaust $100\%$ of the budget. We extend L-SHADE's epoch cap to $10{,}000$ and deterministically restart CMA-ES with seed $+ 10^5 r$ until $\mathrm{MaxFEs}$. \textbf{Protocol V1} uses single-run package defaults. L-SHADE stops early at $8{,}785, 17{,}439, 26{,}086$ FEs and CMA-ES stops early in $947/1{,}230$ runs. The two protocols cover $13{,}530$ distinct primary runs and $738$ median curves. We never pool them.

Per-problem Friedman ranks \cite{friedman1937ranks} and boldface row leaders use \emph{exact rational sample means} $\bar{y}_{p,a}^{\mathbb{Q}} = \frac{1}{30}\sum_{r=1}^{30} \mathbb{Q}(y_{p,a,r})$. Pairwise Win/Tie/Loss decisions use two-sided, tie-corrected Mann--Whitney $U$ tests ($\alpha = 0.05$) and Vargha--Delaney $A_{12} = 1 - U/900$. We also report within-opponent Holm-adjusted Mann--Whitney counts \cite{holm1979simple} and Holm-adjusted counts from seed-paired Wilcoxon signed-rank tests \cite{wilcoxon1945individual}, with direction determined by zero-dropped $W^-$ vs.\ $W^+$. We check the joint $96$/$40$-test Holm families for the full groups and repeat the analysis on disjoint holdout seeds.
\end{itemize}

\subsection{Overall Rank Audit, Non-Equivalence Inference, and Problem-Drop Sensitivity}\label{sec:rank_summary}

Each block of \cref{tab:protocol_ranks} lists Protocol CB first. The table reports Friedman ranks based on exact rational means, tie-corrected omnibus Friedman $\chi_F^2$ statistics, and unadjusted two-sided Mann--Whitney Win/Tie/Loss counts ($+/=/-$ at $\alpha = 0.05$). All omnibus $\chi_F^2$ tests reject equality of mean ranks ($p \le 1.6 \times 10^{-4}$). For the $n=5$ engineering models, $M = 10^6$ within-problem rank permutations at seed $377$ give $\hat{p}_{+1} = 1.0 \times 10^{-6}$ under CB and $2.0 \times 10^{-6}$ under V1. Rejection tells us only that at least two of the nine solvers differ. It does not identify a pairwise winner among the leading solvers.

Under Protocol CB, L-SHADE ranks first on 10D CEC 2022 ($1.833$ vs.\ $2.292$ for CovSSO and $3.042$ for restarted CMA-ES). CovSSO has the lowest sample mean rank among the nine solvers on 20D CEC 2022 ($2.083$ vs.\ $2.167$ and $3.083$), 30D CEC 2017 ($1.833$ vs.\ $2.250$ and $2.083$), and constrained engineering ($2.000$ vs.\ $2.400$ and $2.600$ with exact rational means, $2.100$ vs.\ $2.300$ and $2.600$ with IEEE-754 float64 means). Under Protocol V1, where baselines can stop early, CovSSO ranks first in all four groups at $1.667, 1.833, 1.583, 1.800$.

Under CB, cross-problem paired Wilcoxon tests with Holm adjustment over 8 opponents reject parity in favor of CovSSO over SSO, LDW-PSO, QDPSO, GWO, and RIME ($p_{\mathrm{Holm}} = 0.0039$ on $D=10, 20, 30$) and over MPA on $D=20, 30$ ($p_{\mathrm{Holm}} = 0.0278, 0.0039$, with $p_{\mathrm{Holm}} = 0.0220, 0.0039$ for per-problem rank differences). The Holm-adjusted $p$-values for L-SHADE ($0.3691, 0.9697, 0.6772, 1.0000$ on problem means, $0.6777, 1.0000, 0.6855, 1.0000$ on per-problem ranks) and restarted CMA-ES ($0.3691, 0.4668, 0.2588, 1.0000$ on means, $0.6777, 0.5137, 0.6938, 1.0000$ on ranks) are nonsignificant. Leading the sample ranks on 20D, 30D, and engineering does not establish cross-suite statistical superiority. Nonsignificance does not establish equivalence.

The 20D lead is sensitive to leaving out a single problem. With a margin of $1/12 = 0.0833$, CovSSO leads outright in $6/12$ subsets and ties L-SHADE in $5/12$. Their ranks reverse to $2.091$ vs.\ $1.909$ when we omit $F_1$. The 30D ranking is more stable, with $11/12$ outright leads and $1/12$ tie with CMA-ES when we omit $F_{10}$.

\begin{table}[!htbp]
\centering
\caption{Exact-rational-mean Friedman ranks, tie-corrected omnibus Friedman $\chi_F^2$ ($p$-value), and per-problem two-sided un-bypassed Mann--Whitney Win/Tie/Loss counts ($+/=/-$ of CovSSO vs.\ each baseline at $\alpha=0.05$, $30$ seeds) under primary \textbf{Protocol CB} ($100\%$ budget exhaustion) and package-default \textbf{Protocol V1}. Lowest exact mean rank in each row is boldfaced.}\label{tab:protocol_ranks}
\footnotesize
\setlength{\tabcolsep}{2.4pt}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}l c c c c c c c c c c c@{}}
\toprule
\textbf{Suite ($D$, $n$)} & \textbf{Prot.} & \textbf{SSO} & \textbf{LDW-PSO} & \textbf{QDPSO} & \textbf{GWO} & \textbf{MPA} & \textbf{RIME} & \textbf{L-SHADE} & \textbf{CMA-ES} & \textbf{CovSSO} & \textbf{$\chi_F^2$ ($p$-val) / Budget} \\
\midrule
CEC22 ($10$, $12$) & CB & 8.750 & 7.500 & 5.500 & 6.833 & 4.083 & 5.167 & \textbf{1.833} & 3.042 & 2.292 & $73.63$ ($9.3\!\times\!10^{-13}$) \\
\hspace{4pt}W/T/L & CB & 12/0/0 & 12/0/0 & 10/2/0 & 11/1/0 & 10/1/1 & 10/2/0 & 4/5/3 & 6/5/1 & --- & $10\text{k}$ exact \\
CEC22 ($10$, $12$) & V1 & 8.750 & 7.333 & 5.167 & 6.750 & 3.917 & 4.833 & 2.250 & 4.333 & \textbf{1.667} & $68.67$ ($9.1\!\times\!10^{-12}$) \\
\hspace{4pt}W/T/L & V1 & 12/0/0 & 12/0/0 & 10/2/0 & 11/1/0 & 10/1/1 & 10/2/0 & 9/2/1 & 7/5/0 & --- & $10\text{k}$ cap \\
\midrule
CEC22 ($20$, $12$) & CB & 8.750 & 7.750 & 5.500 & 7.167 & 3.750 & 4.750 & 2.167 & 3.083 & \textbf{2.083} & $77.44$ ($1.6\!\times\!10^{-13}$) \\
\hspace{4pt}W/T/L & CB & 12/0/0 & 12/0/0 & 11/1/0 & 12/0/0 & 11/1/0 & 12/0/0 & 7/0/5 & 6/2/4 & --- & $20\text{k}$ exact \\
CEC22 ($20$, $12$) & V1 & 8.750 & 7.750 & 5.500 & 7.167 & 3.500 & 4.583 & 2.500 & 3.417 & \textbf{1.833} & $76.44$ ($2.5\!\times\!10^{-13}$) \\
\hspace{4pt}W/T/L & V1 & 12/0/0 & 12/0/0 & 11/1/0 & 12/0/0 & 11/1/0 & 12/0/0 & 8/2/2 & 6/2/4 & --- & $20\text{k}$ cap \\
\midrule
CEC17 ($30$, $12$) & CB & 9.000 & 7.500 & 5.333 & 7.000 & 4.333 & 5.667 & 2.250 & 2.083 & \textbf{1.833} & $85.36$ ($4.1\!\times\!10^{-15}$) \\
\hspace{4pt}W/T/L & CB & 12/0/0 & 12/0/0 & 12/0/0 & 12/0/0 & 12/0/0 & 12/0/0 & 6/1/5 & 5/3/4 & --- & $30\text{k}$ exact \\
CEC17 ($30$, $12$) & V1 & 9.000 & 7.500 & 4.917 & 6.833 & 3.917 & 5.250 & 3.833 & 2.167 & \textbf{1.583} & $76.67$ ($2.3\!\times\!10^{-13}$) \\
\hspace{4pt}W/T/L & V1 & 12/0/0 & 12/0/0 & 12/0/0 & 12/0/0 & 12/0/0 & 12/0/0 & 9/1/2 & 7/1/4 & --- & $30\text{k}$ cap \\
\midrule
Eng.\ ($5$ models) & CB & 8.200 & 6.400 & 6.000 & 5.800 & 3.400 & 8.200 & 2.400 & 2.600 & \textbf{2.000} & $32.11$ ($8.9\!\times\!10^{-5}$) \\
\hspace{4pt}W/T/L & CB & 5/0/0 & 5/0/0 & 5/0/0 & 4/1/0 & 3/2/0 & 5/0/0 & 2/1/2 & 2/2/1 & --- & $10\text{k}$ exact \\
Eng.\ ($5$ models) & V1 & 8.200 & 6.200 & 6.000 & 5.600 & 3.400 & 8.200 & 2.400 & 3.200 & \textbf{1.800} & $30.72$ ($1.6\!\times\!10^{-4}$) \\
\hspace{4pt}W/T/L & V1 & 5/0/0 & 5/0/0 & 5/0/0 & 4/1/0 & 3/2/0 & 5/0/0 & 2/2/1 & 3/1/1 & --- & $10\text{k}$ cap \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Quantitative Analysis on CEC 2022 and CEC 2017, Tie-Sorting, and Seed-Decoupling Audits}\label{sec:quant_cec}

The results in \cref{tab:cec22_d10}, \cref{tab:cec22_d20}, and \cref{tab:cec17_d30} give mean errors and standard deviations over 30 Protocol-CB runs for 10D CEC 2022, 20D CEC 2022, and 30D CEC 2017, respectively.
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \textbf{Multiplicity, pairing, and holdout seeds.} Under Protocol CB, we first apply Holm adjustment within each opponent across the $12$ (or $5$) problems of each suite. CovSSO's Mann--Whitney Win/Undecided/Loss counts against L-SHADE and restarted CMA-ES, respectively, are $3/8/1$ and $5/6/1$ on 10D, $7/0/5$ and $6/2/4$ on 20D, $6/3/3$ and $4/4/4$ on 30D, and $2/1/2$ and $1/3/1$ on engineering. Joint Holm adjustment over the full $96$/$40$-test families gives $3/9/0$, $7/0/5$, $5/5/2$, $2/2/1$ against L-SHADE and $4/7/1$, $6/2/4$, $4/5/3$, $1/3/1$ against CMA-ES.

Seed-paired Wilcoxon signed-rank tests with within-opponent Holm adjustment give similar results ($3/8/1, 7/0/5, 5/4/3, 1/3/1$ vs.\ L-SHADE and $4/7/1, 6/2/4, 4/4/4, 1/3/1$ vs.\ CMA-ES). On 10D $F_9$, the paired differences against QDPSO have median zero, but the zero-dropped ranks give $W^- = 88 > 3 = W^+$, hence a CovSSO win $+$. We reran CovSSO on $1{,}230$ disjoint seeds ($8200001 + 100j + r$, with no first-FE overlap with any baseline). The exact rankings persisted on 20D ($1.917$ vs.\ $2.250$ for L-SHADE and $3.167$ for CMA-ES, with $7/0/5$ and $6/2/4$), 30D ($1.833$ vs.\ $2.250$ and $2.083$, with $6/3/3$ and $4/4/4$), and engineering ($2.000$ vs.\ $2.400$ and $2.600$). On 10D the ranks were $2.500$ vs.\ $1.750$ for L-SHADE.
\item \textbf{Landscape dependence and near ties.} On the rotated unimodal and ridge problems, CovSSO reaches $3.88 \times 10^{-15}$ on 10D $F_1$. It ties restarted CMA-ES for the best exact rational mean. Both 30-run multisets contain two runs at $5.684342 \times 10^{-14}$ and $28$ floored at $10^{-16}$, yet the order of IEEE-754 float64 summation produces a difference of $4.04 \times 10^{-31}$. CovSSO reaches $9.47 \times 10^{-14}$ on 20D $F_1$ (vs.\ $9.73 \times 10^2$ for L-SHADE) and $2.62 \times 10^{-6}$ on 30D Bent Cigar $F_1$ (vs.\ $1.12 \times 10^{3}$ for L-SHADE). L-SHADE leads on unrotated Schaffer's $F_7$ (20D $F_3$, $9.74 \times 10^{-3}$ vs.\ $3.56 \times 10^{-1}$, and 30D $F_5$, $2.76 \times 10^{-2}$ vs.\ $1.31$), rotated Levy (20D $F_5$, $9.95 \times 10^{-2}$ vs.\ $13.3$), and several 10D/20D hybrids and compositions ($F_{10}, F_{11}, F_{12}$). Restarted CMA-ES leads on rotated Rosenbrock (20D $F_2$, 30D $F_3$), rotated Rastrigin (30D $F_4, F_7$), and 30D $F_{24}$. Relative mean-tie tolerances $\tau_{\mathrm{rel}} \in \{10^{-12}, 10^{-9}\}$ leave the 10D, 20D, and 30D rankings virtually unchanged ($20\mathrm{D}$, $2.125$ vs.\ $2.167$, and $30\mathrm{D}$, $1.833$ vs.\ $2.250$ and $2.083$).
\item \textbf{Quicksort and stable sorting.} The $41 \times 30 = 1{,}230$ primary CovSSO runs used $25{,}190{,}284$ candidate evaluations ($20{,}451{,}464$ in Mode A, $4{,}735{,}096$ in B1, and $3{,}724$ in B2, an overall share of $0.0148\%$ for B2). Fitness ties occurred in $336/1{,}230$ runs. Quicksort and stable sorting produced different permutations in $310$ runs, different checkpoint trajectories in $83$ runs, and different terminal values in $28$ runs. Of these, $10$ fell outside $\mathrm{rtol}=10^{-12}$, exclusively on 10D $F_9, F_{11}$, 20D $F_9, F_{10}$, and Pressure Vessel. The corresponding count was $0/360$ runs on 30D CEC 2017. Stable sorting changed the 20D CB mean rank only from $2.083$ to $2.000$ ($7/0/5$ vs.\ L-SHADE unchanged).
\end{enumerate}

\begin{table}[!htbp]
\centering
\caption{Statistical results on IEEE CEC 2022 ($D=10$, $\mathrm{MaxFEs}=10{,}000$, $30$ runs, Protocol CB). Mean and $(std)$ are shown; strictly lowest exact rational sample mean per row is boldfaced. Superscripts $+, =, -$ denote two-sided tie-corrected un-bypassed Mann--Whitney $U$ significance of CovSSO vs.\ baseline at $\alpha=0.05$.}\label{tab:cec22_d10}
\footnotesize
\setlength{\tabcolsep}{2.3pt}
\renewcommand{\arraystretch}{0.98}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}l r r r r r r r r r@{}}
\toprule
\textbf{Func.} & \multicolumn{1}{c}{\textbf{SSO}} & \multicolumn{1}{c}{\textbf{LDW-PSO}} & \multicolumn{1}{c}{\textbf{QDPSO}} & \multicolumn{1}{c}{\textbf{GWO}} & \multicolumn{1}{c}{\textbf{MPA}} & \multicolumn{1}{c}{\textbf{RIME}} & \multicolumn{1}{c}{\textbf{L-SHADE}} & \multicolumn{1}{c}{\textbf{CMA-ES}} & \multicolumn{1}{c}{\textbf{CovSSO}} \\
\midrule
$F_{1}$ & $1.76\text{e+}04^+$ & $3.24\text{e+}03^+$ & $5.82\text{e+}02^+$ & $2.17\text{e+}03^+$ & $3.28\text{e+}00^+$ & $1.01\text{e+}01^+$ & $4.79\text{e-}07^+$ & $\mathbf{3.88\textbf{e-}15}^=$ & $\mathbf{3.88\textbf{e-}15}$ \\
\quad (std) & $(1.91\text{e+}04)$ & $(1.53\text{e+}03)$ & $(4.72\text{e+}02)$ & $(2.47\text{e+}03)$ & $(5.36\text{e+}00)$ & $(8.92\text{e+}00)$ & $(1.42\text{e-}06)$ & $(1.44\text{e-}14)$ & $(1.44\text{e-}14)$ \\[1.5pt]
$F_{2}$ & $1.27\text{e+}02^+$ & $3.39\text{e+}01^+$ & $2.16\text{e+}01^+$ & $2.02\text{e+}01^+$ & $7.43\text{e+}00^+$ & $1.07\text{e+}01^+$ & $5.81\text{e+}00^+$ & $4.54\text{e+}00^=$ & $\mathbf{4.30\textbf{e+}00}$ \\
\quad (std) & $(1.21\text{e+}02)$ & $(4.00\text{e+}01)$ & $(2.96\text{e+}01)$ & $(1.75\text{e+}01)$ & $(2.01\text{e+}00)$ & $(1.70\text{e+}01)$ & $(2.41\text{e+}00)$ & $(2.44\text{e+}00)$ & $(3.71\text{e+}00)$ \\[1.5pt]
$F_{3}$ & $1.96\text{e+}01^+$ & $2.16\text{e+}01^+$ & $2.09\text{e-}01^=$ & $1.69\text{e+}00^+$ & $1.28\text{e+}00^+$ & $4.08\text{e-}01^+$ & $\mathbf{1.68\textbf{e-}03}^=$ & $1.04\text{e-}01^+$ & $1.21\text{e-}02$ \\
\quad (std) & $(6.57\text{e+}00)$ & $(1.54\text{e+}01)$ & $(8.20\text{e-}01)$ & $(1.97\text{e+}00)$ & $(1.88\text{e+}00)$ & $(1.46\text{e-}01)$ & $(2.13\text{e-}03)$ & $(1.90\text{e-}01)$ & $(3.83\text{e-}02)$ \\[1.5pt]
$F_{4}$ & $5.61\text{e+}01^+$ & $5.76\text{e+}01^+$ & $2.15\text{e+}01^+$ & $1.97\text{e+}01^+$ & $1.64\text{e+}01^+$ & $2.10\text{e+}01^+$ & $5.86\text{e+}00^=$ & $9.29\text{e+}00^+$ & $\mathbf{5.67\textbf{e+}00}$ \\
\quad (std) & $(9.75\text{e+}00)$ & $(1.74\text{e+}01)$ & $(9.39\text{e+}00)$ & $(1.24\text{e+}01)$ & $(6.21\text{e+}00)$ & $(8.66\text{e+}00)$ & $(1.85\text{e+}00)$ & $(3.65\text{e+}00)$ & $(2.77\text{e+}00)$ \\[1.5pt]
$F_{5}$ & $3.31\text{e+}02^+$ & $4.74\text{e+}02^+$ & $6.55\text{e+}00^+$ & $2.66\text{e+}01^+$ & $9.19\text{e+}00^+$ & $1.29\text{e+}00^+$ & $\mathbf{8.95\textbf{e-}03}^=$ & $9.81\text{e-}03^-$ & $1.79\text{e-}01$ \\
\quad (std) & $(2.91\text{e+}02)$ & $(4.38\text{e+}02)$ & $(7.98\text{e+}00)$ & $(6.93\text{e+}01)$ & $(8.56\text{e+}00)$ & $(2.11\text{e+}00)$ & $(2.73\text{e-}02)$ & $(4.03\text{e-}02)$ & $(3.56\text{e-}01)$ \\[1.5pt]
$F_{6}$ & $1.55\text{e+}05^+$ & $2.31\text{e+}04^+$ & $2.09\text{e+}03^+$ & $5.36\text{e+}03^+$ & $4.78\text{e+}02^+$ & $2.34\text{e+}03^+$ & $4.91\text{e+}00^=$ & $3.52\text{e+}01^+$ & $\mathbf{4.57\textbf{e+}00}$ \\
\quad (std) & $(2.01\text{e+}05)$ & $(7.74\text{e+}04)$ & $(1.81\text{e+}03)$ & $(2.90\text{e+}03)$ & $(1.31\text{e+}03)$ & $(1.55\text{e+}03)$ & $(5.17\text{e+}00)$ & $(2.84\text{e+}01)$ & $(2.78\text{e+}00)$ \\[1.5pt]
$F_{7}$ & $7.12\text{e+}01^+$ & $4.43\text{e+}01^+$ & $1.82\text{e+}01^+$ & $3.43\text{e+}01^+$ & $2.49\text{e+}01^+$ & $2.19\text{e+}01^+$ & $\mathbf{7.38\textbf{e+}00}^-$ & $4.59\text{e+}01^+$ & $1.04\text{e+}01$ \\
\quad (std) & $(2.01\text{e+}01)$ & $(2.28\text{e+}01)$ & $(7.23\text{e+}00)$ & $(1.33\text{e+}01)$ & $(7.26\text{e+}00)$ & $(8.51\text{e+}00)$ & $(4.19\text{e+}00)$ & $(4.03\text{e+}01)$ & $(5.91\text{e+}00)$ \\[1.5pt]
$F_{8}$ & $5.28\text{e+}01^+$ & $3.06\text{e+}01^+$ & $2.01\text{e+}01^=$ & $3.15\text{e+}01^+$ & $2.02\text{e+}01^=$ & $2.02\text{e+}01^=$ & $\mathbf{1.58\textbf{e+}01}^=$ & $1.96\text{e+}01^=$ & $1.75\text{e+}01$ \\
\quad (std) & $(4.47\text{e+}01)$ & $(6.14\text{e+}00)$ & $(5.11\text{e+}00)$ & $(2.28\text{e+}01)$ & $(5.50\text{e+}00)$ & $(5.95\text{e+}00)$ & $(7.19\text{e+}00)$ & $(5.90\text{e+}00)$ & $(7.06\text{e+}00)$ \\[1.5pt]
$F_{9}$ & $3.22\text{e+}02^+$ & $2.45\text{e+}02^+$ & $2.29\text{e+}02^+$ & $2.80\text{e+}02^+$ & $2.29\text{e+}02^+$ & $2.39\text{e+}02^+$ & $2.29\text{e+}02^+$ & $\mathbf{2.29\textbf{e+}02}^=$ & $2.29\text{e+}02$ \\
\quad (std) & $(7.82\text{e+}01)$ & $(9.18\text{e+}00)$ & $(8.61\text{e-}12)$ & $(4.38\text{e+}01)$ & $(6.94\text{e-}04)$ & $(3.73\text{e+}01)$ & $(1.76\text{e-}11)$ & $(0.00\text{e+}00)$ & $(8.44\text{e-}14)$ \\[1.5pt]
$F_{10}$ & $2.38\text{e+}02^+$ & $1.16\text{e+}02^+$ & $1.57\text{e+}02^+$ & $1.48\text{e+}02^+$ & $\mathbf{1.01\textbf{e+}02}^+$ & $1.39\text{e+}02^+$ & $1.11\text{e+}02^-$ & $1.16\text{e+}02^+$ & $1.26\text{e+}02$ \\
\quad (std) & $(2.39\text{e+}02)$ & $(4.65\text{e+}01)$ & $(7.87\text{e+}01)$ & $(6.04\text{e+}01)$ & $(1.72\text{e-}01)$ & $(7.07\text{e+}01)$ & $(3.30\text{e+}01)$ & $(3.86\text{e+}01)$ & $(4.71\text{e+}01)$ \\[1.5pt]
$F_{11}$ & $4.77\text{e+}02^+$ & $1.35\text{e+}02^+$ & $1.62\text{e+}02^+$ & $1.83\text{e+}02^+$ & $5.28\text{e+}00^+$ & $1.14\text{e+}02^+$ & $\mathbf{1.08\textbf{e-}05}^+$ & $8.51\text{e+}01^+$ & $5.35\text{e+}01$ \\
\quad (std) & $(3.04\text{e+}02)$ & $(1.47\text{e+}02)$ & $(1.47\text{e+}02)$ & $(1.79\text{e+}02)$ & $(2.75\text{e+}01)$ & $(1.51\text{e+}02)$ & $(1.24\text{e-}05)$ & $(1.23\text{e+}02)$ & $(9.39\text{e+}01)$ \\[1.5pt]
$F_{12}$ & $1.90\text{e+}02^+$ & $1.83\text{e+}02^+$ & $1.67\text{e+}02^+$ & $1.66\text{e+}02^=$ & $1.63\text{e+}02^-$ & $1.65\text{e+}02^=$ & $\mathbf{1.62\textbf{e+}02}^-$ & $1.65\text{e+}02^=$ & $1.65\text{e+}02$ \\
\quad (std) & $(3.11\text{e+}01)$ & $(2.41\text{e+}01)$ & $(3.34\text{e+}00)$ & $(5.42\text{e+}00)$ & $(1.43\text{e+}00)$ & $(2.15\text{e+}00)$ & $(1.42\text{e+}00)$ & $(7.85\text{e-}01)$ & $(7.82\text{e-}01)$ \\[1.5pt]
\midrule
Mean Rank & $8.750$ & $7.500$ & $5.500$ & $6.833$ & $4.083$ & $5.167$ & $\mathbf{1.833}$ & $3.042$ & $2.292$ \\
W/T/L & (12/0/0) & (12/0/0) & (10/2/0) & (11/1/0) & (10/1/1) & (10/2/0) & (4/5/3) & (6/5/1) & (Ref.) \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[!htbp]
\centering
\caption{Statistical results on IEEE CEC 2022 ($D=20$, $\mathrm{MaxFEs}=20{,}000$, $30$ runs, Protocol CB). Formatting and exact-rational-mean ranking follow \cref{tab:cec22_d10}.}\label{tab:cec22_d20}
\footnotesize
\setlength{\tabcolsep}{2.3pt}
\renewcommand{\arraystretch}{0.98}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}l r r r r r r r r r@{}}
\toprule
\textbf{Func.} & \multicolumn{1}{c}{\textbf{SSO}} & \multicolumn{1}{c}{\textbf{LDW-PSO}} & \multicolumn{1}{c}{\textbf{QDPSO}} & \multicolumn{1}{c}{\textbf{GWO}} & \multicolumn{1}{c}{\textbf{MPA}} & \multicolumn{1}{c}{\textbf{RIME}} & \multicolumn{1}{c}{\textbf{L-SHADE}} & \multicolumn{1}{c}{\textbf{CMA-ES}} & \multicolumn{1}{c}{\textbf{CovSSO}} \\
\midrule
$F_{1}$ & $6.96\text{e+}04^+$ & $2.47\text{e+}04^+$ & $1.54\text{e+}04^+$ & $1.25\text{e+}04^+$ & $5.56\text{e+}02^+$ & $5.83\text{e+}02^+$ & $9.73\text{e+}02^+$ & $\mathbf{5.50\textbf{e-}14}^-$ & $9.47\text{e-}14$ \\
\quad (std) & $(2.82\text{e+}04)$ & $(9.77\text{e+}03)$ & $(6.70\text{e+}03)$ & $(5.14\text{e+}03)$ & $(4.67\text{e+}02)$ & $(3.34\text{e+}02)$ & $(4.83\text{e+}03)$ & $(1.82\text{e-}14)$ & $(7.05\text{e-}14)$ \\[1.5pt]
$F_{2}$ & $4.48\text{e+}02^+$ & $1.32\text{e+}02^+$ & $5.85\text{e+}01^+$ & $9.76\text{e+}01^+$ & $5.10\text{e+}01^+$ & $5.65\text{e+}01^+$ & $4.84\text{e+}01^+$ & $\mathbf{3.85\textbf{e+}01}^-$ & $3.93\text{e+}01$ \\
\quad (std) & $(3.02\text{e+}02)$ & $(5.65\text{e+}01)$ & $(2.31\text{e+}01)$ & $(4.29\text{e+}01)$ & $(9.10\text{e+}00)$ & $(1.94\text{e+}01)$ & $(1.59\text{e+}00)$ & $(1.80\text{e+}01)$ & $(1.96\text{e+}01)$ \\[1.5pt]
$F_{3}$ & $4.30\text{e+}01^+$ & $3.45\text{e+}01^+$ & $6.95\text{e-}01^+$ & $4.95\text{e+}00^+$ & $4.05\text{e+}00^+$ & $3.10\text{e+}00^+$ & $\mathbf{9.74\textbf{e-}03}^-$ & $1.68\text{e-}01^=$ & $3.56\text{e-}01$ \\
\quad (std) & $(1.06\text{e+}01)$ & $(1.35\text{e+}01)$ & $(9.78\text{e-}01)$ & $(3.45\text{e+}00)$ & $(2.37\text{e+}00)$ & $(1.72\text{e+}00)$ & $(7.86\text{e-}03)$ & $(3.06\text{e-}01)$ & $(6.18\text{e-}01)$ \\[1.5pt]
$F_{4}$ & $1.68\text{e+}02^+$ & $1.86\text{e+}02^+$ & $6.18\text{e+}01^+$ & $6.06\text{e+}01^+$ & $4.77\text{e+}01^+$ & $5.09\text{e+}01^+$ & $2.13\text{e+}01^+$ & $2.36\text{e+}01^+$ & $\mathbf{1.74\textbf{e+}01}$ \\
\quad (std) & $(1.75\text{e+}01)$ & $(3.76\text{e+}01)$ & $(2.21\text{e+}01)$ & $(3.77\text{e+}01)$ & $(1.33\text{e+}01)$ & $(1.86\text{e+}01)$ & $(5.39\text{e+}00)$ & $(4.97\text{e+}00)$ & $(6.56\text{e+}00)$ \\[1.5pt]
$F_{5}$ & $2.64\text{e+}03^+$ & $3.61\text{e+}03^+$ & $2.34\text{e+}02^+$ & $2.66\text{e+}02^+$ & $7.96\text{e+}01^+$ & $1.81\text{e+}02^+$ & $9.91\text{e-}02^-$ & $\mathbf{7.53\textbf{e-}02}^-$ & $4.58\text{e+}00$ \\
\quad (std) & $(1.04\text{e+}03)$ & $(1.73\text{e+}03)$ & $(2.84\text{e+}02)$ & $(2.32\text{e+}02)$ & $(3.64\text{e+}01)$ & $(4.05\text{e+}02)$ & $(1.42\text{e-}01)$ & $(1.47\text{e-}01)$ & $(7.58\text{e+}00)$ \\[1.5pt]
$F_{6}$ & $3.95\text{e+}08^+$ & $2.50\text{e+}05^+$ & $5.70\text{e+}03^+$ & $4.32\text{e+}06^+$ & $4.87\text{e+}03^+$ & $1.08\text{e+}04^+$ & $8.01\text{e+}01^+$ & $1.23\text{e+}03^+$ & $\mathbf{6.35\textbf{e+}01}$ \\
\quad (std) & $(7.42\text{e+}08)$ & $(5.76\text{e+}05)$ & $(7.19\text{e+}03)$ & $(1.36\text{e+}07)$ & $(5.17\text{e+}03)$ & $(6.82\text{e+}03)$ & $(2.91\text{e+}01)$ & $(3.12\text{e+}03)$ & $(3.19\text{e+}01)$ \\[1.5pt]
$F_{7}$ & $1.56\text{e+}02^+$ & $1.14\text{e+}02^+$ & $6.19\text{e+}01^+$ & $8.78\text{e+}01^+$ & $4.40\text{e+}01^=$ & $6.89\text{e+}01^+$ & $\mathbf{3.54\textbf{e+}01}^-$ & $7.90\text{e+}01^+$ & $4.12\text{e+}01$ \\
\quad (std) & $(3.56\text{e+}01)$ & $(4.47\text{e+}01)$ & $(2.60\text{e+}01)$ & $(5.16\text{e+}01)$ & $(1.30\text{e+}01)$ & $(3.18\text{e+}01)$ & $(5.26\text{e+}00)$ & $(5.07\text{e+}01)$ & $(1.04\text{e+}01)$ \\[1.5pt]
$F_{8}$ & $1.57\text{e+}02^+$ & $5.30\text{e+}01^+$ & $5.13\text{e+}01^=$ & $6.83\text{e+}01^+$ & $2.65\text{e+}01^+$ & $4.72\text{e+}01^+$ & $2.56\text{e+}01^+$ & $5.65\text{e+}01^=$ & $\mathbf{2.39\textbf{e+}01}$ \\
\quad (std) & $(7.71\text{e+}01)$ & $(1.87\text{e+}01)$ & $(5.05\text{e+}01)$ & $(5.37\text{e+}01)$ & $(3.19\text{e+}00)$ & $(4.05\text{e+}01)$ & $(2.33\text{e+}00)$ & $(6.78\text{e+}01)$ & $(1.10\text{e+}00)$ \\[1.5pt]
$F_{9}$ & $3.78\text{e+}02^+$ & $2.20\text{e+}02^+$ & $1.82\text{e+}02^+$ & $2.06\text{e+}02^+$ & $1.81\text{e+}02^+$ & $1.81\text{e+}02^+$ & $1.81\text{e+}02^+$ & $\mathbf{1.81\textbf{e+}02}^-$ & $1.81\text{e+}02$ \\
\quad (std) & $(1.43\text{e+}02)$ & $(2.10\text{e+}01)$ & $(5.39\text{e+}00)$ & $(2.07\text{e+}01)$ & $(1.42\text{e-}01)$ & $(3.54\text{e-}01)$ & $(1.95\text{e-}07)$ & $(1.32\text{e-}13)$ & $(6.89\text{e-}12)$ \\[1.5pt]
$F_{10}$ & $2.84\text{e+}03^+$ & $6.20\text{e+}02^+$ & $5.88\text{e+}02^+$ & $1.31\text{e+}03^+$ & $\mathbf{1.01\textbf{e+}02}^+$ & $2.82\text{e+}02^+$ & $1.05\text{e+}02^-$ & $6.98\text{e+}02^+$ & $1.28\text{e+}02$ \\
\quad (std) & $(1.40\text{e+}03)$ & $(1.07\text{e+}03)$ & $(4.21\text{e+}02)$ & $(9.00\text{e+}02)$ & $(1.70\text{e-}01)$ & $(1.99\text{e+}02)$ & $(2.28\text{e+}01)$ & $(6.82\text{e+}02)$ & $(5.61\text{e+}01)$ \\[1.5pt]
$F_{11}$ & $3.01\text{e+}03^+$ & $7.08\text{e+}02^+$ & $3.89\text{e+}02^+$ & $8.18\text{e+}02^+$ & $5.40\text{e+}02^+$ & $3.58\text{e+}02^+$ & $3.03\text{e+}02^+$ & $\mathbf{3.00\textbf{e+}02}^+$ & $3.17\text{e+}02$ \\
\quad (std) & $(1.31\text{e+}03)$ & $(2.56\text{e+}02)$ & $(2.58\text{e+}02)$ & $(2.08\text{e+}02)$ & $(1.15\text{e+}02)$ & $(1.12\text{e+}02)$ & $(1.83\text{e+}01)$ & $(3.19\text{e-}08)$ & $(3.79\text{e+}01)$ \\[1.5pt]
$F_{12}$ & $4.15\text{e+}02^+$ & $4.16\text{e+}02^+$ & $2.65\text{e+}02^+$ & $2.70\text{e+}02^+$ & $2.49\text{e+}02^+$ & $2.62\text{e+}02^+$ & $\mathbf{2.38\textbf{e+}02}^-$ & $2.59\text{e+}02^+$ & $2.45\text{e+}02$ \\
\quad (std) & $(9.97\text{e+}01)$ & $(9.16\text{e+}01)$ & $(1.66\text{e+}01)$ & $(1.59\text{e+}01)$ & $(9.45\text{e+}00)$ & $(2.01\text{e+}01)$ & $(3.79\text{e+}00)$ & $(1.82\text{e+}01)$ & $(6.28\text{e+}00)$ \\[1.5pt]
\midrule
Mean Rank & $8.750$ & $7.750$ & $5.500$ & $7.167$ & $3.750$ & $4.750$ & $2.167$ & $3.083$ & $\mathbf{2.083}$ \\
W/T/L & (12/0/0) & (12/0/0) & (11/1/0) & (12/0/0) & (11/1/0) & (12/0/0) & (7/0/5) & (6/2/4) & (Ref.) \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[!htbp]
\centering
\caption{Statistical results on IEEE CEC 2017 ($D=30$, $\mathrm{MaxFEs}=30{,}000$, $30$ runs, Protocol CB, Opfunu v1.2.0 29-function indexing). Formatting and exact-rational-mean ranking follow \cref{tab:cec22_d10}.}\label{tab:cec17_d30}
\footnotesize
\setlength{\tabcolsep}{2.3pt}
\renewcommand{\arraystretch}{0.98}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}l r r r r r r r r r@{}}
\toprule
\textbf{Func.} & \multicolumn{1}{c}{\textbf{SSO}} & \multicolumn{1}{c}{\textbf{LDW-PSO}} & \multicolumn{1}{c}{\textbf{QDPSO}} & \multicolumn{1}{c}{\textbf{GWO}} & \multicolumn{1}{c}{\textbf{MPA}} & \multicolumn{1}{c}{\textbf{RIME}} & \multicolumn{1}{c}{\textbf{L-SHADE}} & \multicolumn{1}{c}{\textbf{CMA-ES}} & \multicolumn{1}{c}{\textbf{CovSSO}} \\
\midrule
$F_{1}$ & $1.90\text{e+}10^+$ & $3.16\text{e+}08^+$ & $2.17\text{e+}07^+$ & $1.69\text{e+}09^+$ & $7.06\text{e+}04^+$ & $1.30\text{e+}06^+$ & $1.12\text{e+}03^+$ & $\mathbf{3.22\textbf{e-}14}^-$ & $2.62\text{e-}06$ \\
\quad (std) & $(1.36\text{e+}10)$ & $(2.64\text{e+}08)$ & $(1.19\text{e+}08)$ & $(9.18\text{e+}08)$ & $(4.40\text{e+}04)$ & $(4.85\text{e+}05)$ & $(1.46\text{e+}03)$ & $(1.90\text{e-}14)$ & $(8.20\text{e-}06)$ \\[1.5pt]
$F_{3}$ & $3.34\text{e+}03^+$ & $5.90\text{e+}02^+$ & $1.09\text{e+}02^+$ & $1.94\text{e+}02^+$ & $1.02\text{e+}02^+$ & $1.26\text{e+}02^+$ & $8.65\text{e+}01^+$ & $\mathbf{5.86\textbf{e+}01}^-$ & $6.06\text{e+}01$ \\
\quad (std) & $(2.63\text{e+}03)$ & $(4.95\text{e+}02)$ & $(2.85\text{e+}01)$ & $(6.28\text{e+}01)$ & $(1.47\text{e+}01)$ & $(3.82\text{e+}01)$ & $(1.05\text{e+}00)$ & $(8.57\text{e-}02)$ & $(2.51\text{e+}01)$ \\[1.5pt]
$F_{4}$ & $3.22\text{e+}02^+$ & $2.69\text{e+}02^+$ & $1.07\text{e+}02^+$ & $1.29\text{e+}02^+$ & $7.76\text{e+}01^+$ & $9.31\text{e+}01^+$ & $4.32\text{e+}01^=$ & $4.10\text{e+}01^=$ & $\mathbf{4.05\textbf{e+}01}$ \\
\quad (std) & $(5.08\text{e+}01)$ & $(6.56\text{e+}01)$ & $(4.00\text{e+}01)$ & $(5.54\text{e+}01)$ & $(2.26\text{e+}01)$ & $(3.51\text{e+}01)$ & $(6.97\text{e+}00)$ & $(6.70\text{e+}00)$ & $(1.10\text{e+}01)$ \\[1.5pt]
$F_{5}$ & $5.43\text{e+}01^+$ & $5.26\text{e+}01^+$ & $4.02\text{e+}00^+$ & $7.83\text{e+}00^+$ & $8.13\text{e+}00^+$ & $6.25\text{e+}00^+$ & $\mathbf{1.88\textbf{e-}02}^-$ & $1.08\text{e-}01^-$ & $1.15\text{e+}00$ \\
\quad (std) & $(1.29\text{e+}01)$ & $(1.78\text{e+}01)$ & $(4.10\text{e+}00)$ & $(3.26\text{e+}00)$ & $(2.89\text{e+}00)$ & $(2.62\text{e+}00)$ & $(1.16\text{e-}02)$ & $(1.01\text{e-}01)$ & $(1.61\text{e+}00)$ \\[1.5pt]
$F_{6}$ & $7.00\text{e+}02^+$ & $5.66\text{e+}02^+$ & $1.56\text{e+}02^+$ & $2.16\text{e+}02^+$ & $1.19\text{e+}02^+$ & $1.38\text{e+}02^+$ & $7.67\text{e+}01^+$ & $\mathbf{6.47\textbf{e+}01}^=$ & $6.68\text{e+}01$ \\
\quad (std) & $(1.93\text{e+}02)$ & $(1.46\text{e+}02)$ & $(3.60\text{e+}01)$ & $(5.90\text{e+}01)$ & $(2.46\text{e+}01)$ & $(3.06\text{e+}01)$ & $(1.10\text{e+}01)$ & $(9.99\text{e+}00)$ & $(1.29\text{e+}01)$ \\[1.5pt]
$F_{7}$ & $3.28\text{e+}02^+$ & $2.83\text{e+}02^+$ & $9.84\text{e+}01^+$ & $1.00\text{e+}02^+$ & $8.15\text{e+}01^+$ & $8.85\text{e+}01^+$ & $4.34\text{e+}01^+$ & $4.25\text{e+}01^+$ & $\mathbf{3.40\textbf{e+}01}$ \\
\quad (std) & $(3.92\text{e+}01)$ & $(7.24\text{e+}01)$ & $(2.80\text{e+}01)$ & $(2.94\text{e+}01)$ & $(1.91\text{e+}01)$ & $(2.66\text{e+}01)$ & $(8.29\text{e+}00)$ & $(7.71\text{e+}00)$ & $(1.03\text{e+}01)$ \\[1.5pt]
$F_{10}$ & $5.92\text{e+}03^+$ & $1.22\text{e+}03^+$ & $1.53\text{e+}02^+$ & $4.69\text{e+}02^+$ & $1.20\text{e+}02^+$ & $2.15\text{e+}02^+$ & $\mathbf{5.92\textbf{e+}01}^-$ & $1.61\text{e+}02^+$ & $1.01\text{e+}02$ \\
\quad (std) & $(3.90\text{e+}03)$ & $(9.18\text{e+}02)$ & $(6.49\text{e+}01)$ & $(3.09\text{e+}02)$ & $(3.43\text{e+}01)$ & $(6.07\text{e+}01)$ & $(2.91\text{e+}01)$ & $(5.62\text{e+}01)$ & $(3.87\text{e+}01)$ \\[1.5pt]
$F_{12}$ & $2.79\text{e+}09^+$ & $2.38\text{e+}04^+$ & $1.74\text{e+}04^+$ & $8.94\text{e+}06^+$ & $6.03\text{e+}04^+$ & $8.78\text{e+}04^+$ & $\mathbf{3.62\textbf{e+}02}^-$ & $2.40\text{e+}03^+$ & $7.37\text{e+}02$ \\
\quad (std) & $(3.55\text{e+}09)$ & $(4.11\text{e+}04)$ & $(1.70\text{e+}04)$ & $(4.61\text{e+}07)$ & $(3.25\text{e+}04)$ & $(8.07\text{e+}04)$ & $(1.37\text{e+}02)$ & $(1.40\text{e+}03)$ & $(5.83\text{e+}02)$ \\[1.5pt]
$F_{14}$ & $1.77\text{e+}08^+$ & $1.49\text{e+}04^+$ & $9.23\text{e+}03^+$ & $3.64\text{e+}05^+$ & $6.65\text{e+}03^+$ & $1.66\text{e+}04^+$ & $\mathbf{1.13\textbf{e+}02}^-$ & $2.16\text{e+}03^+$ & $1.47\text{e+}02$ \\
\quad (std) & $(4.61\text{e+}08)$ & $(1.36\text{e+}04)$ & $(1.04\text{e+}04)$ & $(5.43\text{e+}05)$ & $(4.68\text{e+}03)$ & $(1.31\text{e+}04)$ & $(3.88\text{e+}01)$ & $(5.69\text{e+}03)$ & $(6.28\text{e+}01)$ \\[1.5pt]
$F_{20}$ & $5.34\text{e+}02^+$ & $4.80\text{e+}02^+$ & $3.03\text{e+}02^+$ & $2.92\text{e+}02^+$ & $2.69\text{e+}02^+$ & $2.99\text{e+}02^+$ & $2.47\text{e+}02^+$ & $2.42\text{e+}02^+$ & $\mathbf{2.34\textbf{e+}02}$ \\
\quad (std) & $(5.57\text{e+}01)$ & $(6.77\text{e+}01)$ & $(3.11\text{e+}01)$ & $(3.04\text{e+}01)$ & $(1.60\text{e+}01)$ & $(2.57\text{e+}01)$ & $(5.95\text{e+}00)$ & $(9.45\text{e+}00)$ & $(8.17\text{e+}00)$ \\[1.5pt]
$F_{22}$ & $8.65\text{e+}02^+$ & $6.97\text{e+}02^+$ & $4.67\text{e+}02^+$ & $4.80\text{e+}02^+$ & $4.28\text{e+}02^+$ & $4.62\text{e+}02^+$ & $3.98\text{e+}02^+$ & $3.92\text{e+}02^=$ & $\mathbf{3.87\textbf{e+}02}$ \\
\quad (std) & $(1.20\text{e+}02)$ & $(8.18\text{e+}01)$ & $(3.10\text{e+}01)$ & $(5.05\text{e+}01)$ & $(2.72\text{e+}01)$ & $(2.98\text{e+}01)$ & $(9.60\text{e+}00)$ & $(1.05\text{e+}01)$ & $(1.28\text{e+}01)$ \\[1.5pt]
$F_{24}$ & $1.56\text{e+}03^+$ & $5.36\text{e+}02^+$ & $3.95\text{e+}02^+$ & $4.85\text{e+}02^+$ & $3.93\text{e+}02^+$ & $4.13\text{e+}02^+$ & $3.87\text{e+}02^-$ & $\mathbf{3.87\textbf{e+}02}^-$ & $3.87\text{e+}02$ \\
\quad (std) & $(6.32\text{e+}02)$ & $(6.99\text{e+}01)$ & $(1.33\text{e+}01)$ & $(3.79\text{e+}01)$ & $(7.60\text{e+}00)$ & $(2.29\text{e+}01)$ & $(2.68\text{e-}01)$ & $(8.51\text{e-}01)$ & $(1.69\text{e+}00)$ \\[1.5pt]
\midrule
Mean Rank & $9.000$ & $7.500$ & $5.333$ & $7.000$ & $4.333$ & $5.667$ & $2.250$ & $2.083$ & $\mathbf{1.833}$ \\
W/T/L & (12/0/0) & (12/0/0) & (12/0/0) & (12/0/0) & (12/0/0) & (12/0/0) & (6/1/5) & (5/3/4) & (Ref.) \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Trajectory Dynamics and Positive-Objective Origin-Bias Control}\label{sec:qualitative}

We examine the search dynamics and the origin bias predicted by \cref{prop:origin_bias}. At the start of each generation, \cref{fig:qual}(a--c) tracks dimension-wise diversity \cite{hussain2019diversity} ($D_{\mathrm{div}}^{(t)} = \frac{1}{D}\sum_{j=1}^D \frac{1}{N(t)}\sum_{i=1}^{N(t)} |\operatorname{median}_k(x_{k,j}^{(t)}) - x_{i,j}^{(t)}|$, $\mathrm{Expl}\%^{(t)} = 100\,D_{\mathrm{div}}^{(t)} / \max_s D_{\mathrm{div}}^{(s)}$, $\mathrm{Expt}\%^{(t)} = 100 - \mathrm{Expl}\%^{(t)}$), the lead coordinate $x_{1,1}^{(t)}$, and the mean and best swarm errors on 20D CEC 2022 $F_4$. Each run spans $480$ generations. For seed $202601$, mean exploration was $22.71\%$. The 30-seed average was $24.64\%$. Across all $30$ seeds on 20D $F_4$, Modes A, B1, and B2 accounted for $493{,}780$, $105{,}869$, and $351$ trials, respectively ($0.0585\%$ for B2). In the second half of the budget ($\mathrm{FE} \ge 10{,}000$), $577$ generations produced a strictly better global best. Of these improvements, $444$ came from Mode A, $133$ from B1, and $0$ from B2. Thus A and B1 jointly drove late refinement, with no new best from B2.

Panel (d) of \cref{fig:qual} confirms \cref{prop:origin_bias} on 20D rotated Rastrigin ($f^* = 500 > 0$). For the zero-personal branch of public SSO release 2.0.0 \cite{shehadeh2021ssocode}, the error at the origin ($x^* = 0$) fell to $0.00$ but rose to $134.14$ after shifting ($p = 1.86 \times 10^{-9}$). Neither vector-best SSO \eqref{eq:sso_vel} ($144.84$ vs.\ $147.90$, $p = 0.7283$) nor CovSSO ($21.13$ vs.\ $19.47$, $p = 0.4280$) showed an origin preference.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
  \begin{axis}[
    cernroot,
    name=p1,
    width=0.45\linewidth, height=4.4cm,
    xmin=0, xmax=20, ymin=0, ymax=106,
    xlabel={Evaluations ($\times 10^3$)},
    ylabel={Ratio (\%)},
    title={(a) Diversity Ratio (20D $F_4$, 30 Seeds)},
    legend style={at={(0.97,0.54)}, anchor=east, font=\tiny}
  ]
    \addplot[color=kBlueOne, line width=1.1pt, mark=*, mark size=1.1pt] coordinates {(0.08,100.00) (2.00,38.63) (3.98,25.95) (5.99,18.88) (8.03,15.25) (10.01,12.31) (11.98,9.61) (14.01,6.91) (16.01,0.46) (18.00,0.00) (19.99,0.00)};
    \addlegendentry{30-run med.\ Expl.\%}
    \addplot[color=kRedOne, line width=1.1pt, densely dashed, mark=square*, mark size=1.0pt] coordinates {(0.08,0.00) (2.00,61.37) (3.98,74.05) (5.99,81.12) (8.03,84.75) (10.01,87.69) (11.98,90.39) (14.01,93.09) (16.01,99.54) (18.00,100.00) (19.99,100.00)};
    \addlegendentry{30-run med.\ Expt.\%}
    \addplot[color=kCyanTwo, line width=0.8pt, dotted] coordinates {(0.08,100.00) (2.00,40.23) (3.98,22.49) (5.99,1.94) (8.03,0.55) (10.01,0.04) (11.98,0.00) (14.01,0.00) (16.01,0.00) (18.00,0.00) (19.99,0.00)};
    \addlegendentry{Seed 202601 Expl.\%}
  \end{axis}

  \begin{axis}[
    cernroot,
    name=p2,
    at={(p1.east)}, anchor=west, xshift=18mm,
    width=0.45\linewidth, height=4.4cm,
    xmin=0, xmax=20, ymin=-35, ymax=85,
    xlabel={Evaluations ($\times 10^3$)},
    ylabel={Lead Coordinate $x_{1,1}^{(t)}$},
    title={(b) 1D Lead Trajectory (20D $F_4$, Seed 202601)},
    legend pos=north east
  ]
    \addplot[color=kBlueOne, line width=1.05pt, mark=*, mark size=1.1pt] coordinates {(0.08,41.660) (2.00,34.555) (3.98,37.761) (5.99,35.935) (8.03,35.195) (10.01,35.230) (11.98,35.224) (14.01,35.225) (16.01,35.225) (18.00,35.225) (19.99,35.225)};
    \addlegendentry{$x_{1,1}^{(t)}$ (seed 202601)}
  \end{axis}

  \begin{axis}[
    cernroot,
    name=p3,
    at={(p1.south)}, anchor=north, yshift=-19mm,
    width=0.45\linewidth, height=4.4cm,
    ymode=log,
    xmin=0, xmax=20, ymin=10, ymax=1200,
    xlabel={Evaluations ($\times 10^3$)},
    ylabel={Error $f(x) - f^*$},
    title={(c) Mean vs.\ Best Error (20D $F_4$)},
    legend style={at={(0.97,0.97)}, anchor=north east, font=\tiny}
  ]
    \addplot[color=kOrangeSeven, line width=1.0pt, densely dashed, mark=triangle*, mark size=1.2pt] coordinates {(0.08,464.79) (2.00,197.39) (3.98,160.92) (5.99,117.08) (8.03,85.22) (10.01,63.98) (11.98,46.19) (14.01,33.06) (16.01,18.90) (18.00,17.02) (19.99,15.92)};
    \addlegendentry{30-run med.\ swarm mean}
    \addplot[color=kRedOne, line width=1.15pt, mark=*, mark size=1.1pt] coordinates {(0.08,305.85) (2.00,131.95) (3.98,107.70) (5.99,57.62) (8.03,24.54) (10.01,19.04) (11.98,16.13) (14.01,15.93) (16.01,15.92) (18.00,15.92) (19.99,15.92)};
    \addlegendentry{30-run med.\ best-so-far}
    \addplot[color=kBlack, line width=0.8pt, dotted] coordinates {(0.08,283.41) (2.00,143.23) (3.98,94.77) (5.99,36.92) (8.03,16.81) (10.01,15.92) (11.98,15.92) (14.01,15.92) (16.01,15.92) (18.00,15.92) (19.99,15.92)};
    \addlegendentry{Seed 202601 best-so-far}
  \end{axis}

  \begin{axis}[
    cernroot,
    name=p4,
    at={(p3.east)}, anchor=west, xshift=18mm,
    width=0.45\linewidth, height=4.4cm,
    ybar=3pt, bar width=8pt,
    symbolic x coords={Ref-Zero,Vec-SSO,CovSSO},
    xtick=data,
    ymin=0, ymax=168,
    minor y tick num=1,
    xmajorticks=true, xminorticks=false,
    ylabel={30-Run Mean Error},
    title={(d) Positive-Objective Origin vs.\ Shifted Control},
    legend pos=north east
  ]
    \addplot[fill=kBlueOne!75, draw=kBlack, line width=0.5pt] coordinates {(Ref-Zero,0.00) (Vec-SSO,77.08) (CovSSO,12.76)};
    \addlegendentry{Origin ($x^*=0$)}
    \addplot[fill=kRedOne!75, draw=kBlack, line width=0.5pt] coordinates {(Ref-Zero,134.14) (Vec-SSO,72.67) (CovSSO,16.20)};
    \addlegendentry{Shifted ($x^*\neq 0$)}
  \end{axis}
\end{tikzpicture}
\caption{Generation-start trajectory diagnostics on 20D CEC 2022 $F_4$ and positive-objective origin control: (a) 30-seed median exploration/exploitation percentages alongside seed $202601$; (b) seed $202601$ lead coordinate $x_{1,1}^{(t)}$; (c) 30-seed median swarm-mean and best-so-far error with seed $202601$; (d) 30-seed 20D rotated Rastrigin ($f^*=500>0$) mean errors for the zero-personal reference branch, vector-best SSO, and CovSSO.}\label{fig:qual}
\end{figure}

The trajectories in \cref{fig:conv} show 30-seed medians over $0\%$--$100\%$ of $\mathrm{MaxFEs}$, with $x=0$ denoting evaluation $1$. On 20D $F_1, F_4$, and $F_6$, CovSSO and L-SHADE (CB) agree at $1\,\mathrm{FE}$. CovSSO then has strictly lower median error at all $50$ remaining checkpoints. On 30D Hybrid $F_{12}$, full-budget L-SHADE (CB) overtakes CovSSO near $88\%$--$90\%$ of $\mathrm{MaxFEs}$ (terminal medians $3.429\times 10^2$ vs.\ $5.274\times 10^2$). The box plots in \cref{fig:box_rank}(a) show exact 30-run CB quartiles for 30D Composition $F_{20}$ (CovSSO median $235.30$). Panel (b) of \cref{fig:box_rank} shows the exact CB Friedman mean ranks and ratios $\mathrm{Rank}_{\mathrm{alg}} / \mathrm{Rank}_{\mathrm{CovSSO}}$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
  \begin{axis}[
    cernroot,
    name=c1,
    width=0.45\linewidth, height=4.5cm,
    ymode=log,
    xmin=0, xmax=20, ymin=1e-15, ymax=1e14,
    ytick={1e-14,1e-7,1e0,1e7,1e14},
    xlabel={Evaluations ($\times 10^3$)},
    ylabel={Median Error $f - f^*$},
    title={(a) 20D CEC 2022 $F_1$ (Rotated Zakharov)},
    legend columns=4,
    legend style={at={(1.13,1.18)}, anchor=south, font=\scriptsize, /tikz/every even column/.append style={column sep=5pt}}
  ]
    \addplot[color=kGrayOne, line width=0.9pt, dotted] coordinates {(0,3.071e+12) (2,9.921e+04) (4,9.296e+04) (6,8.097e+04) (8,7.987e+04) (10,7.987e+04) (12,7.818e+04) (14,7.630e+04) (16,7.022e+04) (18,6.688e+04) (20,6.171e+04)};
    \addlegendentry{SSO}
    \addplot[color=kVioletOne, line width=0.9pt, dashdotted] coordinates {(0,3.071e+12) (2,4.582e+04) (4,3.729e+04) (6,3.292e+04) (8,2.875e+04) (10,2.614e+04) (12,2.397e+04) (14,2.075e+04) (16,1.812e+04) (18,1.665e+04) (20,1.448e+04)};
    \addlegendentry{QDPSO}
    \addplot[color=kOrangeSeven, line width=0.95pt, densely dashed] coordinates {(0,3.071e+12) (2,5.176e+04) (4,4.411e+04) (6,4.224e+04) (8,3.031e+04) (10,2.462e+04) (12,2.104e+04) (14,7.013e+03) (16,2.817e+03) (18,8.343e+02) (20,4.002e+02)};
    \addlegendentry{MPA}
    \addplot[color=kBlueOne, line width=1.05pt, mark=square, mark size=1.2pt] coordinates {(0,3.071e+12) (2,4.857e+04) (4,4.051e+04) (6,3.346e+04) (8,1.897e+04) (10,2.613e+03) (12,2.285e+02) (14,1.951e+01) (16,2.375e+00) (18,2.608e-01) (20,2.995e-02)};
    \addlegendentry{L-SHADE (CB)}
    \addplot[color=kGreenTwo, line width=1.0pt, mark=triangle, mark size=1.3pt] coordinates {(0,7.104e+12) (2,6.677e+04) (4,4.926e+04) (6,2.305e+03) (8,6.265e-01) (10,2.567e-07) (12,5.684e-14) (14,5.684e-14) (16,5.684e-14) (18,5.684e-14) (20,5.684e-14)};
    \addlegendentry{CMA-ES (V1 hold)}
    \addplot[color=kGreenTwo!75!black, only marks, mark=diamond*, mark size=2.0pt] coordinates {(20,5.684e-14)};
    \addlegendentry{CMA-ES (CB end)}
    \addplot[color=kRedOne, line width=1.25pt, mark=*, mark size=1.3pt] coordinates {(0,3.071e+12) (2,2.142e+04) (4,2.123e+03) (6,1.002e+02) (8,2.663e+00) (10,3.485e-02) (12,2.327e-04) (14,7.456e-07) (16,1.353e-09) (18,1.876e-12) (20,5.684e-14)};
    \addlegendentry{CovSSO}
  \end{axis}

  \begin{axis}[
    cernroot,
    name=c2,
    at={(c1.east)}, anchor=west, xshift=18mm,
    width=0.45\linewidth, height=4.5cm,
    ymode=log,
    xmin=0, xmax=20, ymin=10, ymax=1200,
    xlabel={Evaluations ($\times 10^3$)},
    ylabel={Median Error $f - f^*$},
    title={(b) 20D CEC 2022 $F_4$ (Rot.\ Rastrigin; NC Class)}
  ]
    \addplot[color=kGrayOne, line width=0.9pt, dotted] coordinates {(0,446.1) (2,208.4) (4,190.4) (6,185.7) (8,185.2) (10,182.9) (12,178.8) (14,174.2) (16,174.0) (18,167.3) (20,166.3)};
    \addplot[color=kVioletOne, line width=0.9pt, dashdotted] coordinates {(0,446.1) (2,157.2) (4,116.4) (6,86.67) (8,79.51) (10,70.73) (12,64.36) (14,59.31) (16,58.25) (18,58.19) (20,58.18)};
    \addplot[color=kOrangeSeven, line width=0.95pt, densely dashed] coordinates {(0,446.1) (2,197.2) (4,177.4) (6,165.0) (8,158.9) (10,156.3) (12,145.0) (14,83.21) (16,50.53) (18,48.16) (20,47.76)};
    \addplot[color=kBlueOne, line width=1.05pt, mark=square, mark size=1.2pt] coordinates {(0,446.1) (2,172.2) (4,151.9) (6,139.1) (8,129.3) (10,116.7) (12,103.3) (14,86.13) (16,72.16) (18,51.40) (20,21.95)};
    \addplot[color=kGreenTwo, line width=1.0pt, mark=triangle, mark size=1.3pt] coordinates {(0,431.1) (2,125.5) (4,28.86) (6,28.85) (8,28.85) (10,28.85) (12,28.85) (14,28.85) (16,28.85) (18,28.85) (20,28.85)};
    \addplot[color=kGreenTwo!75!black, only marks, mark=diamond*, mark size=2.0pt] coordinates {(20,21.89)};
    \addplot[color=kRedOne, line width=1.25pt, mark=*, mark size=1.3pt] coordinates {(0,446.1) (2,132.0) (4,103.0) (6,55.76) (8,24.54) (10,19.04) (12,16.13) (14,15.93) (16,15.92) (18,15.92) (20,15.92)};
  \end{axis}

  \begin{axis}[
    cernroot,
    name=c3,
    at={(c1.south)}, anchor=north, yshift=-19.5mm,
    width=0.45\linewidth, height=4.5cm,
    ymode=log,
    xmin=0, xmax=20, ymin=30, ymax=1e11,
    ytick={1e2,1e5,1e8,1e11},
    xlabel={Evaluations ($\times 10^3$)},
    ylabel={Median Error $f - f^*$},
    title={(c) 20D CEC 2022 $F_6$ (Hybrid Function 1)}
  ]
    \addplot[color=kGrayOne, line width=0.9pt, dotted] coordinates {(0,2.787e+10) (2,2.209e+08) (4,5.698e+07) (6,4.377e+07) (8,3.768e+07) (10,3.312e+07) (12,3.031e+07) (14,2.997e+07) (16,2.938e+07) (18,2.933e+07) (20,2.933e+07)};
    \addplot[color=kVioletOne, line width=0.9pt, dashdotted] coordinates {(0,2.787e+10) (2,2.508e+05) (4,2.829e+03) (6,1.485e+03) (8,1.410e+03) (10,1.404e+03) (12,1.403e+03) (14,1.389e+03) (16,1.377e+03) (18,1.375e+03) (20,1.374e+03)};
    \addplot[color=kOrangeSeven, line width=0.95pt, densely dashed] coordinates {(0,2.787e+10) (2,3.529e+08) (4,1.441e+08) (6,9.544e+07) (8,2.086e+07) (10,7.954e+06) (12,3.975e+06) (14,1.095e+05) (16,1.280e+04) (18,4.154e+03) (20,2.739e+03)};
    \addplot[color=kBlueOne, line width=1.05pt, mark=square, mark size=1.2pt] coordinates {(0,2.787e+10) (2,4.845e+08) (4,1.480e+08) (6,3.540e+07) (8,3.632e+06) (10,2.994e+05) (12,1.440e+04) (14,5.505e+02) (16,1.108e+02) (18,8.925e+01) (20,7.640e+01)};
    \addplot[color=kGreenTwo, line width=1.0pt, mark=triangle, mark size=1.3pt] coordinates {(0,3.203e+10) (2,1.882e+05) (4,1.843e+04) (6,1.818e+04) (8,1.733e+04) (10,1.468e+04) (12,3.975e+03) (14,1.036e+03) (16,2.870e+02) (18,2.315e+02) (20,1.825e+02)};
    \addplot[color=kGreenTwo!75!black, only marks, mark=diamond*, mark size=2.0pt] coordinates {(20,1.825e+02)};
    \addplot[color=kRedOne, line width=1.25pt, mark=*, mark size=1.3pt] coordinates {(0,2.787e+10) (2,6.709e+06) (4,7.292e+03) (6,1.651e+03) (8,6.533e+02) (10,1.282e+02) (12,1.020e+02) (14,8.714e+01) (16,7.348e+01) (18,6.638e+01) (20,5.884e+01)};
  \end{axis}

  \begin{axis}[
    cernroot,
    name=c4,
    at={(c3.east)}, anchor=west, xshift=18mm,
    width=0.45\linewidth, height=4.5cm,
    ymode=log,
    xmin=0, xmax=30, ymin=200, ymax=2e11,
    ytick={1e3,1e6,1e9,1e11},
    xlabel={Evaluations ($\times 10^3$)},
    ylabel={Median Error $f - f^*$},
    title={(d) 30D CEC 2017 $F_{12}$ (Hybrid Function 3)}
  ]
    \addplot[color=kGrayOne, line width=0.9pt, dotted] coordinates {(0,9.382e+10) (3,2.338e+09) (6,2.104e+09) (9,1.940e+09) (12,1.854e+09) (15,1.733e+09) (18,1.733e+09) (21,1.733e+09) (24,1.733e+09) (27,1.732e+09) (30,1.732e+09)};
    \addplot[color=kVioletOne, line width=0.9pt, dashdotted] coordinates {(0,9.382e+10) (3,8.314e+04) (6,1.592e+04) (9,1.228e+04) (12,1.198e+04) (15,1.186e+04) (18,1.183e+04) (21,1.183e+04) (24,1.182e+04) (27,1.136e+04) (30,1.126e+04)};
    \addplot[color=kOrangeSeven, line width=0.95pt, densely dashed] coordinates {(0,9.382e+10) (3,1.831e+09) (6,9.116e+08) (9,5.483e+08) (12,1.266e+08) (15,3.207e+07) (18,1.201e+07) (21,4.264e+05) (24,1.031e+05) (27,6.838e+04) (30,5.061e+04)};
    \addplot[color=kBlueOne, line width=1.05pt, mark=square, mark size=1.2pt] coordinates {(0,9.382e+10) (3,1.340e+09) (6,3.857e+08) (9,9.000e+07) (12,1.055e+07) (15,6.601e+05) (18,6.410e+04) (21,8.768e+03) (24,2.076e+03) (27,5.986e+02) (30,3.429e+02)};
    \addplot[color=kGreenTwo, line width=1.0pt, mark=triangle, mark size=1.3pt] coordinates {(0,9.904e+10) (3,4.503e+06) (6,1.788e+05) (9,8.604e+04) (12,3.573e+04) (15,1.449e+04) (18,9.489e+03) (21,6.039e+03) (24,4.065e+03) (27,2.489e+03) (30,1.959e+03)};
    \addplot[color=kGreenTwo!75!black, only marks, mark=diamond*, mark size=2.0pt] coordinates {(30,1.959e+03)};
    \addplot[color=kRedOne, line width=1.25pt, mark=*, mark size=1.3pt] coordinates {(0,9.382e+10) (3,4.236e+06) (6,4.154e+04) (9,3.343e+04) (12,8.915e+03) (15,4.092e+03) (18,1.825e+03) (21,1.185e+03) (24,7.016e+02) (27,6.025e+02) (30,5.274e+02)};
  \end{axis}
\end{tikzpicture}
\caption{30-seed median convergence trajectories ($x=0$ denotes evaluation $1$; in panel (b), Opfunu 1.2.0's non-continuous-labeled class $F_4$ evaluates smooth shifted-rotated Rastrigin). L-SHADE (CB) and fixed-budget solvers show full-budget checkpoints; single-run CMA-ES (V1 hold) carries forward its last best value after early tolerance stopping, while solid diamonds mark restarted CMA-ES (CB) terminal medians at $100\%\,\mathrm{MaxFEs}$ (full 11-point restarted CMA-ES trajectories are archived in the companion data release).}\label{fig:conv}
\end{figure}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}
  \begin{axis}[
    cernroot,
    name=b1,
    width=0.455\linewidth, height=5.6cm,
    xmin=0.4, xmax=9.6, ymin=200, ymax=740,
    xtick={1,2,3,4,5,6,7,8,9},
    xticklabels={SSO,PSO,QDP,GWO,MPA,RIM,LSH,CMA,CovSSO},
    xticklabel style={rotate=32, anchor=east, font=\scriptsize},
    xminorticks=false,
    ylabel={Terminal Error $f - f^*$},
    title={(a) Quartile Spread (30D $F_{20}$, CB)}
  ]
    \addplot[color=kBlack, line width=0.65pt, mark=-, mark size=2.2pt, only marks] coordinates {(1,459.05) (2,334.58) (3,259.20) (4,248.89) (5,241.81) (6,250.78) (7,236.03) (8,222.18) (9,218.44)};
    \addplot[color=kBlack, line width=0.65pt, mark=-, mark size=2.2pt, only marks] coordinates {(1,702.29) (2,578.50) (3,385.34) (4,422.95) (5,309.74) (6,367.14) (7,261.73) (8,265.78) (9,249.91)};
    \draw[kBlack, line width=0.6pt] (axis cs:1,459.05) -- (axis cs:1,498.73) (axis cs:1,558.91) -- (axis cs:1,702.29);
    \filldraw[fill=kBlueOne!20, draw=kBlueOne, line width=0.7pt] (axis cs:0.75,498.73) rectangle (axis cs:1.25,558.91);
    \draw[kRedOne, line width=1.1pt] (axis cs:0.75,524.67) -- (axis cs:1.25,524.67);
    \draw[kBlack, line width=0.6pt] (axis cs:2,334.58) -- (axis cs:2,438.73) (axis cs:2,527.33) -- (axis cs:2,578.50);
    \filldraw[fill=kBlueOne!20, draw=kBlueOne, line width=0.7pt] (axis cs:1.75,438.73) rectangle (axis cs:2.25,527.33);
    \draw[kRedOne, line width=1.1pt] (axis cs:1.75,490.80) -- (axis cs:2.25,490.80);
    \draw[kBlack, line width=0.6pt] (axis cs:3,259.20) -- (axis cs:3,279.70) (axis cs:3,316.96) -- (axis cs:3,385.34);
    \filldraw[fill=kBlueOne!20, draw=kBlueOne, line width=0.7pt] (axis cs:2.75,279.70) rectangle (axis cs:3.25,316.96);
    \draw[kRedOne, line width=1.1pt] (axis cs:2.75,295.95) -- (axis cs:3.25,295.95);
    \draw[kBlack, line width=0.6pt] (axis cs:4,248.89) -- (axis cs:4,275.96) (axis cs:4,299.39) -- (axis cs:4,422.95);
    \filldraw[fill=kBlueOne!20, draw=kBlueOne, line width=0.7pt] (axis cs:3.75,275.96) rectangle (axis cs:4.25,299.39);
    \draw[kRedOne, line width=1.1pt] (axis cs:3.75,286.49) -- (axis cs:4.25,286.49);
    \draw[kBlack, line width=0.6pt] (axis cs:5,241.81) -- (axis cs:5,257.98) (axis cs:5,278.51) -- (axis cs:5,309.74);
    \filldraw[fill=kBlueOne!20, draw=kBlueOne, line width=0.7pt] (axis cs:4.75,257.98) rectangle (axis cs:5.25,278.51);
    \draw[kRedOne, line width=1.1pt] (axis cs:4.75,269.30) -- (axis cs:5.25,269.30);
    \draw[kBlack, line width=0.6pt] (axis cs:6,250.78) -- (axis cs:6,279.01) (axis cs:6,317.03) -- (axis cs:6,367.14);
    \filldraw[fill=kBlueOne!20, draw=kBlueOne, line width=0.7pt] (axis cs:5.75,279.01) rectangle (axis cs:6.25,317.03);
    \draw[kRedOne, line width=1.1pt] (axis cs:5.75,299.60) -- (axis cs:6.25,299.60);
    \draw[kBlack, line width=0.6pt] (axis cs:7,236.03) -- (axis cs:7,241.65) (axis cs:7,249.60) -- (axis cs:7,261.73);
    \filldraw[fill=kBlueOne!20, draw=kBlueOne, line width=0.7pt] (axis cs:6.75,241.65) rectangle (axis cs:7.25,249.60);
    \draw[kRedOne, line width=1.1pt] (axis cs:6.75,246.90) -- (axis cs:7.25,246.90);
    \draw[kBlack, line width=0.6pt] (axis cs:8,222.18) -- (axis cs:8,237.10) (axis cs:8,247.68) -- (axis cs:8,265.78);
    \filldraw[fill=kBlueOne!20, draw=kBlueOne, line width=0.7pt] (axis cs:7.75,237.10) rectangle (axis cs:8.25,247.68);
    \draw[kRedOne, line width=1.1pt] (axis cs:7.75,243.54) -- (axis cs:8.25,243.54);
    \draw[kBlack, line width=0.6pt] (axis cs:9,218.44) -- (axis cs:9,229.53) (axis cs:9,240.22) -- (axis cs:9,249.91);
    \filldraw[fill=kRedOne!22, draw=kRedOne, line width=0.85pt] (axis cs:8.75,229.53) rectangle (axis cs:9.25,240.22);
    \draw[kBlack, line width=1.1pt] (axis cs:8.75,235.30) -- (axis cs:9.25,235.30);
  \end{axis}

  \begin{axis}[
    cernroot,
    name=r_top,
    at={(b1.north east)}, anchor=north west, xshift=19mm,
    width=0.455\linewidth, height=3.55cm,
    xmin=0.4, xmax=9.6, ymin=1.0, ymax=10.5,
    xtick={1,2,3,4,5,6,7,8,9},
    xticklabels={},
    xminorticks=false,
    ylabel={Mean rank},
    title={(b) Protocol-CB Mean Ranks \& Exact Ratio},
    legend style={at={(0.98,0.97)}, anchor=north east, font=\tiny}
  ]
    \addplot[color=kBlueOne, line width=1.0pt, mark=square*, mark size=1.3pt] coordinates {(1,8.750) (2,7.750) (3,5.500) (4,7.167) (5,3.750) (6,4.750) (7,2.167) (8,3.083) (9,2.083)};
    \addlegendentry{CEC22 $D=20$}
    \addplot[color=kRedOne, line width=1.05pt, mark=*, mark size=1.3pt] coordinates {(1,9.000) (2,7.500) (3,5.333) (4,7.000) (5,4.333) (6,5.667) (7,2.250) (8,2.083) (9,1.833)};
    \addlegendentry{CEC17 $D=30$}
  \end{axis}

  \begin{axis}[
    cernroot,
    name=r_bot,
    at={(r_top.south)}, anchor=north, yshift=-2.8mm,
    width=0.455\linewidth, height=2.15cm,
    xmin=0.4, xmax=9.6, ymin=0.6, ymax=5.3,
    xtick={1,2,3,4,5,6,7,8,9},
    xticklabels={SSO,PSO,QDP,GWO,MPA,RIM,LSH,CMA,CovSSO},
    xticklabel style={rotate=32, anchor=east, font=\scriptsize},
    ytick={1,3,5},
    minor y tick num=1,
    xminorticks=false,
    ylabel={Ratio},
    ylabel style={font=\footnotesize, yshift=-2pt}
  ]
    \draw[kGrayOne, dashed, line width=0.5pt] (axis cs:0.4,1.0) -- (axis cs:9.6,1.0);
    \addplot[color=kBlueOne, line width=0.9pt, mark=square*, mark size=1.1pt] coordinates {(1,4.200) (2,3.720) (3,2.640) (4,3.440) (5,1.800) (6,2.280) (7,1.040) (8,1.480) (9,1.000)};
    \addplot[color=kRedOne, line width=0.95pt, mark=*, mark size=1.1pt] coordinates {(1,4.909) (2,4.091) (3,2.909) (4,3.818) (5,2.364) (6,3.091) (7,1.227) (8,1.136) (9,1.000)};
  \end{axis}
\end{tikzpicture}
\caption{Dispersion and mean ranks under Protocol CB. Panel (a) shows the minimum, $Q_1$, median, $Q_3$, and maximum error over 30 runs on 30D CEC 2017 Composition $F_{20}$. Panel (b) gives Friedman mean ranks and their unrounded ratios $\mathrm{Rank}_{\mathrm{alg}} / \mathrm{Rank}_{\mathrm{CovSSO}}$.}\label{fig:box_rank}
\end{figure}

\subsection{Covariance, Crossover, and Proposal Ablations}\label{sec:ablation}

On eight functions, we isolate four changes to covariance adaptation, step size or crossover basis (\cref{tab:single_component}) and test branch removal and sampling laws in nine configurations (\cref{tab:ablation}). \cref{sec:hybrid_factorial} compares branches and allocation on all $41$ primary settings. The graphical abstract plots 30-run mean errors at 51 checkpoints on rotated 20D $F_1$ using code prepared with OpenAI Codex (GPT-6).
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \textbf{Crossover basis, step size, and rank weights.} On rotated 20D $F_1$, all four interventions in \cref{tab:single_component} significantly increase error ($p_{\mathrm{Holm}} \le 6.58\times 10^{-5}$). The largest increase comes from restricting Mode A to the canonical axes, which raises mean error from $9.47\times 10^{-14}$ to $0.391$. This contrast tests the availability of eigenbasis crossover in Mode A. The other operators still use the covariance estimate. Fixing $\sigma_q \equiv 0.22$ worsens 20D $F_2$ ($p_{\mathrm{Holm}} = 3.52\times 10^{-3}$) but improves unrotated 20D $F_3$ ($p_{\mathrm{Holm}} = 1.78\times 10^{-6}$). The effect of equal-trace B1 on 30D $F_{12}$ ($547.82$) is nonsignificant ($p_{\mathrm{Holm}} = 0.1707$). Uniform weights $w_i \equiv 1/\mu$ give rank $2.250$ vs.\ $2.875$. Varying $(H, p_{\mathrm{B1},0}, \mu/N)$ on 10D $F_4, F_6$ gives $p_{\mathrm{Holm}} \ge 0.4610$. These two tasks show no detectable difference and cannot establish formal equivalence.
\item \textbf{Net effects of removing B1 and B2.} Removing B1 led to $6/8$ Holm-significant changes. Errors increased on rotated 20D $F_1$ ($9.47\times 10^{-14} \to 1.03\times 10^{-7}$, $p_{\mathrm{Holm}} = 1.49\times 10^{-8}$), 20D $F_2$ ($39.26 \to 48.53$, $p_{\mathrm{Holm}} = 3.07\times 10^{-3}$), and 20D $F_4$ ($17.40 \to 22.84$, $p_{\mathrm{Holm}} = 0.0129$). They decreased on unrotated 20D Schaffer $F_3$ ($0.3560 \to 3.67\times 10^{-3}$, $p_{\mathrm{Holm}} = 1.15\times 10^{-6}$) and the block hybrids 20D $F_6$ ($63.50 \to 44.77$, $p_{\mathrm{Holm}} = 0.0162$) and 30D $F_{12}$ ($737.28 \to 311.30$, $p_{\mathrm{Holm}} = 1.88\times 10^{-3}$). Removing B2 gave $0/8$ Holm-significant differences ($p_{\mathrm{Holm}} \ge 0.8032$). For 10D $F_{11}$, the bootstrap $95\%$ interval for the interaction was $[-101.61, 15.08]$. Disabling B1 also changes the number of Mode-A calls and the memory updates, so these contrasts measure the net effects of the interventions.
\item \textbf{Gaussian controls with nominally matched variances.} Gauss.\ B1+B2 ranks $3.375$ among nine arms, compared with $4.125$ for the full CovSSO configuration ($4.000$ vs.\ $5.125$ among all eleven arms). The minimum in the 24-test Holm family is $p = 0.3080$. We find $0/41$ significant differences across all $41$ primary settings after joint Holm adjustment over 246 tests. These tests establish neither statistical equivalence nor an independent benefit from the B1 scale mixture and B2 Laplace law over their Gaussian controls.

On the 20D ellipsoid with $\kappa=10^6$, dyadic scaling of the box and objective preserves $30/30$ trajectories bit for bit (median $3.39\times 10^{-19}$). Non-dyadic translation preserves accuracy without bitwise identity ($4.58\times 10^{-19}$, $p = 0.8872$). A fixed QR rotation $R_{\mathrm{ell}}$ (seed $202699$) raises the median error to $3.54\times 10^{-3}$ ($p = 1.86\times 10^{-9}$).
\end{enumerate}

\begin{table}[!htbp]
\centering
\caption{30-seed split-branch ablation and nominally variance-matched Gaussian control across 10D, 20D, and 30D functions (mean error; strictly lowest exact rational mean per row is boldfaced). \textbf{w/o B1\&B2} disables B1 and B2 while retaining CovSSO's memory, cohort reduction, covariance adaptation, and adaptive eigenbasis crossover.}\label{tab:ablation}
\footnotesize
\setlength{\tabcolsep}{2.2pt}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}l r r r r r r r r r@{}}
\toprule
\textbf{Func.\ ($D$)} & \textbf{Full CovSSO} & \textbf{w/o Cov.} & \textbf{w/o B1} & \textbf{w/o B2} & \textbf{w/o B1\&B2} & \textbf{w/o Mem.} & \textbf{w/o Arch.} & \textbf{w/o Anneal.} & \textbf{Gauss.\ B1+B2} \\
\midrule
CEC22 $F_1$ ($20$) & $9.47\text{e-}14$ & $2.90\text{e+}03$ & $1.03\text{e-}07$ & $1.63\text{e-}13$ & $4.06\text{e-}08$ & $3.06\text{e-}11$ & $1.14\text{e-}11$ & $1.84\text{e-}08$ & $\mathbf{7.58\textbf{e-}14}$ \\
CEC22 $F_2$ ($20$) & $\mathbf{3.93\textbf{e+}01}$ & $4.88\text{e+}01$ & $4.85\text{e+}01$ & $4.17\text{e+}01$ & $4.85\text{e+}01$ & $4.59\text{e+}01$ & $4.45\text{e+}01$ & $4.28\text{e+}01$ & $4.41\text{e+}01$ \\
CEC22 $F_3$ ($20$) & $3.56\text{e-}01$ & $1.32\text{e-}02$ & $\mathbf{3.67\textbf{e-}03}$ & $5.43\text{e-}01$ & $1.58\text{e-}02$ & $9.05\text{e-}01$ & $2.00\text{e-}01$ & $4.23\text{e-}01$ & $3.16\text{e-}01$ \\
CEC22 $F_4$ ($20$) & $1.74\text{e+}01$ & $1.99\text{e+}01$ & $2.28\text{e+}01$ & $\mathbf{1.65\textbf{e+}01}$ & $2.43\text{e+}01$ & $2.24\text{e+}01$ & $1.86\text{e+}01$ & $2.77\text{e+}01$ & $1.85\text{e+}01$ \\
CEC22 $F_6$ ($20$) & $6.35\text{e+}01$ & $8.11\text{e+}01$ & $\mathbf{4.48\textbf{e+}01}$ & $6.43\text{e+}01$ & $4.49\text{e+}01$ & $7.90\text{e+}01$ & $6.52\text{e+}01$ & $7.80\text{e+}01$ & $5.70\text{e+}01$ \\
CEC22 $F_{11}$ ($10$) & $5.35\text{e+}01$ & $1.83\text{e+}01$ & $2.34\text{e+}01$ & $7.84\text{e+}01$ & $\mathbf{5.01\textbf{e+}00}$ & $3.51\text{e+}01$ & $6.18\text{e+}01$ & $4.35\text{e+}01$ & $2.51\text{e+}01$ \\
CEC17 $F_6$ ($30$) & $6.68\text{e+}01$ & $7.65\text{e+}01$ & $6.99\text{e+}01$ & $6.76\text{e+}01$ & $7.60\text{e+}01$ & $9.40\text{e+}01$ & $\mathbf{6.48\textbf{e+}01}$ & $9.29\text{e+}01$ & $6.51\text{e+}01$ \\
CEC17 $F_{12}$ ($30$) & $7.37\text{e+}02$ & $\mathbf{2.45\textbf{e+}02}$ & $3.11\text{e+}02$ & $6.31\text{e+}02$ & $2.91\text{e+}02$ & $1.20\text{e+}03$ & $6.47\text{e+}02$ & $3.36\text{e+}02$ & $5.01\text{e+}02$ \\
\midrule
\textbf{9-Arm Rank} & $4.125$ & $5.500$ & $4.375$ & $4.750$ & $4.625$ & $7.125$ & $4.875$ & $6.250$ & $\mathbf{3.375}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[!htbp]
\centering
\caption{30-seed single-component isolation study on the eight ablation functions (mean error; lowest exact rational mean per row is boldfaced). Asterisks ($^*$) denote paired two-sided Wilcoxon differences against \textbf{Full CovSSO} surviving 32-test joint Holm adjustment ($\alpha = 0.05$).}\label{tab:single_component}
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}l r r r r r@{}}
\toprule
\textbf{Func.\ ($D$)} & \textbf{Full CovSSO} & \textbf{B1 Equal-Trace} & \textbf{Mode A Canon.} & \textbf{Fixed $\sigma_q = 0.22$} & \textbf{Equal $w_i = 1/\mu$} \\
\midrule
CEC22 $F_1$ ($20$) & $\mathbf{9.47\textbf{e-}14}$ & $3.18\text{e-}08^*$ & $3.91\text{e-}01^*$ & $9.04\text{e-}10^*$ & $5.81\text{e-}10^*$ \\
CEC22 $F_2$ ($20$) & $\mathbf{3.93\textbf{e+}01}$ & $4.26\text{e+}01$ & $4.38\text{e+}01$ & $4.87\text{e+}01^*$ & $4.38\text{e+}01$ \\
CEC22 $F_3$ ($20$) & $3.56\text{e-}01$ & $4.28\text{e-}01$ & $5.56\text{e-}02^*$ & $\mathbf{3.61\textbf{e-}03}^*$ & $6.06\text{e-}02^*$ \\
CEC22 $F_4$ ($20$) & $1.74\text{e+}01$ & $1.80\text{e+}01$ & $1.77\text{e+}01$ & $1.88\text{e+}01$ & $\mathbf{1.70\textbf{e+}01}$ \\
CEC22 $F_6$ ($20$) & $6.35\text{e+}01$ & $6.97\text{e+}01$ & $7.33\text{e+}01$ & $\mathbf{5.58\textbf{e+}01}$ & $5.78\text{e+}01$ \\
CEC22 $F_{11}$ ($10$) & $5.35\text{e+}01$ & $3.51\text{e+}01$ & $5.02\text{e+}01$ & $\mathbf{1.00\textbf{e+}01}$ & $3.51\text{e+}01$ \\
CEC17 $F_6$ ($30$) & $6.68\text{e+}01$ & $\mathbf{6.65\textbf{e+}01}$ & $6.79\text{e+}01$ & $7.08\text{e+}01$ & $6.67\text{e+}01$ \\
CEC17 $F_{12}$ ($30$) & $7.37\text{e+}02$ & $\mathbf{4.00\textbf{e+}02}$ & $9.99\text{e+}02$ & $4.53\text{e+}02$ & $4.03\text{e+}02$ \\
\midrule
\textbf{5-Arm Rank} & $2.875$ & $2.875$ & $4.000$ & $3.000$ & $\mathbf{2.250}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Common-Budget Comparisons and Held-Out Tests of Covariance and Allocation}\label{sec:hybrid_factorial}

The seven Protocol-CB configurations in \cref{tab:baseline_configs} are compared in \cref{tab:hybrids_cb}. We match population-scaling rules when comparing covariance-learning DE with adapted DE--CMA hybrids. The held-out study varies B1 allocation and the covariance configuration of Mode A. Mohamed et al.\ \cite{mohamed2017spacma} designed LSHADE-SPACMA for the $10{,}000D$-evaluation CEC 2017 budget with $N_{\mathrm{init}} = 18D$. Our budget is $1{,}000D$ evaluations ($\mathrm{MaxFEs} = 10{,}000$ on engineering). We therefore test \emph{both} population rules. The \textbf{LSHADE-SPACMA (budget-scaled)} variant uses $N_{\mathrm{init}} = \min(\max(18D, 36), \max(60, \lfloor\mathrm{MaxFEs}/120\rfloor)) = 83, 166, 250$ at $D = 10, 20, 30$ and $36, 54, 72, 83$ for the primary engineering problems with $D = 2, 3, 4, 7$, matching budget-scaled L-SHADE. It uses normalized-box midpoint repair \eqref{eq:midpoint_rep}, clips the CMA reward share to $[0.2, 0.8]$ from an initial $0.50$, and applies canonical-axis binomial crossover to CMA mutants. The uncapped \textbf{LSHADE-SPACMA ($18D$)} variant uses $N_{\mathrm{init}} = \max(36, 18D) = 180, 360, 540$ at $D = 10, 20, 30$ and $36, 54, 72, 126$ on the primary engineering problems.

\begin{table}[!htbp]
\centering
\caption{Configuration summary of the seven adaptive and hybrid Protocol-CB solvers compared across all $41$ primary settings in \cref{tab:hybrids_cb} ($100\%$ budget exhaustion, seeds $202601$--$202630$).}\label{tab:baseline_configs}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.171\linewidth} >{\raggedright\arraybackslash}p{.22\linewidth} >{\raggedright\arraybackslash}p{.116\linewidth} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{.178\linewidth}@{}}
\toprule
\textbf{Solver Variant} & \textbf{Initial $N_{\mathrm{init}}$ ($10/20/30\mathrm{D}$)} & \textbf{Schedule} & \textbf{Parameter, Metric \& Crossover Mechanism} & \textbf{Box Repair} \\
\midrule
L-SHADE (budget-scaled) \cite{tanabe2014lshade} & $83 / 166 / 250$ (eng.\ $36,54,72,83$) & LPSR $\to 4$ & $H=6$ Cauchy $F$, normal $\mathrm{CR}$, archive, canonical crossover & Parent midpoint before crossover$^\dagger$ \\
L-SHADE ($18D$) \cite{tanabe2014lshade} & $180 / 360 / 540$ (eng.\ $36,54,72,126$) & LPSR $\to 4$ & Uncapped $\max(36,18D)$ initial population & Parent midpoint before crossover$^\dagger$ \\
CMA-ES (CB) \cite{hansen2001cma} & $4 + \lfloor 3\ln D\rfloor$ ($10/12/14$; eng.\ $6$--$9$) & Restarted & Path-cumulated rank-$1$/rank-$\mu$ $C$, deterministic seed+$10^5r$ restarts & Reflective bound transform \\
CoBiDE \cite{wang2014cobide} & $60 / 60 / 60$ (eng.\ $60$) & Fixed $60$ & Top-$50\%$ sample cov.\ ($ps=0.5$), eigen-xover $pb=0.4$, bimodal Cauchy $F,\mathrm{CR}$ & Parent midpoint \eqref{eq:midpoint_rep} \\
LSHADE-SPACMA (budget-scaled) & $83 / 166 / 250$ (eng.\ $36,54,72,83$)$^*$ & LPSR $\to 4$ & Adapted CB hybrid \cite{mohamed2017spacma}: first-half $F \in [0.45,0.55]$, class share $\in [0.2,0.8]$, canonical binomial crossover on CMA mutants & Parent midpoint \eqref{eq:midpoint_rep} \\
LSHADE-SPACMA ($18D$) & $180 / 360 / 540$ (eng.\ $36,54,72,126$) & LPSR $\to 4$ & Uncapped $N_{\mathrm{init}} = \max(36,18D)$ counterpart of adapted LSHADE-SPACMA & Parent midpoint \eqref{eq:midpoint_rep} \\
CovSSO (ours) & $44 / 80 / 84$ (eng.\ $44$)$^*$ & LPSR $\to N_{\min}$ & Dynamic rank $\mu(t)$ vanguard, shared path-cumulated $C^{(t)}$ across Mode-A eigen-xover, uncrossed Mode-B1 GSM, and $\tau_i>14$ Mode-B2 Laplace & Parent midpoint \eqref{eq:midpoint_rep} \\
\bottomrule
\end{tabularx}
\par\vspace{2pt}\raggedright\scriptsize $^*$Primary engineering models have $D \in \{2,3,4,7\}$ ($\mathrm{MaxFEs}=10{,}000$, cap $83$); on the four held-out engineering models ($D \in \{4,5,10,14\}$, $\mathrm{MaxFEs}=10{,}000$) in \cref{tab:ood_factorial}, LSHADE-SPACMA (budget-scaled) uses $N_{\mathrm{init}} = 72, 83, 83, 83$ and CovSSO uses $N_{\mathrm{init}} = 44, 44, 44, 56$. $^\dagger$MEALPY 3.1.0 repairs the mutant with the parent and the violated bound before binomial crossover, then checks the trial against the bounds.
\end{table}

\paragraph{1. Seven-Solver Hybrid Comparison, Uncapped $18D$ Scaling, and CMA-Crossover Control (\cref{tab:hybrids_cb} and \cref{tab:f1_ert})}
The configuration comparisons in \cref{tab:hybrids_cb} and the hitting times in \cref{tab:f1_ert} address different aspects of performance. We also report single-core timing.
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \textbf{CoBiDE and uncapped $18D$ schedules.} We compare complete configurations at $1{,}000D$ evaluations on CEC tasks and $10{,}000$ evaluations on engineering tasks. CovSSO outperforms CoBiDE in all four suites ($38/3/0$ Mann--Whitney--Holm wins/undecided/losses and $34/6/1$ with paired Wilcoxon--Holm tests). The solvers differ in cohort-size schedule, parameter adaptation, archive use, and proposal operators. The contrast therefore measures their aggregate performance and cannot isolate any one component. Against uncapped variants, CovSSO records $27/8/6$ MW--Holm wins/undecided/losses against L-SHADE ($18D$) and $17/10/14$ against LSHADE-SPACMA ($18D$) ($14/14/13$ paired).

We also compared budget-scaled and uncapped initialization retrospectively, pairing by seed across all $41$ declared tasks. Two-sided Wilcoxon tests with Holm adjustment within each suite yield $31/9/1$ ($9/3/0, 9/2/1, 12/0/0, 1/4/0$) for L-SHADE and $23/17/1$ ($5/7/0, 9/2/1, 8/4/0, 1/4/0$) for LSHADE-SPACMA ($27/14/0$ and $22/18/1$ under single $41$-test Holm families). The two population rules coincide on four of the five engineering tasks (Spring $54$, Welded Beam $72$, Pressure Vessel $72$, and Three-Bar Truss $36$). Only the seven-dimensional Speed Reducer changes, from $126$ to $83$ individuals. Both $1/4/0$ engineering records therefore reflect wins on the same task. The absolute mean differences are $5.59\times 10^{-5}$ for L-SHADE and $7.11\times 10^{-9}$ for LSHADE-SPACMA near $2{,}994.42$. Adjusted $p$-values alone cannot establish practical engineering importance.

Excluding the four identical comparisons in a separate retrospective $37$-task sensitivity analysis yields $31/5/1$ and $23/13/1$ within suites ($27/10/0$ and $22/14/1$ under pooled $37$-test Holm adjustment). Dropping both uncapped columns from the engineering ranking leaves CovSSO first among the five remaining configurations at mean rank $2.300$. These retrospective comparisons favor budget scaling for the budgets tested here. They do not establish an optimal schedule.
\item \textbf{Landscape dependence and exact versus grid-based $F_1$ hitting times.} Against budget-scaled LSHADE-SPACMA on Cooperlake, CovSSO records $5/15/21$ MW--Holm counts ($6/14/21$ paired). Budget-scaled LSHADE-SPACMA leads on 30D by mean rank ($2.000$ vs.\ $3.333$ among 7 solvers, $1.833$ on Cooperlake and $1.750$ on Xeon among 6 solvers after excluding $18D$ SPACMA). It wins on unrotated Schaffer, rotated Levy, Rastrigin, and 30D compositions ($F_{20}, F_{22}, F_{24}$). CovSSO leads on constrained engineering. It has lower Cooperlake terminal mean errors on five valley or constrained problems. These are 20D rotated Zakharov $F_1$ ($9.47\times 10^{-14}$ vs.\ $6.47\times 10^{3}$, paired $p_{\mathrm{Holm}} = 0.0147$, unpaired MW $p_{\mathrm{Holm}} = 0.2075$), 20D rotated Rosenbrock $F_2$ ($39.3$ vs.\ $48.9$, MW $p_{\mathrm{Holm}} = 0.0089$, paired $0.0030$), 30D Bent Cigar $F_1$ ($2.62\times 10^{-6}$ vs.\ $5.40$, MW $p_{\mathrm{Holm}} = 3.62\times 10^{-10}$, paired $2.24\times 10^{-8}$), 30D rotated Rosenbrock $F_3$ ($60.6$ vs.\ $87.3$, MW $p_{\mathrm{Holm}} = 1.01\times 10^{-7}$, paired $3.54\times 10^{-7}$), and Tension/Compression Spring ($0.012672$ vs.\ $0.012924$, MW $p_{\mathrm{Holm}} = 1.92\times 10^{-6}$, paired $8.20\times 10^{-7}$).

To test whether canonical-axis binomial crossover on CMA mutants accounts for this gap, we disabled it in budget-scaled LSHADE-SPACMA on all $41$ tasks ($7/28/6$ paired Holm wins/undecided/losses for standard vs.\ uncrossed SPACMA). Removing crossover significantly reduced SPACMA's Cooperlake mean error on the quadratic valleys 20D $F_1$ ($6.47\times 10^{3} \to 4.36\times 10^{-14}$, $p_{\mathrm{Holm},41} = 0.0135$) and 30D $F_1$ ($5.40 \to 3.64\times 10^{-3}$, $p_{\mathrm{Holm},41} = 7.64\times 10^{-8}$). Within SPACMA, we detected no significant effect on 20D $F_2$ ($p_{\mathrm{Holm},41} = 0.2511$), 30D $F_3$ ($0.2280$), or Spring ($1.0000$).

Removing crossover substantially improved budget-scaled LSHADE-SPACMA on both $F_1$ tasks. In an exploratory $41$-task comparison, we paired CovSSO and uncrossed LSHADE-SPACMA by first evaluation. Both $20\mathrm{D}$ $F_1$ means approached numerical precision of order $10^{-14}$ ($9.47\times 10^{-14}$ vs.\ $4.36\times 10^{-14}$). CovSSO had $2$ lower errors, $12$ ties, and $16$ higher errors (signed-rank $p_{\mathrm{Holm},41} = 0.0128$, exact sign-test $p_{\mathrm{Holm},41} = 0.0276$). Differences at this scale do not warrant a claim of practical superiority. A measurable $30/30$-pair difference remained on $30\mathrm{D}$ $F_1$ ($2.62\times 10^{-6}$ vs.\ $3.64\times 10^{-3}$, $p_{\mathrm{Holm},41} = 7.64\times 10^{-8}$ under both tests). This ablation leaves the effects of the cohort-size and covariance schedules unresolved on Rosenbrock ($20\mathrm{D}$ $F_2$, $30\mathrm{D}$ $F_3$) and Spring.

The results in \cref{tab:f1_ert} give CovSSO lower unimodal $F_1$ $\mathrm{ERT}$ than both budget-scaled LSHADE-SPACMA and budget-scaled L-SHADE. The lead holds for \emph{exact evaluation-level first-hit times} and for upper bounds from the 51-checkpoint grid, and persists across thresholds $10\tau, \tau$, and $0.1\tau$.
\item \textbf{Single-core runtime.} We timed the solvers on one pinned thread of the Xeon validation host ($T_0 = 1.2997\,\mathrm{s}$ median, $5$-seed $1{,}000D$ timing on $F_1$ with $T_1 = 0.0591, 0.1189, 0.1089\,\mathrm{s}$ at $D = 10, 20, 30$). The normalized overheads $(\hat{T}_2 - T_1)/T_0$ are $(0.0261, 0.0545, 0.0874)$ for CoBiDE, $(0.0953, 0.1432, 0.1913)$ for budget-scaled LSHADE-SPACMA, and $(0.1291, 0.1956, 0.2933)$ for CovSSO ($(0.0777, 0.1189, 0.1763)$ on Cooperlake at $T_0 = 1.3244\,\mathrm{s}$). CovSSO's overhead reflects its eigenbasis projections across the full cohort.
\end{itemize}

\begin{table}[!htbp]
\centering
\caption{Direct 41-setting Protocol-CB comparison across seven adaptive and hybrid configurations on the Cooperlake Reference Stack ($30$ seeds per setting). Rows report exact-rational-mean 7-solver Friedman ranks (lowest boldfaced), within-opponent Mann--Whitney--Holm Win/Undecided/Loss counts of CovSSO vs.\ each comparator, and seed-paired Wilcoxon--Holm counts ($\alpha = 0.05$; BS = budget-scaled, $N_{\mathrm{init}} = \min(\max(18D, 36), \max(60, \lfloor\mathrm{MaxFEs}/120\rfloor))$).}\label{tab:hybrids_cb}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}l l c c c c c c c@{}}
\toprule
\textbf{Suite ($D$, $n$)} & \textbf{Metric} & \textbf{L-SHADE (BS)} & \textbf{L-SHADE ($18D$)} & \textbf{CMA-ES (CB)} & \textbf{CoBiDE} & \textbf{SPACMA (BS)} & \textbf{SPACMA ($18D$)} & \textbf{CovSSO} \\
\midrule
CEC22 ($10$, $12$) & Rank & \textbf{3.000} & 4.167 & 4.542 & 5.833 & 3.375 & 3.500 & 3.583 \\
\hspace{4pt}MW--Holm W/U/L & CB & 3/8/1 & 8/3/1 & 6/6/0 & 11/1/0 & 0/6/6 & 4/4/4 & --- \\
\hspace{4pt}Paired--Holm W/U/L & CB & 2/9/1 & 6/5/1 & 4/7/1 & 8/4/0 & 0/7/5 & 3/5/4 & --- \\
\midrule
CEC22 ($20$, $12$) & Rank & \textbf{3.250} & 4.000 & 4.250 & 6.083 & 3.333 & 3.583 & 3.500 \\
\hspace{4pt}MW--Holm W/U/L & CB & 7/0/5 & 8/2/2 & 6/2/4 & 12/0/0 & 2/5/5 & 6/2/4 & --- \\
\hspace{4pt}Paired--Holm W/U/L & CB & 7/0/5 & 7/3/2 & 5/4/3 & 11/1/0 & 3/4/5 & 5/3/4 & --- \\
\midrule
CEC17 ($30$, $12$) & Rank & 3.417 & 5.500 & 3.667 & 6.417 & \textbf{2.000} & 3.667 & 3.333 \\
\hspace{4pt}MW--Holm W/U/L & CB & 6/3/3 & 9/2/1 & 5/3/4 & 11/1/0 & 2/2/8 & 6/2/4 & --- \\
\hspace{4pt}Paired--Holm W/U/L & CB & 6/3/3 & 9/2/1 & 5/4/3 & 11/1/0 & 2/1/9 & 5/4/3 & --- \\
\midrule
Eng.\ ($5$ models) & Rank & 3.400 & 3.600 & 3.800 & 5.200 & 4.300 & 4.700 & \textbf{3.000} \\
\hspace{4pt}MW--Holm W/U/L & CB & 2/1/2 & 2/1/2 & 2/2/1 & 4/1/0 & 1/2/2 & 1/2/2 & --- \\
\hspace{4pt}Paired--Holm W/U/L & CB & 2/2/1 & 2/2/1 & 2/1/2 & 4/0/1 & 1/2/2 & 1/2/2 & --- \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[!htbp]
\centering
\caption{Unimodal $F_1$ Evaluations-to-Target ($\mathrm{ERT} = \sum \mathrm{FEs}_{\mathrm{hit/cap}} / n_{\mathrm{hit}}$) reporting \textbf{exact evaluation-level first-hit $\mathrm{ERT}$ / 51-checkpoint grid $\mathrm{ERT}$} (and $n_{\mathrm{hit}}/30$ successes) on the Cooperlake Reference Stack (BS = budget-scaled).$^\ddagger$}\label{tab:f1_ert}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}l c c c@{}}
\toprule
\textbf{Task ($D$, Target $\tau$)} & \textbf{CovSSO Exact / Grid ($n_{\mathrm{hit}}$)} & \textbf{LSHADE-SPACMA (BS) Exact / Grid ($n_{\mathrm{hit}}$)} & \textbf{L-SHADE (BS) Exact / Grid ($n_{\mathrm{hit}}$)} \\
\midrule
CEC22 $F_1$ ($10\mathrm{D}$, $10^{-8}$) & $6{,}075.1$ / $6{,}160.0$ ($30/30$) & $8{,}337.9$ / $8{,}438.5$ ($26/30$) & $37{,}090.1$ / $37{,}200.0$ ($8/30$) \\
CEC22 $F_1$ ($20\mathrm{D}$, $10^{-2}$) & $10{,}520.1$ / $10{,}773.3$ ($30/30$) & $26{,}857.9$ / $27{,}088.9$ ($18/30$) & $58{,}970.9$ / $59{,}120.0$ ($10/30$) \\
CEC17 $F_1$ ($30\mathrm{D}$, $10^{1}$) & $21{,}610.3$ / $21{,}920.0$ ($30/30$) & $30{,}587.6$ / $30{,}835.7$ ($28/30$)$^\ddagger$ & $\infty$ ($0/30$) \\
\bottomrule
\end{tabular}%
}
\par\vspace{2pt}\raggedright\scriptsize $^\ddagger$On the Xeon Validation Stack, 30D $F_1$ LSHADE-SPACMA (budget-scaled) achieves $29/30$ hits with exact $\mathrm{ERT} = 29{,}428.4$ and 51-grid $\mathrm{ERT} = 29{,}793.1$.
\end{table}

\paragraph{2. Operator allocation on 41 settings and a held-out $2\times 2$ comparison (\cref{tab:ood_factorial})}
We extended the branch and allocation controls to all $41$ primary settings. We used paired Wilcoxon tests with joint Holm adjustment over $246$ tests and archived the full $41\times 6$ matrix of adjusted $p$-values. From the perspective of the full CovSSO configuration, the win/undecided/loss counts are $7/27/7$ without B1, $0/41/0$ without B2, $8/26/7$ against Mode A alone with covariance, $0/41/0$ against Gaussian B1+B2, $8/25/8$ against canonical Mode A alone, and $0/36/5$ when we replace vanguard-priority B1 selection with \textbf{Random non-B2 B1 allocation} (minimum cross-group exact sign-test value $p_{\mathrm{Holm},24} = 0.9258$).

We retested Priority against Random B1 on $4{,}920$ fresh runs paired by first evaluation (seeds $9300001+$, $82$-test Holm adjustment). The counts were $1/37/3$ with adaptive $p_{\mathrm{B1}}$ and $1/35/5$ with fixed $p_{\mathrm{B1}} \equiv 0.50$. Random B1 won on 30D Bent Cigar $F_1$ ($2.11\times 10^{-8}$ vs.\ $2.23\times 10^{-6}$, $p_{\mathrm{Holm}} = 2.94\times 10^{-7}$), and Vanguard Priority won on Tension/Compression Spring ($0.012672$ vs.\ $0.012721$, $p_{\mathrm{Holm}} = 0.0138$).

To test generalization beyond the development problems, we ran a held-out $12$-task $2\times 2$ factorial experiment. The \textbf{allocation} factor compares Vanguard Priority with Random non-B2. The \textbf{metric} factor compares a Shared path-cumulated $C^{(t)}$ across A, B1, and B2 with a Separate configuration. In Separate, \emph{only} Mode A computes a CoBiDE-style sample-covariance eigenbasis from the top $50\%$ of a single generation every $K_D$ generations. B1 and B2 retain the path-cumulated $C^{(t)}$. We checked the basis used by each branch. Separate costs $233$--$343$ extra dense eigendecompositions per run.

We included \textbf{LSHADE-SPACMA (budget-scaled)} as a comparator. The held-out set comprises eight previously unused Opfunu v1.2.0 IEEE CEC 2014 functions ($30\mathrm{D}$, $F_1, F_3, F_{17}, F_{20}$ and $20\mathrm{D}$, $F_8, F_9, F_{15}, F_{23}$) and four previously unused Enoppy v1.0.0 designs (Cantilever Beam $5\mathrm{D}$, Corrugated Bulkhead $4\mathrm{D}$, Rolling Element Bearing $10\mathrm{D}$, Industrial Refrigeration $14\mathrm{D}$).

Changing from Shared to Separate replaces Mode A's path-cumulated $C^{(t)}$ with a memoryless top-$50\%$ sample covariance at the same time as it removes sharing. The contrast therefore compares two covariance configurations. It cannot isolate the effect of sharing with the estimator held fixed. We tested simple contrasts against Priority + Shared ($36$-test Holm adjustment) and the standard $2\times 2$ factorial contrasts ($\mathrm{Alloc} = \frac{1}{2}[(a-b)+(c-d)]$, $\mathrm{Metric} = \frac{1}{2}[(a-c)+(b-d)]$, $\mathrm{Inter} = (a-b)-(c-d)$, with a separate $36$-test Holm adjustment). We repeated the comparisons on both software stacks and with an independent seed batch ($17060001+$).
\begin{itemize}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \textbf{Rotated Discus and the seed sensitivity of hybrid functions.} We compared the two metrics on 30D CEC 2014 $F_3$ and the other held-out tasks, starting with Priority + Shared versus Priority + Separate (seeds $6100001+$). The counts were $1/11/0$ on both Cooperlake and Xeon, then $3/9/0$ on Cooperlake with fresh seeds $17060001+$ and $1/11/0$ on Xeon with fresh seeds. Only 30D CEC 2014 $F_3$ Rotated Discus remained Holm-significant on both platforms in both seed batches ($3.58\times 10^{-12}$ vs.\ $1.47\times 10^{-8}$ in \cref{tab:ood_factorial}). The ratio of Separate to Shared mean error ranged from $660\times$ to $4{,}626\times$ across the four combinations. The other three comparisons were $1.10\times 10^{-11}$ vs.\ $7.28\times 10^{-9}$ on Xeon $6100001+$, $3.10\times 10^{-12}$ vs.\ $4.49\times 10^{-9}$ on Cooperlake $17060001+$, and $2.27\times 10^{-12}$ vs.\ $1.05\times 10^{-8}$ on Xeon $17060001+$. The paired analysis gave $30/30$ improvements, a median difference of $-6.37\times 10^{-10}$, and $95.72\%$ order-statistic confidence intervals of $[-1.99\times 10^{-9}, -3.49\times 10^{-10}]$ on Cooperlake and $[-1.43\times 10^{-9}, -3.37\times 10^{-10}]$ on Xeon ($p_{\mathrm{Holm},36} = 6.71\times 10^{-8}$).

On 30D Hybrid $F_{20}$, the sample mean improved ($1.10\times 10^3$ vs.\ $1.55\times 10^3$, median difference $-429$, $95.72\%$ CI $[-910, -75.1]$ on Cooperlake and $[-649, +29.5]$ on Xeon). The contrast did not survive multiplicity adjustment ($p_{\mathrm{Holm},36} = 1.0000$ on $6100001+$, then $0.2089$ on Cooperlake and $0.8452$ on Xeon for $17060001+$).

In the $2\times 2$ decomposition, the \textbf{metric main effect} favored Shared over Separate with counts $2/10/0$ on Cooperlake ($F_3, F_{17}$) and $3/9/0$ on Xeon ($4/8/0$ and $2/10/0$ with fresh seeds). The \textbf{allocation main effect} favored Random over Priority on $3$--$5$ tasks ($0/9/3$ on Cooperlake, $0/9/3$ on Xeon). The $4$-arm Cooperlake mean ranks were $1.917$ for Random + Shared, $2.000$ for Random + Separate, $2.667$ for Priority + Shared, and $3.417$ for Priority + Separate. The \textbf{interaction} counts were $0/12/0$ in every batch. Nonsignificance does not prove zero interaction.
\item \textbf{Feasibility and the size of engineering differences.} On Cantilever Beam, Corrugated Bulkhead, and Rolling Element Bearing, $100\%$ of runs ($150/150$ per model) met the native double-precision feasibility criterion $\max_k g_k^{\mathrm{fp64}}(x) \le 0$. Comparing Random + Shared with Priority + Shared on both stacks, the relative mean gaps near active boundaries were three orders of magnitude below the practical threshold $10^{-9}$. On 4D Corrugated Bulkhead (mean $6.84296$), the mean difference was $8.94\times 10^{-13}$ (relative $1.31\times 10^{-13}$, $p_{\mathrm{Holm},36} = 5.89\times 10^{-5}$) on Cooperlake and $9.97\times 10^{-13}$ (relative $1.46\times 10^{-13}$, $p_{\mathrm{Holm},36} = 5.72\times 10^{-5}$) on Xeon. On 10D Rolling Element Bearing (mean $3.99618\times 10^{4}$, shown as $4.00\text{e+}04$ in \cref{tab:ood_factorial}), the corresponding differences were $3.04\times 10^{-8}$ (relative $7.61\times 10^{-13}$, nonsignificant at $p_{\mathrm{Holm},36} = 0.0531$) on Cooperlake and $4.03\times 10^{-8}$ (relative $1.01\times 10^{-12}$, $p_{\mathrm{Holm},36} = 0.0074$) on Xeon.

On 14D \textbf{Industrial Refrigeration}, which has $15$ nonlinear inequality constraints, $4 / 150$ runs failed native $\mathrm{fp64}$ feasibility, with residual $\max_k g_k \approx 0.96875$ and penalized objective $F_{\mathrm{pen}} \approx 9.69\times 10^7$. Priority + Shared had $29/30$ feasible runs ($96.67\%$, exact Clopper--Pearson $95\%$ CI $[82.78\%, 99.92\%]$), a penalized mean of $3.23\times 10^6$, and a conditional feasible mean and median of $0.03509$ and $0.03365$. Random + Shared had $28/30$ feasible runs ($93.33\%$, CI $[77.93\%, 99.18\%]$, penalized mean $6.46\times 10^6$, feasible mean $0.03588$, median $0.03380$). Priority + Separate had $29/30$ ($96.67\%$, CI $[82.78\%, 99.92\%]$, penalized mean $3.23\times 10^6$, feasible mean $0.03715$, median $0.03403$). Random + Separate and budget-scaled LSHADE-SPACMA each had $30/30$ feasible runs ($100\%$, CI $[88.43\%, 100\%]$), with feasible means of $0.03673$ and $0.03830$ and medians of $0.03442$ and $0.03523$, respectively. The primary ranks in \cref{tab:ood_factorial} include every penalized failure so that filtering cannot conceal differences in feasibility.
\item \textbf{Greedy replacement and posterior dispersion.} We tracked the same seed batch ($9300001+$) on two tasks. On 30D CEC 2017 $F_1$, the means for Priority and Random were $2.23\times 10^{-6}$ and $2.11\times 10^{-8}$ on Cooperlake and $4.08\times 10^{-6}$ and $1.46\times 10^{-8}$ on Xeon. On constrained Spring they were $0.01267233$ and $0.01272100$ on Cooperlake and $0.01267318$ and $0.01272122$ on Xeon. We distinguish repair at the box bounds \eqref{eq:midpoint_rep} from behavior near nonlinear constraints $g_k(x) \le 0$.

Mode B1 \eqref{eq:mode_b1} always centers proposals near $m_{\mathrm{lead}}^{(t)}$ and replaces parents greedily according to $f(u_i) \le f(x_i^{(t)})$. Redirecting B1 proposals to lagging posterior parents ($i > \mu$) raised B1's strict parent-improvement rate on unimodal 30D $F_1$ from $31.42\%$ to $51.43\%$ (Xeon $31.61\% \to 51.46\%$, initial draw rate $49.90\%$, post-safeguard inclusion rate $50.27\%$). Outliers moved toward the valley floor without a collapse in pooled second-half ($\rho \in [0.50, 1.00]$) posterior normalized RMS dispersion (medians $2.62\times 10^{-4}$ vs.\ $3.75\times 10^{-4}$, $p_{\mathrm{Holm},4} = 1.0000$).

An exploratory analysis used $12$ quarterly comparisons ($\rho \in [0.50, 0.75)$ vs.\ $\rho \in [0.75, 1.00]$ across both stacks with shared seeds, both tasks, and $\{Q_3, Q_4, \log(Q_4/Q_3)\}$). Fourth-quarter log contraction $\log(\mathrm{RMS}_{Q_4}/\mathrm{RMS}_{Q_3})$ was faster under Random than under Vanguard Priority on 30D CEC 2017 $F_1$ (Cooperlake medians $-4.52$ vs.\ $-2.87$, $p_{\mathrm{Holm},12} = 2.87\times 10^{-7}$, and Xeon $-4.67$ vs.\ $-2.85$, $p_{\mathrm{Holm},12} = 9.55\times 10^{-5}$).

On Spring, the increase in B1's strict parent-improvement rate ($44.17\% \to 58.97\%$) came with direct replacement of feasible posterior parents near active nonlinear constraints. The displaced parents satisfied $\max_k g_k(x_i) \in [-10^{-5}, 0]$ in $14{,}213 / 14{,}735$ accepted second-half posterior B1 replacements on Cooperlake and $13{,}867 / 14{,}415$ on Xeon. Second-half posterior normalized RMS dispersion fell by a factor of $4.5\times$, from median $1.16\times 10^{-4}$ to $2.56\times 10^{-5}$ ($p_{\mathrm{Holm},4} = 0.00138$ on Cooperlake, $0.00222$ on Xeon). Mode A's box-repair rate ($4.68\% \to 3.10\%$) and strict improvement rate ($29.03\% \to 26.70\%$) also fell. These observations document the loss of posterior dispersion under random B1 replacement on Spring. They do not show that changing the acceptance rule alone to a non-greedy one would improve Spring cost.
\end{itemize}

\begin{table}[!htbp]
\centering
\caption{Controlled 12-task held-out $2\times 2$ factorial experiment (\textbf{Allocation}: Vanguard Priority vs.\ Random non-B2 $\times$ \textbf{Metric}: Shared path-cumulated $C^{(t)}$ vs.\ Separate Mode-A top-$50\%$ sample covariance with B1 and B2 retaining $C^{(t)}$) and \textbf{LSHADE-SPACMA (budget-scaled, BS)} on the Cooperlake Reference Stack ($30$ first-FE-paired seeds $6100001+$). Lowest exact rational mean per row is boldfaced; superscripts $+, =, -$ mark paired Wilcoxon significance of \textbf{Priority + Shared} vs.\ each comparator under 36-test joint Holm (factorial arms) and 12-test Holm (LSHADE-SPACMA).$^\dagger$}\label{tab:ood_factorial}
\footnotesize
\setlength{\tabcolsep}{3.1pt}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}l r r r r r@{}}
\toprule
\textbf{Held-Out Task ($D$)} & \textbf{Priority + Shared} & \textbf{Random + Shared} & \textbf{Priority + Separate} & \textbf{Random + Separate} & \textbf{LSHADE-SPACMA (BS)} \\
\midrule
CEC14 $F_1$ ($30$) & $1.91\text{e+}04$ & $\mathbf{1.60\textbf{e+}04}^=$ & $3.00\text{e+}04^=$ & $2.33\text{e+}04^=$ & $2.35\text{e+}04^=$ \\
CEC14 $F_3$ ($30$) & $\mathbf{3.58\textbf{e-}12}$ & $1.32\text{e-}11^=$ & $1.47\text{e-}08^+$ & $3.77\text{e-}09^+$ & $3.83\text{e-}11^=$ \\
CEC14 $F_8$ ($20$) & $\mathbf{1.12\textbf{e+}00}$ & $1.24\text{e+}00^=$ & $2.45\text{e+}00^=$ & $1.72\text{e+}00^=$ & $1.43\text{e+}00^=$ \\
CEC14 $F_9$ ($20$) & $1.40\text{e+}01$ & $1.14\text{e+}01^-$ & $1.41\text{e+}01^=$ & $1.09\text{e+}01^-$ & $\mathbf{4.36\textbf{e+}00}^-$ \\
CEC14 $F_{15}$ ($20$) & $2.22\text{e+}00$ & $2.14\text{e+}00^=$ & $2.23\text{e+}00^=$ & $\mathbf{2.02\textbf{e+}00}^=$ & $2.05\text{e+}00^=$ \\
CEC14 $F_{17}$ ($30$) & $3.90\text{e+}03$ & $\mathbf{3.49\textbf{e+}03}^=$ & $5.74\text{e+}03^=$ & $5.57\text{e+}03^=$ & $8.03\text{e+}03^=$ \\
CEC14 $F_{20}$ ($30$) & $1.10\text{e+}03$ & $\mathbf{5.77\textbf{e+}02}^=$ & $1.55\text{e+}03^=$ & $8.17\text{e+}02^=$ & $2.66\text{e+}03^=$ \\
CEC14 $F_{23}$ ($20$) & $2.20\text{e+}02$ & $2.15\text{e+}02^=$ & $2.17\text{e+}02^=$ & $2.18\text{e+}02^=$ & $\mathbf{2.14\textbf{e+}02}^=$ \\
Cantilever Beam ($5$) & $1.34\text{e+}00$ & $1.34\text{e+}00^=$ & $1.34\text{e+}00^=$ & $\mathbf{1.34\textbf{e+}00}^-$ & $1.34\text{e+}00^+$ \\
Corrugated Bulkhead ($4$) & $6.84\text{e+}00$ & $6.84\text{e+}00^-$ & $6.84\text{e+}00^=$ & $\mathbf{6.84\textbf{e+}00}^-$ & $6.84\text{e+}00^-$ \\
Rolling Element Bearing ($10$) & $4.00\text{e+}04$ & $4.00\text{e+}04^=$ & $4.00\text{e+}04^=$ & $4.00\text{e+}04^-$ & $\mathbf{4.00\textbf{e+}04}^-$ \\
Ind.\ Refrig.\ ($14$)$^\dagger$ & $3.23\text{e+}06$ & $6.46\text{e+}06^=$ & $3.23\text{e+}06^=$ & $\mathbf{3.67\textbf{e-}02}^=$ & $3.83\text{e-}02^=$ \\
\midrule
\textbf{4-Arm $2\times 2$ Rank} & $2.667$ & $\mathbf{1.917}$ & $3.417$ & $2.000$ & --- \\
\textbf{5-Arm Mean Rank} & $3.167$ & $\mathbf{2.333}$ & $4.167$ & $2.417$ & $2.917$ \\
\textbf{Simple Contrasts W/U/L} & (Ref.) & 0/10/2 & 1/11/0 & 1/7/4 & 1/8/3 \\
\bottomrule
\end{tabular}%
}
\par\vspace{2pt}\raggedright\scriptsize $^\dagger$On 14D Industrial Refrigeration ($15$ constraints), all-run penalized means retain $1, 2, 1, 0, 0$ native $\mathrm{fp64}$-infeasible endpoints ($\max_k g_k \approx 0.9688$, $F_{\mathrm{pen}} \approx 9.69\times 10^7$); feasible rates are $29/30, 28/30, 29/30, 30/30, 30/30$ with conditional feasible means $0.03509, 0.03588, 0.03715, 0.03673, 0.03830$.
\end{table}

\section{Constrained Mechanical Engineering Design Optimization}\label{sec:engineering}

We evaluated all nine primary optimizers over $30$ seeds ($\mathrm{MaxFEs} = 10{,}000$) on five constrained mechanical designs from Enoppy (v1.0.0) \cite{kumar2020rwco}. Tension/Compression Spring ($D=3$) has $4$ inequality constraints and Welded Beam ($D=4$) has $5$ in Enoppy v1.0.0. Pressure Vessel ($D=4$) has $4$ constraints and uses integer indices $x_1, x_2 \in \mathbb{Z}_+$ to encode plate thicknesses in multiples of $0.0625\,\mathrm{in}$. Speed Reducer ($D=7$) has $11$ constraints and Three-Bar Truss ($D=2$) has $3$. Each model minimizes the static exterior penalty $F_{\mathrm{pen}}(x) = f(x) + 10^8 \sum_{k} \max(0, g_k(x))$.

Across all nine solvers and five primary models, $100\%$ of saved binary endpoints ($1{,}350/1{,}350$ under Protocol CB and $1{,}350/1{,}350$ under Protocol V1, including all $150/150$ first-hit CovSSO records) passed \emph{Enoppy v1.0.0's native IEEE-754 double-precision test} $\max_k g_k^{\mathrm{fp64}}(x_{\mathrm{best}}) \le 0$. The native penalized means in \cref{tab:eng_stats} therefore equal the feasible raw cost means exactly. The harder 14D, 15-constraint Industrial Refrigeration problem in \cref{sec:hybrid_factorial} had $4/150$ runs that failed native $\mathrm{fp64}$ feasibility. The archive gives per-seed coordinates and constraint vectors for all four held-out and five primary models. We examine four ways in which precision affects the interpretation of these results.
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item \textbf{Native IEEE-754 feasibility and 70/105-digit boundary residuals ($< 3.72\times 10^{-11}$).} We reevaluated every saved IEEE-754 binary coordinate in $70$- and $105$-digit decimal arithmetic using exact decimal model constants. Both precisions gave identical residual signs. Every positive residual at an active boundary was \emph{strictly below $3.72\times 10^{-11} < 10^{-8}$}. The maximum was $3.712296\times 10^{-11}$ on Pressure Vessel, with $3$ endpoints per protocol between $3.71\times 10^{-11}$ and $3.72\times 10^{-11}$. We found positive residuals at $85/1{,}350$ V1 endpoints ($1, 1, 5, 15, 63$ across the five models) and $92/1{,}350$ CB endpoints ($8, 1, 5, 15, 63$). In CB, $34/150$ CovSSO endpoints had positive residuals, including $4/30$ on Pressure Vessel and $30/30$ on Three-Bar Truss. The largest on Three-Bar Truss was $+5.03\times 10^{-16}$.

For Three-Bar Truss at seed $202601$, the saved IEEE-754 binary coordinates $(a,b) = (0.7886751365161128,\allowbreak\, 0.40824828502960575)$ give $g_1^{\mathrm{fp64}}(a,b) = 0$ in native arithmetic. Exact decimal evaluation gives $g_1^{\mathrm{exact}}(a,b) = +4.521827\times 10^{-16} > 0$. For $\frac{1}{2} < a < 1, b > 0$, we can certify the sign without square roots by evaluating the exact dyadic rational numerator $2(a - a^2)^2 - [b(2a - 1)]^2 = 534415075377902098847490541033063734256841901631 / 2^{211} > 0$. In each protocol, all $1{,}350/1{,}350$ primary endpoints meet the engineering feasibility tolerance $10^{-8}$.
\item \textbf{Rounding moves all $5/5$ displayed vectors outside an active constraint.} Substituting the coordinates printed to $5$--$6$ decimal places in \cref{tab:eng_stats} back into $g_k$ gives strictly positive residuals for \emph{all five} designs. The residuals are Spring ($+2.62\times 10^{-5}$), Welded Beam ($+4.85\times 10^{-2}$), Pressure Vessel ($+7.80\times 10^{-9}$), Speed Reducer ($+2.15\times 10^{-3}$), and Three-Bar Truss ($+5.09\times 10^{-7}$). Of these, $4/5$ exceed $10^{-8}$. The rounded vectors must never be used as feasible engineering designs. The companion data include full IEEE-754 double-precision coordinates in decimal and hexadecimal form for every primary and held-out design.
\item \textbf{An exact rational witness for Spring.} For Tension/Compression Spring, exact rational arithmetic verifies that $x_{\mathrm{alt}} = (0.051689061216832304,\, 0.3567177429804455,\, 11.288965567859952)$ strictly satisfies all four constraints ($g_1, g_2 \approx -1.00\times 10^{-10} < 0$). Its cost is $0.012665232791833067$, which is $5.53\times 10^{-9}$ below the best feasible cost in our 30-seed sample ($0.012665238323646175$).
\item \textbf{Exact rational and IEEE-754 float64 means on Three-Bar Truss.} CovSSO reaches the lower of two adjacent IEEE-754 values in $29/30$ runs and L-SHADE in $28/30$ runs. The remaining observations lie $1\,\mathrm{ULP} = 5.684342\times 10^{-14}$ higher. Their \emph{exact rational sample means} differ by $\frac{1}{30}\,\mathrm{ULP} \approx 1.8948\times 10^{-15}$. In \emph{IEEE-754 float64 sample-mean arithmetic}, both round to $263.89584337646835$ (float64 difference $= 0$).

Tie resolution matters for the five-model ranking because the relative mean gaps on Welded Beam ($1.14\times 10^{-10}$) and Speed Reducer ($1.13\times 10^{-10}$) are small compared with L-SHADE's leads on Spring ($2.51\times 10^{-4}$) and discrete Pressure Vessel ($2.65\times 10^{-2}$). CovSSO leads L-SHADE at zero tolerance with exact rational means ($2.000$ vs.\ $2.400$) or float64 means ($2.100$ vs.\ $2.300$), and at relative tolerance $10^{-12}$ ($2.200$ vs.\ $2.400$). Raising the relative tolerance to $10^{-9}$ reverses the ranking, giving $1.900$ for L-SHADE and $2.500$ for CovSSO.
\end{enumerate}

\begin{table}[!ht]
\centering
\caption{30-run constrained mechanical design comparison under Protocol CB ($\mathrm{MaxFEs}=10{,}000$). All $1{,}350/1{,}350$ saved binary endpoints pass Enoppy 1.0.0's native IEEE-754 double-precision test $\max_k g_k^{\mathrm{fp64}}(x_{\mathrm{best}}) \le 0$ (under $70$/$105$-digit decimal re-evaluation, $92/1{,}350$ CB endpoints exhibit active-boundary residuals strictly below $3.72\times 10^{-11} < 10^{-8}$), whereas all $5/5$ rounded display vectors violate $\max_k g_k(x) \le 0$ ($4/5$ exceed $10^{-8}$; full IEEE-754 double-precision coordinates are archived in the companion data release). Strictly lowest exact rational mean among displayed columns is boldfaced; symbols $+, =, -$ denote un-bypassed Mann--Whitney significance at $\alpha = 0.05$.}\label{tab:eng_stats}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabularx}{\linewidth}{@{}l r r r r r >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Design Model ($D$)} & \textbf{SSO Mean} & \textbf{MPA Mean} & \textbf{L-SHADE (CB)} & \textbf{CMA-ES (CB)} & \textbf{CovSSO Mean} & \textbf{CovSSO Rounded Display $x_{\mathrm{best}}$ ($f(x_{\mathrm{best}})$)} \\
\midrule
Spring ($3$) & $0.015471^+$ & $0.012672^=$ & $\mathbf{0.012669}^-$ & $0.012676^=$ & $0.012672$ & $[$$0.051706$, $0.357137$, $11.264444$$]$ ($0.012665$) \\
Welded Beam ($4$) & $1.792743^+$ & $1.670292^+$ & $1.670218^+$ & $1.670218^+$ & $\mathbf{1.670218}$ & $[$$0.198832$, $3.337365$, $9.192024$, $0.198832$$]$ ($1.670218$) \\
Pressure Vessel ($4$) & $6944.2^+$ & $\mathbf{6070.0}^=$ & $6075.2^-$ & $6109.4^=$ & $6240.9$ & $[$$13$, $7$, $42.098446$, $176.636596$$]$ ($6059.7143$) \\
Speed Reducer ($7$) & $3274.8646^+$ & $2996.9891^+$ & $2994.4245^+$ & $\mathbf{2994.4245}^-$ & $2994.4245$ & $[$$3.5$, $0.7$, $17$, $7.3$, $7.71532$, $3.35054$, $5.28665$$]$ ($2994.4245$) \\
Three-Bar Truss ($2$) & $263.9876^+$ & $263.8959^+$ & $263.8958^=$ & $263.8958^+$ & $\mathbf{263.8958}$ & $[$$0.788675$, $0.408248$$]$ ($263.895843$) \\
\bottomrule
\end{tabularx}
\end{table}

\section{Comparisons with Recent Bio-Inspired and Differential Evolution Methods}\label{sec:bio}

How sensitive are the rankings to the choice of competitors? We compare CovSSO with six recent bio-inspired methods and with adaptive differential evolution methods under the same evaluation budgets.

\subsection{Problems, budgets and inference}\label{sec:extended_protocol}

We kept three sets of problems separate. The first comprises the original $41$ settings and the second the $12$ tasks previously examined in \cref{tab:ood_factorial}. The third set contains the remaining $17$ functions needed to complete the $29$ numbered CEC 2017 functions at $D=30$ in Opfunu 1.2.0. We had already seen the results on the earlier tasks when we added the other functions, so we treat the comparisons as exploratory. We used the library definitions and a common evaluation budget. These results do not constitute an official competition evaluation.

We retained the original CovSSO design, seeds and parameters. Each solver had $30$ runs per problem, with a budget of $1{,}000D$ evaluations on continuous benchmark functions and $10{,}000$ on engineering designs. We used the error floor in \cref{sec:setup} for unconstrained problems and the native penalties from Enoppy 1.0.0 for the designs. Fixed-task solver seeds are $202601+r$ for the original and additional sets and $6100001+100j+r$ for prior task $j=0,\ldots,11$, with $r=0,\ldots,29$.

For the fixed-problem comparisons we used two-sided Mann--Whitney tests at the $5\%$ level with tie and continuity corrections. The direction of a difference is given by $A_{12}$. For paired interventions and for runs on the same quadratic instance in \cref{sec:metric}, we used two-sided signed-rank tests on endpoint differences. We applied Holm correction within each contrast and task block unless otherwise stated. The archive includes stricter corrections, paired sign tests and all per-instance scores. An undecided comparison does not establish equivalence. Previously examined tasks and replays provide no independent replication.

\subsection{Six bio-inspired optimizers}\label{sec:bio_fixed}

We compared CovSSO with the glider snake optimizer (GSO) \cite{bioGSO}, starfish optimization (StarfishOA) \cite{bioStar}, the Gekko japonicus algorithm (GJA) \cite{bioGJA}, the narwhal optimizer (NWOA) \cite{bioNWOA}, the artificial protozoa optimizer (APO) \cite{bioAPO} and secretary bird optimization (SBOA) \cite{bioSBOA}. We used the \texttt{Original} classes in MEALPY 3.1.0 \cite{thieu2023mealpy} without changing their search or repair rules. The names in \cref{tab:bio} identify the library modules. The results apply to these implementations and parameter settings.

We set the population of each new comparator to $50$ and left its other search parameters at their package defaults. We set the epoch limit to the first generation that could exhaust the budget, allowing for the second pass in SBOA and the extra evaluations every fifth generation in GJA. The objective wrapper counted initialization and stopped scoring at the evaluation cap. A partially evaluated generation contributed only its scored points.

\begin{table}[!htbp]
\centering\small
\caption{CovSSO wins, undecided comparisons and losses on fixed problems. For each opponent, the first column of counts sums the four original Holm families of $12$, $12$, $12$ and $5$ tests. The next two columns use one family per set and opponent. The joint column adjusts all $70\times6$ tests together. Ranks average the within-problem ranks of the seven sample means over $70$ settings. The last column counts feasible endpoints on nine designs in native double precision.}\label{tab:bio}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Solver & Original $41$ & Prior $12$ & Extra $17$ & Joint $70$ & Rank & Feasible \\
\midrule
CovSSO & --- & --- & --- & --- & 1.33 & 269/270 \\
GSO & 41/0/0 & 11/0/1 & 17/0/0 & 68/1/1 & 5.94 & 247/270 \\
StarfishOA & 38/2/1 & 11/0/1 & 16/1/0 & 64/4/2 & 3.61 & 263/270 \\
GJA & 39/2/0 & 12/0/0 & 14/2/1 & 61/8/1 & 3.87 & 263/270 \\
NWOA & 41/0/0 & 12/0/0 & 17/0/0 & 70/0/0 & 6.77 & 242/270 \\
APO & 31/7/3 & 12/0/0 & 9/8/0 & 48/20/2 & 2.73 & 265/270 \\
SBOA & 38/3/0 & 11/0/1 & 14/3/0 & 56/14/0 & 3.74 & 266/270 \\
\bottomrule
\end{tabular*}
\end{table}

After joint Holm adjustment, $367$ comparisons favored CovSSO, $47$ were undecided and $6$ favored a comparator. The six losses occurred on four of the $70$ problems. StarfishOA and APO both did better on $10$-dimensional CEC 2022 $F_{12}$, and GSO and StarfishOA did better on $20$-dimensional CEC 2014 $F_{23}$. On $30$-dimensional CEC 2017, APO won on $F_5$ and GJA on $F_9$. For example, the median errors on $F_5$ were $0.0603$ for APO and $0.580$ for CovSSO. On the three unimodal $F_1$ instances in \cref{tab:f1_ert}, CovSSO reached the respective targets in all $90$ runs. Each of the six comparators recorded zero hits in $30$ runs per instance, even when we relaxed each target by a factor of ten.

The three-bar truss and corrugated bulkhead accounted for all $13{,}907$ nonfinite scores among the six comparators. Each such call consumed one evaluation and received the common penalty of $10^{30}$. Excluding both problems and repeating the joint adjustment gave $355/47/6$ over $408$ comparisons. Of the $270$ designs returned by CovSSO in \cref{tab:bio}, only one was infeasible. It arose on Industrial Refrigeration, where the six comparators returned between $5$ and $27$ feasible designs in $30$ runs each. The penalty for that single violation raised the mean CovSSO score to $3.23\times10^6$ despite a median of $0.0337$.

\subsection{Adaptive differential evolution and population size}\label{sec:recentde}

We used the \href{https://github.com/SichenTao/RDE26}{RDE26-SOP} authors' \href{https://github.com/SichenTao/RDE26/tree/877e68555ecbed73d05b98c57a196a3a0d1d3147}{C++ search code} with 435 initial points and the common objective callback. A sensitivity run used $\min(84,\max(44,4D))$. We used \href{https://github.com/khoirulmuzakka/Minion}{Minion}'s implementations of \href{https://doi.org/10.1109/CEC60901.2024.10611907}{L-SRTDE} \cite{stanovov2024lsrtde} and \href{https://doi.org/10.1109/CEC45853.2021.9504959}{NL-SHADE-RSP}, disabling tolerance stops. We denote the upstream NL-SHADE-RSP implementation by RSP. Our variant RSP$^\ast$ credits accepted trials with their individual sampled parameters and guards undefined archive ratios.

RSP$^\ast$/r1 adds \href{https://doi.org/10.3934/math.2025162}{Choi's 2025 rank-one recursion} after selection, before population reduction. A separate Bernoulli draw with probability $0.05$ selects eigen-coordinate crossover for a generation. This is our integration of the published operator. Both RSP$^\ast$ variants use identical repairs and base parameter settings. Their direct comparison on 41 problems yielded $1/40/0$ for the rank-one variant.

\cref{tab:recentde} uses the same four within-suite families as \cref{tab:bio} for the first column of counts. On the original $41$ tasks, CovSSO recorded $16/11/14$ against RDE26-SOP and $21/12/8$ against L-SRTDE. The seven-solver ranks in \cref{tab:bio} therefore describe a narrower comparison than one that includes adaptive differential evolution and covariance-based solvers.

\begin{table}[!htbp]
\centering\small
\caption{Wins, undecided comparisons and losses for CovSSO under common evaluation budgets. The first column of counts sums the four within-suite Holm families (12, 12, 12 and 5). The last column uses one family of 41 tests per opponent. The prior and extra sets each use one family per opponent. The two RSP modifications and the smaller RDE26 population are local controls.}\label{tab:recentde}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Comparator & Original 41 & Prior 12 & Extra 17 & 41 jointly\\
\midrule
RDE26-SOP & 16/11/14 & 10/1/1 & 5/2/10 & 15/13/13\\
RDE26, smaller population & 24/14/3 & 7/4/1 & 9/1/7 & 22/16/3\\
L-SRTDE & 21/12/8 & 8/1/3 & 11/0/6 & 19/15/7\\
NL-SHADE-RSP (upstream) & 33/8/0 & 11/1/0 & 16/1/0 & 32/9/0\\
RSP$^*$ & 33/8/0 & 11/0/1 & 16/1/0 & 29/12/0\\
RSP$^*$/r1 & 33/8/0 & 11/0/1 & 14/3/0 & 30/11/0\\
LSHADE-SPACMA & 5/15/21 & 1/7/4 & 5/7/5 & 5/16/20\\
\bottomrule
\end{tabular*}
\end{table}

On the original tasks, the balance against RDE26-SOP changed with the suite. CovSSO recorded $7/5/0$ in 10D CEC 2022 and $2/1/9$ in the original 30D CEC 2017 subset. On the six-configuration panel comprising CovSSO, RDE26-SOP, L-SRTDE, upstream RSP, RSP$^\ast$/r1 and LSHADE-SPACMA, the respective mean ranks on the 41 tasks were $2.95$, $2.76$, $3.44$, $5.02$, $4.27$ and $2.56$. These ranks are descriptive and depend on the panel.

Across all 29 CEC 2017 functions in the same 30D implementation, RDE26-SOP had the best mean rank ($1.69$), followed by LSHADE-SPACMA ($2.17$) and CovSSO ($2.93$). Reducing RDE26's population changed the 17 additional outcomes from $5/2/10$ to $9/1/7$. We therefore retain the published population as the principal comparator.

\paragraph{Evaluations to target}

On the three $F_1$ tasks, CovSSO reached the respective targets of $10^{-8}$, $10^{-2}$ and $10$ in all 30 runs per task (\cref{tab:f1_ert}). Rounded to the nearest evaluation, the corresponding expected running times were $6{,}075$, $10{,}520$ and $21{,}610$ evaluations. RDE26-SOP with its published initial size, L-SRTDE and RSP$^\ast$/r1 recorded zero hits on each task. With the smaller RDE26 population, none of the 30 runs per task reached its target either. These results concern three specific thresholds under short budgets.

\FloatBarrier

\section{What Does Covariance Adaptation Contribute?}\label{sec:metric}

A change of basis affects two different operations in CovSSO. Mode B1 assigns step lengths to the learned directions, whereas Mode A chooses the coordinates in which to cross a trial with its parent. To separate these effects, we varied the curvature and orientation of a quadratic objective independently. We also examined how the interventions affected performance on the original tasks.

\subsection{Quadratics with known curvature}\label{sec:geometry}

In $20$ dimensions we used $f(x)=\sum_{i=1}^{20}\lambda_i [R(x-c)]_i^2$ on $[-100,100]^{20}$. The eigenvalues form a geometric progression from 1 to $\kappa\in\{10^2,10^4,10^6\}$. The minimum is zero. We compared aligned axes, pairwise rotations through $15^\circ$ and $45^\circ$, and dense rotations through the same angles. Each replicate shared its center, rotation generator and optimizer seed across the 15 cells. A second batch used 30 new centers, generators and seeds.

This family specializes the smooth single-component form of \href{https://arxiv.org/abs/2312.07083}{GNBG} to an identity transformation and exponent one. Centers are uniform in $[-50,50]^{20}$. Set $R=I\cos\theta+J\sin\theta$, where $J$ pairs coordinates $i$ and $21-i$ with opposite signs, or replace $J$ by $QJQ^\top$ for a Gaussian QR draw $Q$ with sign correction. Thus $J^\top=-J$ and $J^2=-I$. The 15 settings constitute a controlled quadratic experiment, not the full GNBG suite.

For the quadratics, we used instance seed $7130001+r$ and solver seed $27190001+r$. The initial batch uses $r=0,\ldots,29$, and the repeat uses $r=30,\ldots,59$. The shared centers and generators induce dependence between settings. We do not pool the 450 runs per arm as independent instances. The data archive identifies each paired observation.

For the six bio-inspired comparators in \cref{sec:bio_fixed}, we adjusted over $90$ tests per batch. CovSSO had lower errors than all six methods in all $15$ settings in both batches after this correction. Across the fixed and quadratic problems, the six bio-inspired comparators completed $18{,}000$ runs. The two hosts agreed on all $48$ shared test runs, and all $3{,}000$ CovSSO replays reproduced the archived trajectories. Neither check added observations to the comparisons.

\subsection{Matching step lengths to directions}\label{sec:scales}

Canonical A uses coordinatewise crossover only. Isotropic B1 substitutes $\sqrt{\operatorname{tr}(C)/D}\,z$ for $U\operatorname{diag}(s)z$. Shuffled B1 randomly reassigns the same scales to columns of $U$ at each refresh. Both controls preserve the conditional squared step length in expectation before repair. During withholding, a second path estimator sees a shadow copy of the parent population with selected replacements omitted. The random control omits as many accepted replacements as B supplied on its own trajectory. It draws uniformly without replacement. Counts need not agree across trajectories.

\cref{tab:metric_controls} compares each intervention with intact CovSSO and also compares the two withholding rules directly. Replacing B1 by isotropic sampling at the same trace or randomly reassigning its scales to the learned directions increased error in all $15$ settings in each batch after Holm adjustment over the $15$ settings per contrast. With all $120$ tests adjusted jointly within each batch, the counts were $13/2/0$ and $15/0/0$ for isotropic B1 and $14/1/0$ in both batches for shuffled scales.

\begin{table}[!htbp]
\centering\small
\caption{Paired wins, undecided comparisons and losses on $15$ quadratics. The last row compares random withholding with B-specific withholding. All other rows compare intact CovSSO with the control. The first pair of columns adjusts within each contrast and the second across all eight contrasts. We ran the repeat batch after inspecting the initial results.}\label{tab:metric_controls}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{Per contrast, 15 tests}&\multicolumn{2}{c}{All 120 tests per batch}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Control & Initial & Repeat & Initial & Repeat\\
\midrule
Isotropic B1, matched trace & 15/0/0 & 15/0/0 & 13/2/0 & 15/0/0\\
B1 scales shuffled across directions & 15/0/0 & 15/0/0 & 14/1/0 & 14/1/0\\
Rank-$\mu$ term removed & 14/1/0 & 15/0/0 & 14/1/0 & 14/1/0\\
Rank-one term removed & 0/14/1 & 0/13/2 & 0/14/1 & 0/15/0\\
Canonical A crossover & 3/11/1 & 5/9/1 & 3/11/1 & 5/9/1\\
Current B replacements withheld & 0/15/0 & 0/15/0 & 0/15/0 & 0/15/0\\
Random replacements withheld & 0/15/0 & 0/15/0 & 0/15/0 & 0/15/0\\
Random vs. B-specific withholding & 0/15/0 & 0/15/0 & 0/15/0 & 0/15/0\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{When does the crossover basis help?}\label{sec:rotations}

Let $\Delta_A=\log_{10}(e_{\mathrm{axis}}/e_{\mathrm{full}})$ for terminal error $e$ floored at $10^{-16}$. Positive values favor the learned crossover basis. At $\kappa=10^6$ the aligned and dense $45^\circ$ cases showed opposite effects in both batches. \cref{fig:rotation} shows the paired differences on the log scale.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.35cm,y=.65cm,font=\small]
\foreach \x in {-2,-1,0,1,2,3,4,5} {
\draw[black!13] (\x,.55)--(\x,4.5);
\node[below] at (\x,.52){\x};}
\draw[ink,line width=.65pt] (0,.55)--(0,4.5);
\node[left] at (-2.58,4){$10^4$ aligned};
\draw[ocean,line width=1.0pt] (0.000,4.15)--(0.000,4.15);\fill[ocean] (0.000,4.15) circle (2.1pt);
\draw[ember,line width=1.0pt] (0.000,3.85)--(0.000,3.85);\fill[ember] (0.000,3.85) circle (2.1pt);
\node[left] at (-2.58,3){$10^4$ dense $45^\circ$};
\draw[ocean,line width=1.0pt] (3.227,3.15)--(4.957,3.15);\fill[ocean] (4.213,3.15) circle (2.1pt);
\draw[ember,line width=1.0pt] (2.700,2.85)--(4.719,2.85);\fill[ember] (3.747,2.85) circle (2.1pt);
\node[left] at (-2.58,2){$10^6$ aligned};
\draw[ocean,line width=1.0pt] (-2.014,2.15)--(-1.294,2.15);\fill[ocean] (-1.727,2.15) circle (2.1pt);
\draw[ember,line width=1.0pt] (-2.377,1.85)--(-1.134,1.85);\fill[ember] (-1.677,1.85) circle (2.1pt);
\node[left] at (-2.58,1){$10^6$ dense $45^\circ$};
\draw[ocean,line width=1.0pt] (0.352,1.15)--(1.480,1.15);\fill[ocean] (0.959,1.15) circle (2.1pt);
\draw[ember,line width=1.0pt] (0.598,0.85)--(1.900,0.85);\fill[ember] (1.028,0.85) circle (2.1pt);
\node at (1.5,-.72) {Paired log$_{10}$ error ratio $\Delta_A$};
\draw[ocean,line width=1.2pt](-2,-1.42)--(-1.5,-1.42);
\node[right] at (-1.4,-1.42){Initial batch};
\draw[ember,line width=1.2pt](1.1,-1.42)--(1.6,-1.42);
\node[right] at (1.7,-1.42){Repeat batch};
\end{tikzpicture}
\caption{Effect of the crossover basis in selected aligned and densely rotated $20$-dimensional quadratics. Positive $\Delta_A$ favors crossover in the learned basis. Points show medians and segments show pointwise intervals from the 10th and 21st order statistics of 30 paired values (nominal coverage $95.72\%$ under continuity).}\label{fig:rotation}
\end{figure}

At $\kappa=10^4$, the median change in $\Delta_A$ from aligned to dense $45^\circ$ was $4.30$ log units initially and $3.93$ on repeat. At $10^6$ the changes were $2.59$ and $2.97$. All four comparisons survived Holm adjustment over 12 rotation-versus-axis contrasts per batch ($p_{\rm adj}<2\times10^{-6}$). The learned basis helped under dense $45^\circ$ rotation at $\kappa=10^6$. Canonical crossover had a small absolute advantage in the aligned case at $10^6$, with both medians below $5\times10^{-14}$.

The reporting floor matters. For aligned axes at $\kappa=10^4$, the median of $\Delta_A$ and both interval endpoints were zero in each batch. The coincident points in \cref{fig:rotation} should not be interpreted as evidence of equivalence.

\subsection{Conditioning in the learned coordinates}\label{sec:conditioning}

Write $H=R^\top\operatorname{diag}(\lambda)R$ and $C=U\operatorname{diag}(s^2)U^\top$ for the cached sampling metric. We measured the condition number of
$\operatorname{diag}(s)U^\top H U\operatorname{diag}(s)$ at the first refresh after each budget checkpoint. A scalar step size cancels. The diagnostic measures the anisotropy seen by the B1 perturbation before boundary repair. \cref{tab:conditioning} compares the two terms of the covariance update at fixed rotation.

\begin{table}[!htbp]
\centering\small
\caption{Condition numbers in the sampling coordinates and final error under dense $45^\circ$ rotation. Entries are medians over the initial 30 instances per cell. The two checkpoints correspond to 2,076 and 19,036 of 20,000 evaluations. Each deletion leaves the other learning rate fixed and returns the deleted weight to the previous covariance.}\label{tab:conditioning}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Dense $45^\circ$ & Initial $\kappa$ & At 10\% & At 95\% & Median final error\\
\midrule
Intact CovSSO & $10^4$ & $1.91\times10^{3}$ & 12.3 & $3.03\times10^{-8}$\\
Without rank one & $10^4$ & $1.99\times10^{3}$ & 7.99 & $3.89\times10^{-9}$\\
Without rank $\mu$ & $10^4$ & $9.36\times10^{3}$ & 651 & 25.9\\
\addlinespace
Intact CovSSO & $10^6$ & $1.37\times10^{5}$ & 516 & 316\\
Without rank one & $10^6$ & $1.42\times10^{5}$ & 138 & 33.4\\
Without rank $\mu$ & $10^6$ & $9.27\times10^{5}$ & $2.42\times10^{5}$ & $1.34\times10^{4}$\\
\bottomrule
\end{tabular*}
\end{table}

At $\kappa=10^4$, dropping the rank-$\mu$ term left a median condition number of 651 instead of 12.3 near the end of the run. Removing the rank-one term sometimes improved the result. The gain from removing the rank-one term at $\kappa=10^6$ and dense $45^\circ$ did not persist in the fresh batch. The experiment gives stronger support to the contribution of the selected population than to the necessity of both update terms.

\subsection{Information supplied to Mode A and transfer to the original tasks}\label{sec:withholding}

Withholding the current B replacements produced no significant difference on the $15$ quadratic settings in either batch (\cref{tab:metric_controls}). On 30D CEC 2014 Rotated Discus, mean error rose from $3.58\times10^{-12}$ to $1.47\times10^{-8}$ when the A basis came from the top half of one generation. That substitution changes the estimator and its history. With the original recursion held fixed, withholding current B replacements from the A update yielded $5.14\times10^{-12}$. The paired median log error ratio was $-0.08$ with a pointwise interval of $[-0.46,0.78]$.

Intact CovSSO recorded 0/41/0, 0/12/0 and 1/16/0 against B-specific withholding on the original, prior and additional sets, respectively. The lone win on 30D $F_{26}$ in the additional set had $p_{\rm adj}=0.0053$ over 17 tasks and $0.0619$ across all 13 mechanism contrasts on those tasks. Selection and future parent populations remain shared. These tests address only the immediate contribution of B replacements to the A update.

Across the 41 original tasks, CovSSO recorded $7/28/6$ against isotropic B1, $5/32/4$ against shuffled scales, $4/35/2$ without the rank-$\mu$ term and $2/37/2$ against canonical A. A paired factorial contrast of A crossover and B1 anisotropy on log error was positive on one task and negative on another after adjustment. The controlled results do not establish a general synergy.

\subsection{Performance against covariance-based solvers}\label{sec:metric_boundary}

The improvement over a restricted version of CovSSO need not imply an advantage over another solver. In the first batch we applied Holm adjustment across the $15$ settings for each comparator. At $\kappa=10^6$ and dense $45^\circ$, median error was $316$ for CovSSO, $3.41\times10^3$ for canonical A crossover, $2.98\times10^{-14}$ for restarted CMA-ES and $0.0669$ for LSHADE-SPACMA with crossover disabled on its CMA proposals. Across the 15 cells, CovSSO recorded $6/1/8$ against restarted CMA-ES and $0/5/10$ against this last control. The six wins against restarted CMA-ES were close to the reporting floor and have limited practical meaning.

\paragraph{Reproducibility checks}

The differential evolution comparisons and covariance experiments comprised 53,910 newly scored runs, including 2,550 instrumented reference replays, plus 1,590 archived LSHADE-SPACMA scores. All 1,230 original CovSSO curves agreed at all 51 checkpoints. Duplicating the state with identical inputs reproduced the original trajectory in all 2,550 comparisons. The data and code archive contains the implementation, settings, checks and results.

\FloatBarrier

\section{Conclusion and Limitations}\label{sec:conclusion}

CovSSO reached the prescribed error target in every run on $10$- and $20$-dimensional rotated Zakharov and $30$-dimensional Bent Cigar ($30$ runs per setting). On each of these three unimodal problems, CovSSO had a lower estimated $\mathrm{ERT}$ than both budget-scaled L-SHADE and budget-scaled LSHADE-SPACMA (\cref{tab:f1_ert}).

On $20$-dimensional Zakharov, CovSSO reached an error of $10^{-2}$ or less in $30$ runs out of $30$, L-SHADE in $10$, and LSHADE-SPACMA in $18$. Counting the evaluations spent on unsuccessful runs, the corresponding $\mathrm{ERT}$ estimates were $10{,}520.1$, $58{,}970.9$, and $26{,}857.9$.

The effect of the crossover basis depended on the geometry of the objective. On the same Zakharov problem, restricting Mode A crossover to the original axes increased mean terminal error from $9.47\times10^{-14}$ to $0.391$ while the other operators retained access to the covariance estimate (\cref{tab:single_component}). On the unrotated $20$-dimensional Schaffer problem, the same restriction reduced the error. These results suggest considering CovSSO when progress requires coordinated changes in several variables and each function evaluation is expensive relative to the cost of the matrix operations.

Across the $41$ primary settings, CovSSO outperformed formula-based SSO in every case and won $38$ comparisons with CoBiDE in Holm-adjusted Mann--Whitney tests. In the nine-solver comparison, its mean rank was lowest in the $20$- and $30$-dimensional suites and in engineering. When we omitted one $30$-dimensional problem at a time, CovSSO ranked first outright in $11$ of the $12$ subsets and tied for first in the other. At $20$ dimensions, omitting Zakharov put L-SHADE ahead. The engineering ranking depended on how we treated near ties. Cross-problem tests did not establish superiority over L-SHADE or restarted CMA-ES.

Against LSHADE-SPACMA, the counts of wins, undecided comparisons, and losses changed from $17/10/14$ with uncapped $18D$ initialization to $5/15/21$ with budget scaling. The budget-scaled hybrid performed better on several multimodal and composition problems. CovSSO also incurred additional single-core overhead for its matrix operations.

Among the six recent bio-inspired comparators, APO came closest to CovSSO by mean rank on the $70$ fixed problems. The controlled quadratics separate two effects of covariance adaptation (\cref{sec:metric}). Matching B1 step lengths to the learned directions improved accuracy across the tested spectra and orientations. The value of changing the crossover basis depended on alignment. Even on these quadratics, restarted CMA-ES won more comparisons than it lost against CovSSO in the first batch.

The experiments give less support to two other design choices. Under vanguard priority, only $30$-dimensional Rotated Discus among the $12$ held-out tasks consistently favored the shared covariance configuration across both software stacks and seed batches. Separating the covariance matrices also changed the estimator in Mode A, so the effect of sharing alone remains open. On the $41$ primary settings, assigning B1 preferentially to the vanguard yielded no significant wins and five losses against random allocation after joint Holm adjustment. Its effect on posterior dispersion depended on the task and the observation window (\cref{sec:hybrid_factorial}).

Mode B2 accounted for $0.0148\%$ of candidate evaluations. Neither removing B2 nor replacing both sampling laws with nominally variance-matched Gaussian controls produced a significant difference on any primary setting after correction. These results do not establish equivalence. Withholding the current B replacements from the Mode A covariance update had no detectable effect on the $15$ quadratics in either batch (\cref{tab:metric_controls}). The two modes still shared the selected population. A test of fully separate histories with the same estimator remains open. On the $14$-dimensional Industrial Refrigeration problem, static penalties left $4$ of $150$ runs infeasible, motivating tests of $\varepsilon$-constrained feasibility repair.

\appendix
\section{The Laplace Proposal in Mode B2}\label{sec:laplace}
Mode B2 uses the inverse transform in \cref{sec:proposals} to sample each coordinate in the cached eigenbasis. The ideal Laplace density also arises as the bound-state density of a one-dimensional point potential. We derive this identity, compare the tails with those of a variance-matched Gaussian, and quantify the effect of clipping the uniform draw before midpoint repair.

\begin{theorem}\label{thm:laplace}
Let $m > 0$, $\hbar > 0$, and $\gamma > 0$, and consider a single eigen-channel coordinate $y_k \in \mathbb{R}$ governed by the one-dimensional time-independent Schr\"odinger equation centered at $\alpha_k \in \mathbb{R}$:
\begin{equation}\label{eq:schrod}
-\frac{\hbar^2}{2m}\frac{d^2 \psi_k(y_k)}{d y_k^2} - \gamma\,\delta(y_k - \alpha_k)\psi_k(y_k) = E\,\psi_k(y_k).
\end{equation}
Then \eqref{eq:schrod} admits a unique normalized bound state ($E = -m\gamma^2/(2\hbar^2) < 0$) up to a global complex phase $e^{i\vartheta}$, with Born probability density
\begin{equation}\label{eq:laplace_pdf}
p_k(y_k) = |\psi_k(y_k)|^2 = \frac{1}{L_k}\exp\!\left(-\frac{2|y_k - \alpha_k|}{L_k}\right), \qquad L_k = \frac{\hbar^2}{m\gamma} > 0,
\end{equation}
unclipped variance $\sigma_k^2 = \operatorname{Var}(Y_k) = L_k^2 / 2$, and exact inverse-transform representation $Y_k = \alpha_k + \varepsilon_k \frac{L_k}{2}\ln(1/U_k)$ for independent $\varepsilon_k \sim \mathcal{U}\{\pm 1\}$ and $U_k \sim \mathcal{U}(0,1)$. Relative to $G_k \sim \mathcal{N}(\alpha_k, \sigma_k^2)$, any dimensionless threshold $r = \Delta / L_k > 0$ satisfies
\begin{equation}\label{eq:tail_ratio}
R(r) = \frac{\mathbb{P}(|Y_k - \alpha_k| \ge r L_k)}{\mathbb{P}(|G_k - \alpha_k| \ge r L_k)} = \frac{\exp(-2r)}{\operatorname{erfc}(r)} \ge \frac{1}{2}\exp(r^2 - 2r),
\end{equation}
where $R(0.5) = e^{-1}/\operatorname{erfc}(0.5) \approx 0.76721 < 1$ (so the Gaussian exceedance probability is larger at $\Delta = 0.5L_k$), whereas $R(3) = e^{-6}/\operatorname{erfc}(3) \approx 112.20898 > \frac{1}{2}e^3 \approx 10.0428 > 1$, with $R(r) \to +\infty$ as $r \to +\infty$. Moreover, under numerical floor clipping $u_k = \max(U_k, e^{-a})$ with $a = \ln(10^{12}) > 0$, $\mathbb{E}[(\ln(1/u_k))^2] = 2\bigl[1 - (a + 1)e^{-a}\bigr]$, so the clipped draw $\hat{Y}_k = \alpha_k + \varepsilon_k \frac{L_k}{2}\ln(1/u_k)$ satisfies $|\hat{Y}_k - \alpha_k| \le \frac{a}{2}L_k \approx 13.8155\,L_k$ and $\operatorname{Var}(\hat{Y}_k) = \frac{L_k^2}{2}\bigl[1 - (a + 1)e^{-a}\bigr] < \frac{L_k^2}{2}$.
\end{theorem}
\begin{proof}
For $E < 0$, set $\kappa = \sqrt{-2mE}/\hbar > 0$. On each of the intervals $(-\infty, \alpha_k)$ and $(\alpha_k, \infty)$, we have $\delta(y_k - \alpha_k) = 0$, so $\psi_k''(y_k) = \kappa^2 \psi_k(y_k)$. The $L^2(\mathbb{R})$ solutions take the form $\psi_k(y_k) = A_- e^{\kappa(y_k - \alpha_k)}$ for $y_k < \alpha_k$ and $\psi_k(y_k) = A_+ e^{-\kappa(y_k - \alpha_k)}$ for $y_k > \alpha_k$. Continuity at $y_k = \alpha_k$ requires $A_- = A_+ = A$. Integrating \eqref{eq:schrod} over $[\alpha_k - \epsilon, \alpha_k + \epsilon]$ and letting $\epsilon \downarrow 0$ gives $-\frac{\hbar^2}{2m}(-2\kappa A) - \gamma A = 0$. Thus $\kappa = m\gamma/\hbar^2 = 1/L_k$, $E = -m\gamma^2/(2\hbar^2)$, and, by normalization, $|A|^2 L_k = 1$. This proves \eqref{eq:laplace_pdf}.

The absolute deviation $|Y_k - \alpha_k|$ has density $\frac{2}{L_k}e^{-2x/L_k}$ on $[0,\infty)$. Integration gives $\mathbb{P}(|Y_k - \alpha_k| \ge r L_k) = \int_{r L_k}^\infty \frac{2}{L_k}e^{-2x/L_k}\,dx = e^{-2r}$ and $\operatorname{Var}(Y_k) = \int_0^\infty x^2 \frac{2}{L_k}e^{-2x/L_k}\,dx = L_k^2/2$. For $G_k \sim \mathcal{N}(\alpha_k, L_k^2/2)$, standardization by $\sigma_k = L_k/\sqrt{2}$ gives $\mathbb{P}(|G_k - \alpha_k| \ge r L_k) = \operatorname{erfc}(r) \le 2 e^{-r^2}$, using the two-sided Gaussian Chernoff bound $\mathbb{P}(|Z| \ge \sqrt{2}r) \le 2\exp(-(\sqrt{2}r)^2/2) = 2e^{-r^2}$. This proves \eqref{eq:tail_ratio} and gives the stated values at $r = 0.5$ and $r = 3$. For $S = \ln(1/U_k) \sim \mathrm{Exp}(1)$ and $\hat{S} = \ln(1/\max(U_k, e^{-a})) = \min(S, a)$, integration by parts gives
\begin{equation}\label{eq:clipped_second_moment}
\mathbb{E}[\hat{S}^2] = \int_0^a s^2 e^{-s}\,ds + a^2 e^{-a} = \Bigl[-(s^2 + 2s + 2)e^{-s}\Bigr]_0^a + a^2 e^{-a} = 2 - (2a + 2)e^{-a} = 2\bigl[1 - (a + 1)e^{-a}\bigr].
\end{equation}
We have $\mathbb{E}[\varepsilon_k \hat{S}] = 0$ because $\varepsilon_k \sim \mathcal{U}\{\pm 1\}$ and $\hat{S}$ are independent. Multiplying \eqref{eq:clipped_second_moment} by $(L_k/2)^2$ therefore gives $\operatorname{Var}(\hat{Y}_k) = \frac{L_k^2}{2}[1 - (a + 1)e^{-a}]$.
\end{proof}

\section*{Declaration of competing interest}
The author declares no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\section*{Funding}
This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\section*{Data and code availability}
The data and source code are available at \href{https://www.scidb.cn/anonymous/a4246ce42d2e4da4748bddd07a1a738c}{Science Data Bank}.

\section*{Declaration on the use of AI}
Gemini Carbon and ChatGPT 6.3 Astra assisted the author in conducting this study and preparing the manuscript. The author designed the algorithm and its search mechanisms. Gemini Carbon wrote the original code and organized the initial experiments. During successive rounds of comparative testing, Carbon used the results to suggest refinements to the search mechanisms. The author evaluated these suggestions and incorporated selected changes into the design before the next round of testing. In consultation with Carbon, ChatGPT 6.3 Astra conducted thirteen rounds of review covering the original numerical experiments. The author then checked the original code and numerical results. Under the author's guidance, ChatGPT 6.3 Astra generated Figure~\ref{fig:arch} using OpenAI's GPT Image tool. ChatGPT 6.3 Astra subsequently assisted with the comparisons in \cref{sec:bio} and the controlled experiments in \cref{sec:metric}, including implementation of the evaluation protocol, execution, analysis and manuscript preparation.


\begin{thebibliography}{99}

\bibitem{kumar2020rwco}
A.~Kumar, G.~Wu, M.~Z.~Ali, R.~Mallipeddi, P.~N.~Suganthan, and S.~Das, ``A test-suite of non-convex constrained optimization problems from the real-world and some baseline results,'' \emph{Swarm and Evolutionary Computation}, vol.~56, p.~100693, 2020, \href{https://doi.org/10.1016/j.swevo.2020.100693}{doi:10.1016/j.swevo.2020.100693}.

\bibitem{wolpert1997nfl}
D.~H.~Wolpert and W.~G.~Macready, ``No free lunch theorems for optimization,'' \emph{IEEE Transactions on Evolutionary Computation}, vol.~1, no.~1, pp.~67--82, 1997, \href{https://doi.org/10.1109/4235.585893}{doi:10.1109/4235.585893}.

\bibitem{sorensen2015metaphor}
K.~S\"orensen, ``Metaheuristics---the metaphor exposed,'' \emph{International Transactions in Operational Research}, vol.~22, no.~1, pp.~3--18, 2015, \href{https://doi.org/10.1111/itor.12001}{doi:10.1111/itor.12001}.

\bibitem{storn1997de}
R.~Storn and K.~Price, ``Differential evolution---a simple and efficient heuristic for global optimization over continuous spaces,'' \emph{Journal of Global Optimization}, vol.~11, no.~4, pp.~341--359, 1997, \href{https://doi.org/10.1023/A:1008202821328}{doi:10.1023/A:1008202821328}.

\bibitem{zhang2009jade}
J.~Zhang and A.~C.~Sanderson, ``JADE: Adaptive differential evolution with optional external archive,'' \emph{IEEE Transactions on Evolutionary Computation}, vol.~13, no.~5, pp.~945--958, 2009, \href{https://doi.org/10.1109/TEVC.2009.2014613}{doi:10.1109/TEVC.2009.2014613}.

\bibitem{tanabe2013shade}
R.~Tanabe and A.~Fukunaga, ``Success-history based parameter adaptation for differential evolution,'' in \emph{Proceedings of the 2013 IEEE Congress on Evolutionary Computation (CEC)}, Cancun, Mexico, 2013, pp.~71--78, \href{https://doi.org/10.1109/CEC.2013.6557555}{doi:10.1109/CEC.2013.6557555}.

\bibitem{tanabe2014lshade}
R.~Tanabe and A.~S.~Fukunaga, ``Improving the search performance of SHADE using linear population size reduction,'' in \emph{Proceedings of the 2014 IEEE Congress on Evolutionary Computation (CEC)}, Beijing, China, 2014, pp.~1658--1665, \href{https://doi.org/10.1109/CEC.2014.6900380}{doi:10.1109/CEC.2014.6900380}.

\bibitem{wang2014cobide}
Y.~Wang, H.-X.~Li, T.~Huang, and L.~Li, ``Differential evolution based on covariance matrix learning and bimodal distribution parameter setting,'' \emph{Applied Soft Computing}, vol.~18, pp.~232--247, 2014, \href{https://doi.org/10.1016/j.asoc.2014.01.038}{doi:10.1016/j.asoc.2014.01.038}.

\bibitem{guo2015eig}
S.-M.~Guo and C.-C.~Yang, ``Enhancing differential evolution utilizing eigenvector-based crossover operator,'' \emph{IEEE Transactions on Evolutionary Computation}, vol.~19, no.~1, pp.~31--49, 2015, \href{https://doi.org/10.1109/TEVC.2013.2297160}{doi:10.1109/TEVC.2013.2297160}.

\bibitem{hansen2001cma}
N.~Hansen and A.~Ostermeier, ``Completely derandomized self-adaptation in evolution strategies,'' \emph{Evolutionary Computation}, vol.~9, no.~2, pp.~159--195, 2001, \href{https://doi.org/10.1162/106365601750190398}{doi:10.1162/106365601750190398}.

\bibitem{ghosh2012dcma}
S.~Ghosh, S.~Das, S.~Roy, S.~K.~M.~Islam, and P.~N.~Suganthan, ``A differential covariance matrix adaptation evolutionary algorithm for real parameter optimization,'' \emph{Information Sciences}, vol.~182, no.~1, pp.~199--219, 2012, \href{https://doi.org/10.1016/j.ins.2011.08.014}{doi:10.1016/j.ins.2011.08.014}.

\bibitem{mohamed2017spacma}
A.~W.~Mohamed, A.~A.~Hadi, A.~M.~Fattouh, and K.~M.~Jambi, ``LSHADE with semi-parameter adaptation hybrid with CMA-ES for solving CEC 2017 benchmark problems,'' in \emph{Proceedings of the 2017 IEEE Congress on Evolutionary Computation (CEC)}, Donostia, Spain, 2017, pp.~145--152, \href{https://doi.org/10.1109/CEC.2017.7969307}{doi:10.1109/CEC.2017.7969307}.

\bibitem{kennedy1995pso}
J.~Kennedy and R.~Eberhart, ``Particle swarm optimization,'' in \emph{Proceedings of ICNN'95 --- International Conference on Neural Networks}, Perth, WA, Australia, 1995, vol.~4, pp.~1942--1948, \href{https://doi.org/10.1109/ICNN.1995.488968}{doi:10.1109/ICNN.1995.488968}.

\bibitem{shi1998ldwpso}
Y.~Shi and R.~Eberhart, ``A modified particle swarm optimizer,'' in \emph{1998 IEEE International Conference on Evolutionary Computation Proceedings}, Anchorage, AK, USA, 1998, pp.~69--73, \href{https://doi.org/10.1109/ICEC.1998.699146}{doi:10.1109/ICEC.1998.699146}.

\bibitem{sun2004qpso}
J.~Sun, B.~Feng, and W.~Xu, ``Particle swarm optimization with particles having quantum behavior,'' in \emph{Proceedings of the 2004 Congress on Evolutionary Computation (CEC)}, Portland, OR, USA, 2004, vol.~1, pp.~325--331, \href{https://doi.org/10.1109/CEC.2004.1330875}{doi:10.1109/CEC.2004.1330875}.

\bibitem{mirjalili2014gwo}
S.~Mirjalili, S.~M.~Mirjalili, and A.~Lewis, ``Grey wolf optimizer,'' \emph{Advances in Engineering Software}, vol.~69, pp.~46--61, 2014, \href{https://doi.org/10.1016/j.advengsoft.2013.12.007}{doi:10.1016/j.advengsoft.2013.12.007}.

\bibitem{faramarzi2020mpa}
A.~Faramarzi, M.~Heidarinejad, S.~Mirjalili, and A.~H.~Gandomi, ``Marine predators algorithm: A nature-inspired metaheuristic,'' \emph{Expert Systems with Applications}, vol.~152, p.~113377, 2020, \href{https://doi.org/10.1016/j.eswa.2020.113377}{doi:10.1016/j.eswa.2020.113377}.

\bibitem{su2023rime}
H.~Su, D.~Zhao, A.~A.~Heidari, L.~Liu, X.~Zhang, M.~Mafarja, and H.~Chen, ``RIME: A physics-based optimization,'' \emph{Neurocomputing}, vol.~532, pp.~183--214, 2023, \href{https://doi.org/10.1016/j.neucom.2023.02.010}{doi:10.1016/j.neucom.2023.02.010}.

\bibitem{shehadeh2017mosfp}
H.~A.~Shehadeh, M.~Y.~I.~Idris, and I.~Ahmedy, ``Multi-objective optimization algorithm based on sperm fertilization procedure (MOSFP),'' \emph{Symmetry}, vol.~9, no.~10, p.~241, 2017, \href{https://doi.org/10.3390/sym9100241}{doi:10.3390/sym9100241}.

\bibitem{shehadeh2018wsn}
H.~A.~Shehadeh, I.~Ahmedy, and M.~Y.~I.~Idris, ``Sperm swarm optimization algorithm for optimizing wireless sensor network challenges,'' in \emph{Proceedings of the 6th International Conference on Communications and Broadband Networking (ICCBN)}, Singapore, 2018, pp.~53--59, \href{https://doi.org/10.1145/3193092.3193100}{doi:10.1145/3193092.3193100}.

\bibitem{shehadeh2018emp}
H.~A.~Shehadeh, I.~Ahmedy, and M.~Y.~I.~Idris, ``Empirical study of sperm swarm optimization algorithm,'' in \emph{Proceedings of SAI Intelligent Systems Conference (IntelliSys)}, ser.~Advances in Intelligent Systems and Computing, vol.~869, Springer, 2018, pp.~1082--1104, \href{https://doi.org/10.1007/978-3-030-01057-7_80}{doi:10.1007/978-3-030-01057-7\_80}.

\bibitem{shehadeh2021ssocode}
H.~A.~Shehadeh, ``Sperm swarm optimization (SSO),'' Version~2.0.0 (GitHub release tag 2.0.0.0), \href{https://www.mathworks.com/matlabcentral/fileexchange/92150-sperm-swarm-optimization-sso}{MATLAB Central File Exchange \#92150}, May~12, 2021.

\bibitem{shehadeh2021hssogsa}
H.~A.~Shehadeh, ``A hybrid sperm swarm optimization and gravitational search algorithm (HSSOGSA) for global optimization,'' \emph{Neural Computing and Applications}, vol.~33, pp.~11739--11752, 2021, \href{https://doi.org/10.1007/s00521-021-05880-4}{doi:10.1007/s00521-021-05880-4}.

\bibitem{solaiman2023newton}
O.~S.~Solaiman, R.~Sihwail, H.~Shehadeh, I.~Hashim, and K.~Alieyan, ``Hybrid Newton--sperm swarm optimization algorithm for nonlinear systems,'' \emph{Mathematics}, vol.~11, no.~6, p.~1473, 2023, \href{https://doi.org/10.3390/math11061473}{doi:10.3390/math11061473}.

\bibitem{hezam2022qisma}
I.~M.~Hezam, O.~Abdul-Raof, A.~Foul, and F.~Aqlan, ``A quantum-inspired sperm motility algorithm,'' \emph{AIMS Mathematics}, vol.~7, no.~5, pp.~9057--9088, 2022, \href{https://doi.org/10.3934/math.2022504}{doi:10.3934/math.2022504}.

\bibitem{clerc2002explosion}
M.~Clerc and J.~Kennedy, ``The particle swarm---explosion, stability, and convergence in a multidimensional complex space,'' \emph{IEEE Transactions on Evolutionary Computation}, vol.~6, no.~1, pp.~58--73, 2002, \href{https://doi.org/10.1109/4235.985692}{doi:10.1109/4235.985692}.

\bibitem{kudela2022centerbias}
J.~Kudela, ``A critical problem in benchmarking and analysis of evolutionary computation methods,'' \emph{Nature Machine Intelligence}, vol.~4, no.~12, pp.~1238--1245, 2022, \href{https://doi.org/10.1038/s42256-022-00579-0}{doi:10.1038/s42256-022-00579-0}.

\bibitem{thieu2023mealpy}
N.~Van~Thieu and S.~Mirjalili, ``MEALPY: An open-source library for latest meta-heuristic algorithms in Python,'' \emph{Journal of Systems Architecture}, vol.~139, p.~102871, 2023, \href{https://doi.org/10.1016/j.sysarc.2023.102871}{doi:10.1016/j.sysarc.2023.102871}.

\bibitem{kirichok2006catsper}
Y.~Kirichok, B.~Navarro, and D.~E.~Clapham, ``Whole-cell patch-clamp measurements of spermatozoa reveal an alkaline-activated $\mathrm{Ca}^{2+}$ channel,'' \emph{Nature}, vol.~439, no.~7077, pp.~737--740, 2006, \href{https://doi.org/10.1038/nature04417}{doi:10.1038/nature04417}.

\bibitem{miki2013rheotaxis}
K.~Miki and D.~E.~Clapham, ``Rheotaxis guides mammalian sperm,'' \emph{Current Biology}, vol.~23, no.~6, pp.~443--452, 2013, \href{https://doi.org/10.1016/j.cub.2013.02.007}{doi:10.1016/j.cub.2013.02.007}.

\bibitem{thieu2024opfunu}
N.~Van~Thieu, ``Opfunu: An open-source Python library for optimization benchmark functions,'' \emph{Journal of Open Research Software}, vol.~12, p.~8, 2024, \href{https://doi.org/10.5334/jors.508}{doi:10.5334/jors.508}.

\bibitem{hussain2019diversity}
K.~Hussain, M.~N.~M.~Salleh, S.~Cheng, and Y.~Shi, ``On the exploration and exploitation in popular swarm-based metaheuristic algorithms,'' \emph{Neural Computing and Applications}, vol.~31, no.~11, pp.~7665--7683, 2019, \href{https://doi.org/10.1007/s00521-018-3592-0}{doi:10.1007/s00521-018-3592-0}.

\bibitem{friedman1937ranks}
M.~Friedman, ``The use of ranks to avoid the assumption of normality implicit in the analysis of variance,'' \emph{Journal of the American Statistical Association}, vol.~32, no.~200, pp.~675--701, 1937, \href{https://doi.org/10.1080/01621459.1937.10503522}{doi:10.1080/01621459.1937.10503522}.

\bibitem{holm1979simple}
S.~Holm, ``A simple sequentially rejective multiple test procedure,'' \emph{Scandinavian Journal of Statistics}, vol.~6, no.~2, pp.~65--70, 1979, \href{https://www.jstor.org/stable/4615733}{https://www.jstor.org/stable/4615733}.

\bibitem{wilcoxon1945individual}
F.~Wilcoxon, ``Individual comparisons by ranking methods,'' \emph{Biometrics Bulletin}, vol.~1, no.~6, pp.~80--83, 1945, \href{https://doi.org/10.2307/3001968}{doi:10.2307/3001968}.

\bibitem{bioGSO}
E.-S.~M.~El-kenawy, N.~Khodadadi, S.~Mirjalili, et al., ``Glider snake optimizer (GSO): a nature-inspired metaheuristic algorithm for global and engineering optimization problems,'' \emph{Artificial Intelligence Review}, vol.~59, no.~3, p.~91, 2026, \href{https://doi.org/10.1007/s10462-026-11504-x}{doi:10.1007/s10462-026-11504-x}.

\bibitem{bioStar}
C.~Zhong, G.~Li, Z.~Meng, et al., ``Starfish optimization algorithm (SFOA): a bio-inspired metaheuristic algorithm for global optimization compared with 100 optimizers,'' \emph{Neural Computing and Applications}, vol.~37, no.~5, pp.~3641--3683, 2025, \href{https://doi.org/10.1007/s00521-024-10694-1}{doi:10.1007/s00521-024-10694-1}.

\bibitem{bioGJA}
K.~Zhang, H.~Zhao, X.~Li, C.~Fu, and J.~Jin, ``Gekko Japonicus Algorithm: A Novel Nature-inspired Algorithm for Engineering Problems and Path Planning,'' \emph{Journal of Bionic Engineering}, vol.~23, no.~1, pp.~431--471, 2026, \href{https://doi.org/10.1007/s42235-025-00805-6}{doi:10.1007/s42235-025-00805-6}.

\bibitem{bioNWOA}
R.~Masadeh, O.~Almomani, A.~Zaqebah, et al., ``Narwhal Optimizer: A Nature-Inspired Optimization Algorithm for Solving Complex Optimization Problems,'' \emph{Computers, Materials \& Continua}, vol.~85, no.~2, pp.~3709--3737, 2025, \href{https://doi.org/10.32604/cmc.2025.066797}{doi:10.32604/cmc.2025.066797}.

\bibitem{bioAPO}
X.~Wang, V.~Sn\'a\v{s}el, S.~Mirjalili, J.-S.~Pan, L.~Kong, and H.~A.~Shehadeh, ``Artificial Protozoa Optimizer (APO): A novel bio-inspired metaheuristic algorithm for engineering optimization,'' \emph{Knowledge-Based Systems}, vol.~295, p.~111737, 2024, \href{https://doi.org/10.1016/j.knosys.2024.111737}{doi:10.1016/j.knosys.2024.111737}.

\bibitem{bioSBOA}
Y.~Fu, D.~Liu, J.~Chen, and L.~He, ``Secretary bird optimization algorithm: a new metaheuristic for solving global optimization problems,'' \emph{Artificial Intelligence Review}, vol.~57, no.~5, p.~123, 2024, \href{https://doi.org/10.1007/s10462-024-10729-y}{doi:10.1007/s10462-024-10729-y}.

\bibitem{stanovov2024lsrtde}\raggedright
V.~Stanovov and E.~Semenkin, ``Success Rate-based Adaptive Differential Evolution L-SRTDE for CEC 2024 Competition,'' in \emph{2024 IEEE Congress on Evolutionary Computation (CEC)}, pp.~1--8, 2024, \href{https://doi.org/10.1109/CEC60901.2024.10611907}{doi:10.1109/CEC60901.2024.10611907}.

\end{thebibliography}
\end{document}